%% file: main.tex
\documentclass[11pt]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,margin=.79in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,lmodern}
\usepackage[T1]{fontenc}
\definecolor{ink}{HTML}{145661}
\definecolor{body}{HTML}{192D34}
\definecolor{muted}{HTML}{48626B}
\definecolor{line}{HTML}{B4C8C9}
\usepackage[colorlinks=true,allcolors=ink,hypertexnames=false,pdfpagelabels=false]{hyperref}
\hypersetup{pdftitle={Reconstruction, sharp bounds and counterexamples in quantum foundations},pdfauthor={},pdfcreator={},pdfproducer={},pdfdisplaydoctitle=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\makeatletter
\newcommand{\VolumeTwelve}{%
 \def\normalsize{\@setfontsize\normalsize{12}{14.5}%
  \abovedisplayskip=12pt plus3pt minus7pt \abovedisplayshortskip=0pt plus3pt
  \belowdisplayshortskip=6.5pt plus3.5pt minus3pt \belowdisplayskip=\abovedisplayskip
  \let\@listi\@listI}%
 \def\small{\@setfontsize\small{10.95}{13.6}%
  \abovedisplayskip=11pt plus3pt minus6pt \abovedisplayshortskip=0pt plus3pt
  \belowdisplayshortskip=6.5pt plus3.5pt minus3pt \belowdisplayskip=\abovedisplayskip
  \def\@listi{\leftmargin\leftmargini\topsep9pt plus3pt minus5pt\parsep4.5pt plus2pt minus1pt\itemsep\parsep}}%
 \def\footnotesize{\@setfontsize\footnotesize{10}{12}%
  \abovedisplayskip=10pt plus2pt minus5pt \abovedisplayshortskip=0pt plus3pt
  \belowdisplayshortskip=6pt plus3pt minus3pt \belowdisplayskip=\abovedisplayskip
  \def\@listi{\leftmargin\leftmargini\topsep6pt plus2pt minus2pt\parsep3pt plus2pt minus1pt\itemsep\parsep}}%
 \def\tiny{\@setfontsize\tiny{6}{7}}\def\scriptsize{\@setfontsize\scriptsize{8}{9.5}}%
 \def\large{\@setfontsize\large{14.4}{18}}\def\Large{\@setfontsize\Large{17.28}{22}}%
 \def\LARGE{\@setfontsize\LARGE{20.74}{25}}\def\huge{\@setfontsize\huge{24.88}{30}}\let\Huge\huge
 \def\@listI{\leftmargin\leftmargini\parsep5pt plus2.5pt minus1pt%
  \topsep10pt plus4pt minus6pt\itemsep5pt plus2.5pt minus1pt}%
 \topskip=12pt \maxdepth=6pt \@maxdepth=\maxdepth \normalsize
 \labelsep=.5em \leftmargini=2.5em \leftmargin=\leftmargini \labelwidth=\dimexpr\leftmargini-\labelsep\relax \@listi}
\makeatother
\newcommand{\smallhead}[1]{{\color{ink}\sffamily\bfseries\small #1}}
\newcommand{\hairline}{\par\nointerlineskip\vskip5pt{\color{line}\hrule height .55pt}}
\newcommand{\fronthead}[2]{\noindent\smallhead{QUANTUM FOUNDATIONS}\hfill{\sffamily\small\color{muted}#1}\hairline
  \vspace{15pt}{\color{body}\LARGE\bfseries #2\par}}
\newcommand{\listinghead}[1]{\par\vspace{12pt}\smallhead{#1}\hfill{\color{muted}\footnotesize\sffamily PDF PAGE}\hairline\vspace{5pt}}
\newcommand{\entry}[3]{\par\noindent\hyperlink{qf#1.0}{\makebox[3.9em][l]{\sffamily\small\bfseries #1}%
  \textcolor{body}{#2}\hfill{\sffamily\small\bfseries #3}}\par\vspace{3.5pt}}
\begin{document}
\begingroup
\color{body}\pagestyle{empty}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\pdfbookmark[0]{Abstract}{abstract}
\smallhead{QUANTUM FOUNDATIONS}\hfill{\small\sffamily\color{muted}Collected papers}\hairline
\vspace{23pt}
{\fontsize{25}{29}\selectfont\bfseries\raggedright Reconstruction, sharp bounds\\and counterexamples in\\quantum foundations\par}
\vspace{20pt}\smallhead{ABSTRACT}\par
\begingroup
\setlength{\parskip}{7pt}\linespread{1.05}\normalsize
Which features of a physical theory follow from measurement statistics, and which depend on assumptions about composition and dynamics? Seven manuscripts and thirteen counterexample notes examine this question in quantum foundations.

For finite-dimensional bit registers, reversible copying of two calibrated states, pure conditioning and continuous motion between the labels lead to real or complex matrix state spaces under symmetry and composition assumptions at every register size. The argument assumes neither local tomography nor purification.

A stability theorem compares each event probability with a common function of its Born weight. If the comparison error is at most $e$ for all events and all lists of up to three outcomes, the total variation distance from the Born distribution is at most $4e$. For up to four outcomes the bound improves to $3e$. Both constants are sharp.

For no-signaling extensions of specified quantum statistics, the papers derive optimal prediction probabilities for a preselected spin axis and for binary groupings of Schmidt outcomes. The conditional tables need not admit a quantum realization. An irrational rotation yields an exposed no-signaling law with continuous outputs, contradicting the finite-order classification conjectured by Ketterer, Laversanne-Finot and Aolita.

Further results characterize when weak decoherence survives composition of identical copies and give bounds for two-source networks, collective Bell tests, stabilizer circuits and recovery under Markovian noise. The collection also examines what atom interferometry can establish about objective collapse. A supplement treats vacuum Bell correlations for a free scalar field.
\par\endgroup
\vfill
\hairline\vspace{8pt}
{\small\sffamily\color{muted}The verification matrix lists 14 results with Lean proofs in their stated models and 39 with Lean-checked subclaims. The manuscripts and code were generated by large language models under human direction. The papers have not undergone external peer review.\par}
\vspace{10pt}
\smallhead{\hyperlink{contents.0}{Contents}}\hspace{20pt}\smallhead{\hyperlink{guide.0}{Proof coverage and provenance}}\hfill\smallhead{\href{https://github.com/dazzlingyardnap/quantum-foundations/tree/c6367d618768c89c6d632c8d121be54e60417c04}{Source repository}}
\clearpage
\pdfbookmark[0]{Contents}{contents}
\fronthead{Reader's guide \enspace / \enspace 2}{Contents}
\listinghead{Manuscripts}
\entry{01a}{Reversible copying and finite-dimensional state spaces}{4}
\entry{01b}{Detecting interaction with a discrete gate}{13}
\entry{02}{Record probabilities, transport, and selection bounds}{28}
\entry{03}{Two sources near the quantum boundary}{45}
\entry{04}{Accessible records and history weights}{54}
\entry{05}{Optimal prediction of one noisy spin outcome}{69}
\entry{06}{Reversibility and objective collapse}{74}
\listinghead{Counterexamples and supplement}
\entry{CE01}{An exposed no-signaling law from an irrational rotation}{87}
\entry{CE02}{Optimal forecasts for a Schmidt measurement}{92}
\entry{CE03}{Local heralding and early-announcement bounds}{99}
\entry{CE03S}{A fixed radius-to-gap ratio for vacuum Bell tests}{105}
\entry{CE04}{A sharp limit on negative history weights}{111}
\entry{CE05}{Two maximal planar tests leave a parity record}{117}
\entry{CE06}{Exact distances to stabilizer circuits for selective resets}{120}
\entry{CE07}{What a pole measurement retains on two five-balls}{127}
\entry{CE08}{A hidden plane behind complete erasure}{131}
\entry{CE09}{Pure extensions without purification in a real sector theory}{134}
\entry{CE10}{Separate records and the quantum CHSH limit}{137}
\entry{CE11}{A Bell test on eight noisy singlets}{143}
\entry{CE12}{Local spin statistics and causal moment representations}{149}
\entry{CE13}{Trace distance and momentum selection in atom interferometry}{155}
\vfill
\hairline\vspace{7pt}
{\sffamily\small\color{muted}Select a title to open a paper. Each paper retains its own page numbers and references. Select \textcolor{ink}{Quantum Foundations} in any running header to return here.\par}
\vspace{8pt}
\smallhead{\hyperlink{guide.0}{Proof coverage and provenance}}\hfill\smallhead{\hyperlink{abstract.0}{Abstract}}
\clearpage
\pdfbookmark[0]{Proof coverage and provenance}{guide}
\fronthead{Reader's guide \enspace / \enspace 3}{Proof coverage and provenance}
\vspace{10pt}
The table gives the local result numbers for each paper. \textbf{Proof} means that Lean checks the result within the model identified in the verification matrix. \textbf{Parts} means that Lean checks selected steps. P2 denotes Proposition~2. The vacuum supplement describes its checks separately.\par
\vspace{9pt}
{\small\sffamily\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{\hskip 18pt}lll@{}}
\toprule
\smallhead{Paper}&\smallhead{Proof}&\smallhead{Parts}&\smallhead{Paper}&\smallhead{Proof}&\smallhead{Parts}\\
\midrule
\hyperlink{qf01a.0}{\textbf{01a}} & 1, 2 & 3 & \hyperlink{qfCE04.0}{\textbf{CE04}} & \textcolor{muted}{--} & 1, 2 \\
\hyperlink{qf01b.0}{\textbf{01b}} & \textcolor{muted}{--} & 1, 2, 3, 4 & \hyperlink{qfCE05.0}{\textbf{CE05}} & 1 & \textcolor{muted}{--} \\
\hyperlink{qf02.0}{\textbf{02}} & 1 & 2, 3, 4, 5 & \hyperlink{qfCE06.0}{\textbf{CE06}} & \textcolor{muted}{--} & 1, 2, 3 \\
\hyperlink{qf03.0}{\textbf{03}} & \textcolor{muted}{--} & 1, 2 & \hyperlink{qfCE07.0}{\textbf{CE07}} & \textcolor{muted}{--} & 1, 2 \\
\hyperlink{qf04.0}{\textbf{04}} & 1 & P2, 3, 4, 5, 6 & \hyperlink{qfCE08.0}{\textbf{CE08}} & \textcolor{muted}{--} & 1 \\
\hyperlink{qf05.0}{\textbf{05}} & 2 & 1 & \hyperlink{qfCE09.0}{\textbf{CE09}} & \textcolor{muted}{--} & 1 \\
\hyperlink{qf06.0}{\textbf{06}} & \textcolor{muted}{--} & 1, 2, 3, 4 & \hyperlink{qfCE10.0}{\textbf{CE10}} & \textcolor{muted}{--} & 1, 2 \\
\hyperlink{qfCE01.0}{\textbf{CE01}} & 1, 2, 3, 4 & \textcolor{muted}{--} & \hyperlink{qfCE11.0}{\textbf{CE11}} & 2 & 1 \\
\hyperlink{qfCE02.0}{\textbf{CE02}} & 1, 2 & 3 & \hyperlink{qfCE12.0}{\textbf{CE12}} & 1 & 2 \\
\hyperlink{qfCE03.0}{\textbf{CE03}} & \textcolor{muted}{--} & 1, 2 & \hyperlink{qfCE13.0}{\textbf{CE13}} & \textcolor{muted}{--} & 1, 2 \\
\bottomrule
\end{tabular*}\par}
\vspace{15pt}
\smallhead{WHAT THE CHECKS COVER}\par\vspace{5pt}
The \href{https://github.com/dazzlingyardnap/quantum-foundations/blob/c6367d618768c89c6d632c8d121be54e60417c04/docs/VERIFICATION_MATRIX.md}{verification matrix} lists the Lean declarations for each result and describes the assumptions and arguments left to the text. For example, the reconstruction in 01a also uses results from Lie theory and the theory of Jordan algebras. A successful build alone cannot establish that a formal model captures a physical experiment.\par
\vspace{7pt}
The index in \texttt{anc/verification.json} lists the Python dependencies. To run the tests, use \texttt{python3 -m pytest -q verify} from the \texttt{anc/} directory. The \href{https://github.com/dazzlingyardnap/quantum-foundations/tree/c6367d618768c89c6d632c8d121be54e60417c04/lean}{Lean project} and \href{https://github.com/dazzlingyardnap/quantum-foundations/tree/c6367d618768c89c6d632c8d121be54e60417c04}{complete repository} are linked at revision \texttt{c6367d6}.\par
\vspace{15pt}
\smallhead{PROVENANCE AND CREDIT}\par\vspace{5pt}
Large language models developed the arguments and wrote the manuscripts, Lean proofs and Python checks under human direction. Earlier drafts identify OpenAI ChatGPT. OpenAI Codex (GPT-6) assisted with review, testing and preparation of this edition. The submitter read the papers, built the Lean project and ran the Python checks without manually verifying the proofs. No human authorship of the mathematical work is claimed.\par
\vspace{7pt}
Credit for prior results and methods belongs to the researchers cited in each contribution. Bibliographies follow the individual papers.\par
\vfill
\hairline\vspace{7pt}
\smallhead{\hyperlink{contents.0}{Contents}}\hfill{\sffamily\small\color{muted}Manuscripts and documentation \enspace CC BY 4.0 \quad Code \enspace MIT}
\clearpage\endgroup
\input{sections/01a.tex}
\input{sections/01b.tex}
\input{sections/02.tex}
\input{sections/03.tex}
\input{sections/04.tex}
\input{sections/05.tex}
\input{sections/06.tex}
\input{sections/CE01.tex}
\input{sections/CE02.tex}
\input{sections/CE03.tex}
\input{sections/CE03S.tex}
\input{sections/CE04.tex}
\input{sections/CE05.tex}
\input{sections/CE06.tex}
\input{sections/CE07.tex}
\input{sections/CE08.tex}
\input{sections/CE09.tex}
\input{sections/CE10.tex}
\input{sections/CE11.tex}
\input{sections/CE12.tex}
\input{sections/CE13.tex}
\end{document}

%% file: sections/01a.tex
% Adapted from papers/manuscripts/01a_copying_reconstruction/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 01A}
\fancyhead[R]{\small\sffamily Reversible copying}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{01a  Reversible copying and finite-dimensional state spaces}{qf01a}
{\LARGE\bfseries Reversible copying\\and finite-dimensional state spaces\par}
\medskip
{\color{ink}\large Undo a reversible copy and test for the blank. Two complementary ensembles can each return the blank half the time while preparing opposite pure states. We give a sharp bound for imperfect returns. Under exact symmetry and conditioning assumptions on every finite register, the same experiment forces real or complex matrix state spaces and permits deterministic transfer of extensions.\par}
\medskip

\textbf{Physical scope.} The matrix models describe effective finite-dimensional Type I registers. Type $\mathrm{III}_1$ local algebras and Reeh--Schlieder vacuum entanglement lie outside this argument. With energy conservation, a finite clock supplies limited asymmetry for a noncommuting readout (Wigner--Araki--Yanase \cite{01a-way}).

\sect{The experiment}
Let the two calibrated pure states be $a_\pm=\chi\pm z$, with a binary test $e_++e_-=u$ distinguishing them. Here $u$ is discard. Write states as $r\chi+v$ with $u(v)=0$. Use a Euclidean norm for which normalized displacements have length at most one and pure ones have length one. We derive such coordinates below.

A copier need satisfy only
\[
 U(a_+\otimes a_+)=a_+\otimes a_+,\qquad
 U(a_-\otimes a_+)=a_-\otimes a_- .
\]
Suppose $U$ is reversible and fixes $\chi\otimes\chi$. Rotate the two outputs independently by $R,S$ fixing $\chi$, undo the gate and test for the blank. On the first input this gives the branch
\[
 F=(I\otimes e_+)U^{-1}(R\otimes S)U(\,\cdot\,\otimes a_+).
\]
For $x=Rz,\ y=Sz$, resolve the inverse experiment into coordinates
\begin{align*}
 2(I\otimes e_+)U^{-1}[(\chi+x)\otimes(\chi+y)] &= p(x,y)\chi+v(x,y),\\
 p(x,y)&=1+\ell(x)+m(y)+B(x,y),\\
 v(x,y)&=Lx+My+Q(x,y).
\end{align*}
The last terms are bilinear. The constant follows from $e_+(\chi)=1/2$. The success probability is $p/2$ and $\|v\|\le p$. Average the settings $(x,y),(-x,-y)$ with equal weight, or average $(x,-y),(-x,y)$. These mixtures give
\[
 \frac12\big[(1\pm B(x,y))\chi\pm Q(x,y)\big].
\]
The first is $F\chi$. This identification uses the two copying transitions. The next bound also applies to any inverse experiment of the displayed form with imperfect calibration.

\sect{A sharp inequality for four settings}
Use independent signs $\epsilon,\eta$ of equal probability. The mean loss
\[
 D(x,y)=\mathbb E_{\epsilon,\eta}\!
 \left[p(\epsilon x,\eta y)^2-\|v(\epsilon x,\eta y)\|^2\right]
\]
is measurable from unnormalized returns. Pure conditional outputs give zero loss, as do zero branches. Set $b=|B(x,y)|$ and
\[
 \Delta=2(1-|B(z,z)|)+D(z,z)+D(x,y)+B(x,z)^2+B(z,y)^2 .
\]
\begin{theorem}
For any such table of positive returns,
\[
 1-\Delta+b^2\ \le\ \|Q(x,y)\|^2\ \le\ (1-b)^2 .
\]
Thus $2b\le\Delta$. If $b<1$, the less probable mixture succeeds with probability $(1-b)/2$ and its normalized displacement has length at least $\sqrt{(1-\Delta+b^2)_+}/(1-b)$. For every $0\le b<1$ this bound is attained throughout $2b\le\Delta\le 1+b^2$.
\end{theorem}
\begin{proof}
Positivity of the two mixtures gives $\|Q\|\le1-|B|$. Orthogonality of the four sign functions $1,\epsilon,\eta,\epsilon\eta$ gives
\[
 H(x,y):=B^2-\|Q\|^2-D
   =\|Lx\|^2-\ell(x)^2+\|My\|^2-m(y)^2-1 .
\]
Consequently $H(x,y)=H(x,z)+H(z,y)-H(z,z)$. Bound the first two terms above by the corresponding $B^2$ and use
$H(z,z)\ge 2|B(z,z)|-1-D(z,z)$.

For equality, use two real qubits. Take a controlled flip from the first to the second and postselect zero on the second. Multiply the off-diagonal entries of the first output by $\lambda\in[0,1]$. At pure input Bloch coordinates $(s,c),(t,d)$ with $s^2+c^2=t^2+d^2=1$, direct multiplication gives
\[
 p=1+cd,\qquad v=(\lambda st,c+d),\qquad
 D=(1-\lambda^2)(1-c^2)(1-d^2).
\]
Choose $c=d=\sqrt b$. Then $\Delta=2b+(1-\lambda^2)(1-b)^2$ and the less probable mixture has length $\lambda$ after normalization.
\end{proof}

\textbf{Exact return.}
Suppose both orbits connect $z$ to $-z$ and all four conditional outputs are pure or zero at every setting. Both calibrated inputs return the blank with certainty, so $B(z,z)=1$. Continuity gives $x_*,y_*$ with $B(x_*,z)=B(z,y_*)=0$. Hence $\Delta=0$, $B(x_*,y_*)=0$ and $\|Q(x_*,y_*)\|=1$. Strict convexity of the enclosing ball makes both normalized outputs pure.

\sect{From a single experiment to all registers}
We now specify the exact operational model. Each finite power of the bit has a finite-dimensional closed pointed generating cone with compact normalized base. Pure states are the extreme points. Tests separate states on a whole register. We allow mixing, conditioning, discard, swaps and compatible parallel and sequential operations. Disjoint operations commute. Independent preparations and effects are bilinear with product probabilities. We assume the following.
\begin{itemize}\setlength{\itemsep}{2pt}
\item Physical reversibles act transitively on pure states at every size, preserve $\chi_n=\chi^{\otimes n}$ and have compact joint actions on any finite list of experiments with spectators. Independent products of pure states are pure.
\item Reading either calibration on any wire of a pure preparation leaves a pure ray on the rest or zero. Compare pure conditioning in Chiribella, D'Ariano and Perinotti \cite[Axiom~5]{01a-cdp}, which applies to every atomic measurement. Here we require it only for the calibrated readout.
\item A physical reversible copies the indicated pair. The identity component of the bit action takes $a_+$ to $a_-$.
\end{itemize}
Under these hypotheses the normalized $n$-wire states are precisely the trace-one positive matrices on $\mathbb F^{2^n}$ for one field $\mathbb F=\R$ or $\C$. Products and marginalization have their usual matrix meanings. The connected action contains all $\mathrm{SO}$ or $\mathrm{SU}$ conjugations, respectively. If a gate set is specified only up to operational closure, the exact conclusions refer to that closure.

Müller and Ududec \cite[Thm.~1]{01a-bit} obtain self-duality from reversible equivalence of arbitrary distinguishable pairs. Here only one pair is copied. Barnum, Ududec and van de Wetering \cite[Thm.~57]{01a-buv} obtain the real or complex alternative with homogeneity, continuous pure transitivity, unrestricted effects and preservation of state and effect purity under composition. The proof below derives homogeneity and identifies the requisite effects using the calibration.

\textbf{A small change of the central ray.}
Average an inner product over the compact elementary action and scale by the common pure radius. Pure displacements span the traceless space, and each has a pure opposite by transitivity and invariance of $\chi$. This gives the coordinates used above.

Fix any spectator size. Keep the matrices of each local rotation on the bit and all registers needed in the experiment together. The joint compact group has finitely many components. Its identity component projects onto the isolated identity component since its image is connected, compact and of finite index. We use standard matrix Lie group results \cite[Thms.~3.13, 7.5 and Prop.~4.12]{01a-cartan}.

Choose a connected rotation pair giving a nonzero return displacement by the four-setting bound. In the compact connected joint group each rotation lies on a one-parameter subgroup. Along these paths each scalar component of the displacement is a sum of at most $m$ exponentials, where $m$ is the two-wire span dimension. On the grid $j/N$, $N\ge m$, the sampled component satisfies the order-$m$ characteristic recurrence. If the first $m$ values vanished, the endpoint would vanish. Taking $N$ arbitrarily large gives motion arbitrarily near identity, also on the specified spectator.

On each register the branch is then linearly invertible. Its projective action sends pure states to pure states by conditioning. The pure orbit is a compact embedded smooth manifold, being the orbit of a compact Lie group. An invertible projective map has injective differential. Its restriction to this manifold is therefore open by the inverse function theorem. Each component maps onto a component by compactness. Injectivity permutes the finitely many components. Pure rays generate the cone, so the inverse is positive. We use that inverse only as a mathematical map.

\sect{Two opposite rays suffice}
Consider the closed subgroup of pairs of order automorphisms $(g,h)$ of the bit and of $n$ wires satisfying
\[
 h(x\otimes y)=gx\otimes y
\]
for every product vector across this cut. It contains the nearby branches, local reversible actions with their lifts, and common positive scalings. Let $W$ consist of the traceless parts of $D\chi$ for first entries $D$ of its Lie algebra. It is nonzero, since otherwise local exponentials would preserve the central ray. Conjugation makes $W$ invariant under all physical bit symmetries.

\begin{theorem}
Let $P$ be a compact antipodally symmetric spanning subset of a Euclidean unit sphere. Suppose a nonzero subspace $W$ is invariant under an orthogonal group transitive on $P$. For each $v\in W$, suppose some linear $A,\varphi$ give velocities
\[
 v+Ax-\varphi(x)x
\]
of differentiable curves in $P$ through every $x\in P$. Then $W$ is the entire space and $P$ is the entire sphere.
\end{theorem}
\begin{proof}
For $0\ne v\in W$, maximize $\ip v x$ over $P$. The velocities at $x$ and $-x$ are both orthogonal to $x$ by the norm constraint, and to $v$ by stationarity at the two extrema. Their average $v-\varphi(x)x$ is orthogonal to $\operatorname{span}\{v,x\}$ and also belongs to that span. It vanishes. Thus $W$ contains $x$ and by transitivity contains $P$. Apply the same argument to every unit $v$.
\end{proof}

Subtract a scalar generator so that $D(r,x)=(\varphi(x),rv+Ax)$. Differentiating the normalized image of $(1,x)$ gives exactly the stated velocity. The theorem yields a ball on the bit and, for each $n$, an actual tangent lift of $z$.

\textbf{Homogeneity.}
At $\chi_n$ take the tangent space $T$ of the orbit under all linear cone automorphisms. It contains the center by scaling, and $z\otimes\chi_{n-1}$ by the lift. It is invariant under physical reversibles. Averaging the two specified columns and subtracting $U(\chi\otimes\chi)$ gives
\[
 U(\chi\otimes z)=z\otimes z.
\]
Swaps and copies now put $z$ on any subset of wires. Summing these $2^n$ tensors gives $a_+^{\otimes n}\in T$. Its orbit spans the whole space by pure transitivity. This reaches directions invisible to product tests.

The center is interior since it is the average of a spanning pure orbit. Full tangent makes the orbit open. It is closed in the interior as well. If $g_j\chi_n$ tends to an interior point, then $m\chi_n\le g_j\chi_n\le M\chi_n$ for some $0<m<M$. In the norm with unit ball $[-\chi_n,\chi_n]$ the maps and inverses are bounded by $M$ and $1/m$. A joint convergent subsequence gives mutually inverse positive maps realizing the limit. The interior is connected, hence a single orbit.

\sect{Rank and field}
Homogeneity and pure transitivity on each power give Euclidean Jordan cones by \cite[Thm.~25, Cor.~44]{01a-buv}. We use the spectral theorem, simple-algebra classification and quadratic representation in \cite[pp.~12--15, Prop.~3.3]{01a-bgw}. Write $\mathbf1$ for the Jordan unit, $r$ for rank and $\ip x y=\tr(x\circ y)$. Put discard in trace form by applying the quadratic representation of the square root of its interior density. This self-adjoint order isomorphism sends the unit to that density.

In these coordinates pure states are primitive idempotents, of norm one. A trace-preserving order automorphism has unital adjoint, hence the adjoint is a Jordan automorphism. It preserves the spectral trace and product, so it is orthogonal. The original map is its inverse. Thus $\chi_n=\mathbf1/r$ by uniqueness of the invariant state, which follows by averaging pure states.

\begin{theorem}
Let $p_i$ be $m\ge1$ unit vectors with nonnegative mutual inner products and $\ip{p_i}{\mathbf1}=1$. Suppose $\|\mathbf1\|^2=r>0$, $\sum_i p_i=(m/r)\mathbf1$, and
\[
 \sum_i f_i=\mathbf1,\qquad \ip{p_i}{f_i}=1,\qquad
 \|f_i\|^2\le\ip{\mathbf1}{f_i}.
\]
Then $m=r$, $f_i=p_i$ and the $p_i$ are orthogonal.
\end{theorem}
\begin{proof}
Pair $\sum_i p_i$ with $p_i$ to get $m/r\ge1$. Conversely,
\[
 m+\sum_i\|p_i-f_i\|^2\le \sum_i\ip{\mathbf1}{f_i}=r.
\]
Equality also forces every off-diagonal overlap of the $p_i$ to vanish.
\end{proof}

Use the $m=2^n$ calibration strings and the effects of the product reading. The average condition follows by expanding $\chi_n$. Positive elements have nonnegative pairing by self-duality, and $0\le f_i\le\mathbf1$ gives the norm bound. Thus these strings form a Jordan frame. By transitivity every primitive $a$ has a physical test $a^\dagger=\ip{a}{\,\cdot\,}$ preserving conditional purity with spectators. Conjugating the product reading independently on two registers gives $(a\otimes b)^\dagger=a^\dagger\otimes b^\dagger$ on the entire joint space.

A pure joint state with pure first marginal $a$ yields a pure second state $b$ on testing $a^\dagger$ with certainty. Its overlap with $a\otimes b$ is one. Unit length gives equality. Convex decomposition gives the same factorization for a mixed joint state with pure first marginal. Consequently the face of states certain for $a^\dagger\otimes u$ is exactly $a$ times the second state space.

All calibration strings are connected by moving one wire at a time. They lie in one simple summand and sum to the unit, so there are no other summands. For $n\ge2$, rank $2^n\ge4$ leaves self-adjoint matrices over $\R,\C$ or the quaternions. Fix the first $n-1$ wires at a pure calibration. The supporting effect $a\otimes\mathbf1$ is a sum of two orthogonal primitives, hence a rank-two projection. Certainty means support in that corner, by positivity. The face just identified has linear span of dimension $2+\dim_\R\mathbb F$. The bit therefore fixes the field at all sizes.

Quaternionic matrices would give a bit of dimension six and a pair of dimension $4+6\cdot4=28$. Choose bases of local states and dual linear combinations of separating effects. Their products recover each product coefficient separately, requiring $6^2=36$ dimensions. This contradiction uses only independence of product data.

\sect{Products, rotations and the real correlation}
Appending a unit gives a unital Jordan embedding. Indeed a primitive frame maps to orthogonal sums of primitives by the product tests. Spectral expansion gives preservation of squares and polarization gives preservation of the Jordan product. Operators on disjoint blocks commute as matrices since their separate frames have a common product refinement. Multiplying the embedded operators gives their operational product on expanding in this frame.

Write $X,Z$ for the flip and diagonal sign on a bit, and $J=XZ$. On each wire $X_j,Z_j$ are anticommuting involutions. Choose a unit vector in the all-positive $Z$ eigenspace. Products of the commuting $X_j$ give one vector per string, fixing real tensor coordinates. In the complex case the image of $Y=iJ$ on wire $j$ commutes with all other wires' $X,Z$ and anticommutes with both of its own. The only choices are $\pm iX_j Z_j$.

The $X,Z$ generate every real symmetric matrix by Jordan products. Diagonal projections on the other positions select a single symmetric cube edge of $X_j$. Products along simple paths then give all symmetric matrix units. One imaginary edge similarly propagates to all imaginary off-diagonal units. Thus for three or more wires a physical transposition, followed by undoing the ordinary permutation, fixes all real generators and one untouched imaginary generator. It is identity. All signs coincide. Embedding two wires into three forces the two-wire signs to agree as well. Choose the common conjugation convention at each size accordingly.

This proves the ordinary embedding of whole blocks. Partial trace follows by testing the remaining register. A local conjugation with spectators is determined by its action on the block generators and the untouched wires. In particular the two real states $(I\otimes I\pm J\otimes J)/4$ are distinct, with orthogonal supports, although every product effect agrees on them.

\textbf{Obtaining a controlled rotation.}
The connected local group is transitive on the pure circle or sphere since its finitely many compact orbits partition a connected space. It therefore supplies all local rotations. In dimension three this uses closure of the Lie algebra under the cross product, which excludes a two-dimensional subalgebra.

Matrix Jordan automorphisms act by orthogonal or unitary conjugation, possibly with entrywise conjugation in the complex case. To see this, return the image frame to the diagonal. Each real symmetric off-diagonal unit then maps within its two-index corner to an edge with a sign or a phase. The products along triangles make these phases ratios of vertex phases. After a diagonal basis change only the common imaginary sign can remain.

Conjugate the generator $J\otimes I$ by the copier on two wires. It has a nonzero $00,11$ entry even if the copier conjugates entries. In the real case it rotates the $00,11$ plane at unit speed up to sign, and its orthogonal complement likewise, since its square is $-I$. It is therefore one of $\pm J\otimes X,\ \pm X\otimes J$. Swap and local rotation give $Z\otimes J$. In the complex case the generator has a nonzero two-body coefficient in the skew Pauli basis. Average its local Pauli conjugates with the corresponding signs to isolate that coefficient. The identity and the three axes have distinct orthogonal sign characters on each site. Local rotations again give $Z\otimes J$.

\textbf{Writing one string.}
The available exponentials of $I\otimes J$ and $Z\otimes J$ give a controlled $J$ by taking opposite angles $\pi/4$. It computes a parity up to signs. Compute the parity on a nonempty subset $T$ of controls into one of its own wires, apply a $Z\otimes J$ rotation, then uncompute. The signs cancel on the diagonal, giving the generator $Z_T\otimes J$ with $Z_T=\prod_{j\in T} Z_j$. Include $Z_\varnothing=I$. The commuting product
\[
 \prod_{T\subseteq[n]}
 \exp\!\left(2^{-n}t\,(-1)^{\sum_{j\in T}s_j} Z_T\otimes J\right)
\]
rotates the pointer by $t$ exactly at string $s$. Indeed the coefficient on input $a$ is proportional to $\prod_j(1+(-1)^{s_j+a_j})$. The blank fails with probability $\sin^2t$ on the marked input and zero elsewhere.

For this writer $W_t$, a weak record means that the pointer signal vanishes as $t\to0$. Here $W_t\to I$, which suffices for gentleness on the input register. Discarding the pointer multiplies each coherence between marked and unmarked strings by $\cos t$.

For one control with $s=1$, the calibrated-input condition in the converse also allows $\widetilde W_t=\ket0\langle0|\otimes I-\ket1\langle1|\otimes e^{tJ}$, with the same blank failure probabilities. Yet on $\ket+\ket0$ the reduced state of the first wire has trace distance $(1+\cos t)/2\to1$ from $\ket+=(\ket0+\ket1)/\sqrt2$.

Using $W_t$ with any wire as target gives rotations on all edges of the binary cube. Conjugating by quarter turns along paths gives every coordinate plane. Over $\C$, local phase conjugations also give the other off-diagonal axis on each edge and hence the full two-level $\mathrm{SU}(2)$. Elimination of successive matrix entries gives all determinant-one rotations, including opposite diagonal phases on pairs in the complex case. Compare the universality proof starting with full CNOT in \cite[Eq.~(10) and following]{01a-univ}.

\sect{Extension and converse}
Let $\Psi_{AB}$ be pure and $\tau_{AR}$ any state with the same $A$ marginal. Purify $\tau$ by attaching orthogonal labels on enough wires $E$ to its spectral vectors, weighted by square roots of the eigenvalues. In a common marginal eigenbasis expand the original and target vectors as
\[
 \sum_{p_i>0}\sqrt{p_i}\ket i\ket{b_i},\qquad
 \sum_{p_i>0}\sqrt{p_i}\ket i\ket{c_i}.
\]
The two lists on $B$ and $RE$ are orthonormal by the marginal entries. On $BRE$ extend $\ket{b_i}\ket0\mapsto\ket0\ket{c_i}$ to a rotation. One unused dimension, adding a blank if needed, allows determinant one. Discard $B,E$ and any spare wire. This implements $\tau$ deterministically by a channel on $B$ alone.

Conversely, drop the path between the labels but retain all other hypotheses. Suppose reversible writers with one fixed finite pointer preserve $a_+$ with blank and take $a_-$ with blank to $a_-$ times a pointer approaching the blank, with positive failure probability $\epsilon_j$ in the product blank test. On each required finite list take a subsequence $G_j\to G_0$. The limit fixes both calibrated inputs. Precomposing with its inverse gives $G_jG_0^{-1}\to I$ and cancels any limiting relative phase, as in the example above. Appending and testing the blank gives branches tending to identity that fix $a_+$ and scale $a_-$ by $1-\epsilon_j$. They move the central ray. The proof from the order isomorphisms through the frame and pure-marginal arguments goes through without the path.

If the resulting bit has a connected pure sphere, transitivity supplies the path. Otherwise it is an interval. Two strings differing on one wire lie in distinct summands, since their rank-two face is an interval and a rank-two corner in a single simple summand has more pure states. For any two distinct strings, flip labels to put the first at zero. On two differing positions the inverse copier takes $00,11$ to $00,10$. This reduces the number of differences by one while preserving common summand membership. Every frame element is therefore in a separate summand. All finite powers are classical simplices. The product output pointer must be pure, so finitely many possible pointers contradict convergence with positive defect.

\sect{Finite precision at fixed size}
For the copying route, fix $n\ge3$ and cap dimensions through $n+1$. Measure both inverse errors uniformly in half base norm, with spectators. Let calibration, pure-product and conditional-ray errors, equilibrium drift and pure-state transitivity errors tend to zero. Keep the connected calibration exchange as a continuous path of approximate symmetries with compatible lifts. The companion collapse manuscript (06) gives the compactness argument conditional on the exact classification. Products, readings and any fixed finite list of connected rotations then approach matrix data through $n$ in suitable affine charts. The modulus is existential. The finite rectangle witness there uses half the scalar and vector coordinates of our first experiment and allows a drifting equilibrium.

\sect{Scope and boundary cases}
\small
\begin{tabular}{@{}p{.26\linewidth}p{.69\linewidth}@{}}
\toprule
Input & Boundary of the inference\\\midrule
Conditional purity & Dephasing in the equality example suppresses the normalized return all the way to the center.\\[4pt]
Connected motion & Finite classical bits admit the copier but no arbitrarily weak reversible record on a fixed finite pointer.\\[4pt]
Copying & Convex hulls of pure product states of five-balls, with local rotations and swaps as reversibles, satisfy the other conditions. Neither operation can copy the label.\\[4pt]
Joint assumptions & Locally symmetric reversible operations alone do not make product states transitive with entangled states. A product of pure quaternionic poles can itself be mixed in the fixed-point composite of \cite[App.~B]{01a-bgw}.\\[4pt]
Local tomography & The real pair above satisfies every assumption while hiding $J\otimes J$.\\[4pt]
Objective collapse & Reversing a microscopic two-qubit CNOT does not establish that a macroscopic pointer or observer can be reversed. Assuming that control would prejudge a test of GRW or CSL. A spin record can have zero spatial exposure. Single-wire precision need not persist on large registers.\\
\bottomrule
\end{tabular}
\normalsize

\newpage
\sect{Test conditions}
For the return bound, reconstruct $p,v$ before renormalizing, at the four sign choices of each pair $(z,z),(x,z),(z,y),(x,y)$. Their signed averages give $B,Q$. An interval estimate with $\|Q\|^2+\Delta-b^2<1$ throughout would contradict the model. Finite precision in this test does not imply a nearby matrix classification.

\sect{Verification}
Run \texttt{python3 verify.py}. In Lean, \texttt{F01a.returnEnergy}, \texttt{pairCap}, \texttt{sharpRange} and \texttt{antipodal} check the return argument. The tangent and frame proofs use \texttt{parallelRay}, \texttt{allTangents}, \texttt{frame} and \texttt{frameOrthogonal}. The script checks the sharp circuit, gate completions, parity controls and extensions. The Lie and Jordan steps and the identification of physical operations are mathematical arguments in the text. No external axiom enters the formal certificates.
\clearpage\endgroup

%% file: sections/01b.tex
% Adapted from papers/manuscripts/01b_operational_reconstruction/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 01B}
\fancyhead[R]{\small\sffamily Reversible records}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{01b  Detecting interaction with a discrete gate}{qf01b}
{\LARGE\bfseries Detecting interaction with a discrete gate\par}
\medskip
{\color{ink}\large Can a reversible encoder concentrate a shared disturbance onto one wire? For any block size, retaining more than three quarters of the surviving coordinates certifies interaction under local tomography. Four preparations can certify the same conclusion without a rank estimate. We also give a separate way to transfer correlations by weak records, with a trial bound independent of the smallest nonzero spectral weight.\par}

\textbf{Physical scope.} The matrix models describe effective finite-dimensional Type I registers. Type $\mathrm{III}_1$ local algebras and Reeh--Schlieder vacuum entanglement lie outside this argument. With energy conservation, a finite clock supplies limited asymmetry for a noncommuting readout (Wigner--Araki--Yanase \cite{01b-way}).

\sect{What survives one common coin}
Use finite-dimensional causal registers with compact convex state bases, separating tests, independent preparations, conditioning, permutations, mixtures, discard $u$ and idle spectators. All statements about control allow joint closure on finite experiments. Let $V$ be the real state span of a wire. Read a bit $e$ and prepare the corresponding calibration $a_i$, where $e(a_i)=i$. Assume
\[
 D=a_0(u-e)+a_1e=pA+(1-p)B,\qquad 0<p<1,
\]
on this wire, with reversible $A,B$ and $\dim V=2+k>2$. Assume reversible gates $S,R$ with $S^2=F=A^{-1}B$ and $|e(R^6a_1)-e(R^6a_0)|<1$.

Reversibles and inverses are bounded on a state basis. Average an inner product over their compact closure. On any nonzero vector in $\ker D$, comparison of lengths gives $p=1/2$. Each calibration equals the midpoint of two vectors of its own length, so both gates fix it. Thus $F=2D-I$ has sign $+$ on $L=\operatorname{im}D$ and $-$ on $W=\ker D$. The restriction of $S$ to $W$ squares to $-I$. Determinants force even $k$.

Apply $I$ or $F$ simultaneously to all $n\ge2$ wires by one fair coin. On mixtures of products follow this by a fixed reversible encoder $E$, then read and prepare on the last output. Count linear ranks including normalization, using product tests. Denote the shared rank by $r_n$ and the final rank by $h$.

\begin{theorem}
For $d=2+k$, $2r_n=d^n+(4-d)^n$ and $h\le 2d^{n-1}$. For $k\ge4$, $h/r_n\le9/13$, improved to $3/5$ at $n=2$.
\end{theorem}
Product preparations embed the tensor span since local probability matrices of full rank tensor to one of full rank. Averaging keeps basis words with an even number of $W$ letters. Adding the two binomial expansions counts them twice. The last output has only two coordinates even when product tests miss joint data.
\newpage
\sect{Dimension and shape}
At two wires $r_2=4+k^2$ and $10d\le3r_2$ for $k\ge4$. At three, $r_3=8+6k^2$ and $26d^2\le9r_3$, with equality at $k=4$. For either parity the bound propagates by
\[
 r_{n+2}=(k-2)^2r_n+4k d^n,\qquad 36d\ge 26\cdot 8.
\]
Indeed $d^2-(k-2)^2=8k$. The three-wire ceiling $72/104$ is arithmetic. Its physical attainment is left open. At two wires the five-ball example attains $12/20$ (the companion checks a nonzero minor).

Suppose now $h/r_n>9/13$, so $k=2$. On $\ker u$ the axis $a_1-a_0$ is orthogonal to $W$. Under $g\mapsto(\det g)g$ the local group maps into $\mathrm{SO}(3)$, preserving its action on lines. The image of $S$ is a quarter turn about this axis. The sixth power of the image of $R$ moves it, by contrast and length preservation.

In a finite rotation group of order $N$ count the two fixed poles per nonidentity element. Summing over orbits with stabilizer sizes $m_j>1$ gives
\[
 \sum_j(1-1/m_j)=2-2/N.
\]
Two orbits require two fixed poles. Otherwise there are three, since each summand is at least $1/2$ and one orbit cannot suffice. In increasing order the reciprocal sum exceeds one, giving $(2,2,l)$ or $(2,3,l)$ with $3\le l\le5$ in the latter case. Only orders divisible by four matter. There is at most one quarter-turn axis except for $(2,3,4)$, where $N=24$ and six poles give three axes. Every sixth power fixes all these lines, a contradiction.

The infinite compact image contains a circle by the closed subgroup theorem \cite{01b-cartan}. Squaring lifts realizes that circle on the original wire. A common invariant line would have to be the quarter-turn axis. Conjugation therefore supplies a second circle. Their generators and bracket span all rotations. The body is a ball about its invariant centroid. In unit coordinates, saturation at the two poles gives all tests $(1+v\cdot x)/2$ for unit $v$, and classical processing gives all binary effects. This argument uses no tomography of composites.

\sect{From an isolated gate to a path}
Assume henceforth identical wires, tomography by product tests at every size and use of gates on any chosen wires. Put $K=\mathrm{SO}(3)^n$. If $E$ normalizes $K$, it permutes the simple Lie ideals, one per wire. The following argument gives a directly measurable description of that case.
\newpage
\sect{Which gates preserve the local rotations?}
A single marginal after a normalizer is invariant under rotations of all but the corresponding input. On products it thus depends on that input alone, by averaging the rest to their centers. Products span by tomography. Applying the same argument to the inverse gives a ball automorphism on each wire, hence an orthogonal map. On a pure product all output marginals are now pure. Conditioning on the other wires can only reproduce each pure marginal, so all product probabilities factor. Tomography and linearity identify $E$ as local orthogonal maps up to permutation. These maps conversely normalize $K$ whenever allowed.

The common coin commutes with permutations. Group the surviving words by prefix parity on the $n-1$ wires other than the one destined for readout. Each class contains $b=4^{n-1}/2$ prefixes. Even prefixes allow two last coordinates. Odd prefixes allow only traceless letters, which the readout projects onto a line.

\begin{theorem}
With $k=2$, any map factoring through two slots per even prefix and one per odd prefix has rank at most $3r_n/4$.
\end{theorem}
The intermediate dimension is $3b$, against $r_n=4b$. The bound is attained by rotating the last axis obliquely so that the old axis and the transverse plane both project nontrivially. Distinct prefixes stay independent. This works even in a theory with just mixtures of products, local rotations and permutations.

Above this threshold $EKE^{-1}$ leaves $K$. Indeed containment implies equality by dimension and connectedness. Thus the identity component contains a continuous interaction even if $E$ is disconnected. In Pauli coordinates it acts linearly on Hermitian matrices, contains local conjugations and gives valid probabilities on all product states and rank-one product tests. Theorems 1--2 of de la Torre et al.\ \cite{01b-p0} now give complex quantum registers. Their exclusion of the partially transposed alternative uses interchangeable pairs on three wires. The resulting unitary control, ancillas and discards give all channels by dilation. Any additional map must remain positive on arbitrary extensions, hence completely positive.

Conversely controlled XORs from the first $n-1$ bits to the last conjugate $Z^{\otimes n}$ to the final $Z$. Dephasing after encoding preserves the whole shared image. Removing interaction permits exactly the threshold above. Removing tomography permits a different failure. Attach a classical sign to each qubit and impose simultaneous sign reversal on states and effects. Covariant gates can ignore the signs and pass the test perfectly, while relative signs remain invisible to product tests.
\newpage
\sect{Four preparations instead of a rank}
Once the local balls and tomography are established, fix one output effect on one wire. Keep all other inputs fixed and vary two independent inputs over two choices each. Write $\Delta=p_{11}-p_{10}-p_{01}+p_{00}$. All normalizers, even their random mixtures, give zero.

\begin{theorem}
Choose two preparations per wire and let $f(S)$ denote the probability when just the wires in $S$ use their second choice. If every such rectangle in the table has $|\Delta|\le\delta$, then
\[
 \left|f(S)-f(\varnothing)-\sum_{i\in S}\big(f(\{i\})-f(\varnothing)\big)\right|
 \le \binom{|S|}{2}\delta .
\]
For four individual errors at most $\epsilon$, a true zero gives $|\widehat\Delta|\le4\epsilon$.
\end{theorem}
Add wires in any order. The $j$th increment differs from its isolated value by at most $(j-1)\delta$, removing predecessors one at a time. Sum. The pair count is exact for the table $f(S)=\binom{|S|}{2}/\binom n2$, obtained by testing a uniformly chosen pair for two ones on classical inputs. The noise estimate is the triangle inequality. Controlled XOR followed by a zero test gives $(1,0,0,1)$, at distance exactly $1/2$ in maximum error from zero-contrast tables. The constant fair table attains it.

\textbf{Completeness for reversible gates.} Suppose all rectangles vanish for every product preparation and marginal effect. Use centers as the first choices. The theorem makes the joint list of output marginals affine in the list of input marginals. The same identity holds on all states since products span. Thus $E$ induces an affine surjection of the Cartesian product of balls onto itself. It is invertible by dimension and fixes the center by central symmetry.

Its dual preserves the unit ball of $\sum_i\|y_i\|_2$. The extreme points are precisely the disjoint single-slot unit spheres. Indeed a vector supported on several slots splits as a convex combination, and strict convexity within a slot gives extremality there. The connected components must be permuted. This gives orthogonal blocks, and the pure-product argument again identifies a normalizer. A finite search suffices using four affinely independent inputs and three independent output axes per wire, by separate affinity. A violation certifies the same continuous interaction as before. A single null rectangle is inconclusive.
\newpage
\sect{When erasure replaces tomography}
There is a second route to the same conclusion. Drop local tomography. Require instead $D=(I+F)/2$ as processes with every spectator, where $D$ actually prepares the calibration beside each conditional state. The initial random implementation implies this if it holds with spectators, since $A$ fixes both preparations. We prove that either $h/r_n>3/4$ or a nonzero rectangle on established three-balls still suffices. All rotations below use closure on each finite experiment.

Across wire $i$ versus its complement, product probabilities project the span onto $V_i\otimes V_{\rm rest}$. On the kernel all conditional vectors vanish, hence $D_i=0$ and $F_i=-I$. Products of two conjugates of $F_i$ give arbitrary local rotations, acting trivially on this kernel. Cancel $F_i$ by its corresponding rotation to obtain a sign $Z_i$ acting positively on that product span and negatively on its kernel. The signs commute. Their common positive space is the fully visible tensor span $P$, by splitting off one positive wire at a time. The other simultaneous eigenspaces $H_S$ have negative signs on a set $S$ of at least two wires. Rotations on $S$ fix $H_S$ pointwise.

\textbf{Connected evolution preserves $P$.} Choose an invariant metric. If a skew generator couples $P$ to $H_S$, average its sign conjugates with character $S$. The resulting generator exchanges $P$ and $H_S$ in the sense of mapping each into the other. On the wires of $S$ also project by conjugation under diagonal half turns. Their four characters distinguish $1,x,y,z$ separately. Some projected generator $X$ thus has a nonzero block out of $P$ using just one tensor word $w$ on $S$. Its return block lands in the same word by skewness and character orthogonality.

Take pure axis products on $S$ aligned with $w$, choosing any axis at scalar letters. Take arbitrary pure products elsewhere. On this input $v$, the second derivative $X^2v$ is visible and supported on $w$ on $S$. Measure along the prepared axes there and condition the probability table on any fixed product event elsewhere, keeping probabilities unnormalized. The second derivatives are a common coefficient times the sign character of the nonscalar letters. Every entry except possibly the prepared string is nonnegative since its initial probability is zero. The prepared entry is repeated elsewhere since $|S|\ge2$.

For a nonconstant character the entries sum to zero. For the constant character, sum first over all outcomes elsewhere and use normalization. In either case all entries vanish. Varying the other tests gives $X^2v=0$, so $\|Xv\|^2=0$. The chosen inputs have nonzero $w$ coefficient and span the other slots, contradicting the chosen block.
\newpage
\sect{Obtaining a physical exchange}
Suppose the connected action on $P$ were local. Restrict $EKE^{-1}$ to $P$ to get a homomorphism $K\to K$. Visible projection $\pi$ intertwines this action with the original one through $\pi E|_P$, since the connected action preserves both $P$ and its orthogonal complement. A killed input factor can be averaged to its center, leaving rank at most $4^{n-1}$ even before readout. If no factor dies, simplicity and dimension give a permutation and inner automorphisms (the bracket on each ideal is the cross product). After these changes $\pi E|_P$ acts by one scalar per support of traceless letters. Indeed half turns separate all words and local rotations relate those with equal support. This gives the same prefix bound as before. Even with killed factors, each surviving input acts by rotations on a disjoint set of outputs, since commuting nonzero simple images cannot share a factor. Any output marginal therefore depends on at most one input. Both tests force a connected interaction on $P$.

Apply the proof of \cite[Thm.~1, p.~4, after (23)]{01b-p0} to this connected restriction. Its hypotheses concern the linear group on $P$, local rotations and product probabilities only. It gives a generator preserving the slice with $n-2$ fixed pure inputs, acting there up to rotations and scale by
\[
 L_{ij}=A_i\otimes B_j+\eta B_i\otimes A_j,\quad \eta=\pm1,
\]
where $A_i v=e_i\times v$ kills the scalar and $B_i$ exchanges scalar and axis $i$, killing the complement. Rotations give every $i,j$ with the same sign.

Lift the generator to simultaneous actions with any required finite list of spectators. The projection of compact matrix groups onto the visible image is surjective, hence so is its differential by the orbit theorem \cite{01b-cartan}. Append the fixed inputs, evolve for $t/k$, and discard them. On each enlarged pair this channel is $I+(t/k)Y+O(k^{-2})$. Iterating $k$ times yields $\exp(tY)$ by the matrix logarithm near identity. Negative time supplies its inverse. This step produces reversible pair actions in closure even if discarding at finite $k$ loses information. On visible pair products the generator is exactly $L_{ij}$.

For $G=\sum_i L_{ii}$ the plus sign gives $G^3=-4G$ and $I+G^2/2=\mathrm{Swap}$. Indeed $G$ kills the symmetric tensors and exchanges $e_0\wedge e_i$ with $e_j\wedge e_k$ up to opposite factors $\pm2$ for cyclic $i,j,k$. At time $\pi/2$ this is exchange. Conjugation by spatial inversion on the second slot gives the minus case.
\newpage
\sect{A zero-probability test for hidden coordinates}
Suppose a smallest failure of tomography occurs on $RA$, with $A$ a wire. Let $h_0$ be invisible there. By minimality it has negative sign on every wire of $RA$. Adjoin wire $B$ at its center $b$. Choose the preceding pair generators on $AB$ with spectator $R$. Average each lift over local diagonal half turns on $A,B$ with the product character of axes $i,j$. This keeps $L_{ij}$ and remains a Lie generator. Applied to $h_0\otimes b$ its value transforms by that character on each wire, since the input is rotation invariant. Thus the value lies in the positive sign spaces on both $A,B$. On $R$ all signs remain negative by disjoint composition. Splitting off $A,B$ leaves an invisible vector on the smaller $R$, hence zero. The exchange so obtained fixes every $h_0\otimes b$.

The product of centers is interior. Indeed the full centroid is fixed by every sign, then by every local rotation, so is this product. Prepare $b_R\otimes b+\delta h_0$ with small $\delta>0$, append either pole on $B$, exchange and discard $B$. The two results are
\[
 b_R\otimes a_\pm+h_\pm,\qquad h_++h_-=2\delta h_0,
\]
up to relabeling. The correction terms are invisible because every sign in the nonempty $R$ remains negative. Append a centered $B$ and exchange again. Testing $B$ opposite its resulting pure pole leaves $h_\pm/2$ at zero probability. Positivity and strict normalization force both vectors to vanish. Hence $h_0=0$ and the register classification applies.

\textbf{Shorter test with faithful lifts.} If isolated reversible actions already identify their physical lifts, three perpendicular half turns multiply to identity physically. On a vector invisible across one wire versus the rest they each act by minus identity. Thus $h_0=-h_0$. Isolated equality alone cannot justify that multiplication.

\textbf{A gap with spectators.} On any register assume $D^2=D$, $F^2=I$ and $DF=FD=D$. Then $T=(I+F)/2-D$ satisfies $T^2=T$. If nonzero it fixes a nonzero vector and has induced norm at least one. For example impose the symmetry $M\mapsto j\overline M j^\top$, $j=I\otimes iY$, on four-level states and its tensor powers on registers. Reading $ZI$ and preparing the normalized eigenspace agrees locally with averaging conjugation by $ZI$ and identity. The invariant basis is $II,ZI,XI,YX,YY,YZ$. But $IZ\otimes IZ$ is invariant on two wires. The average retains it and actual readout kills it.
\newpage
\sect{Replacing the rank test by two transitions}
Assume full erasure and the square root and six-step mixer on page 1, with pure $a_i$. Suppose $U(a_i\otimes a_0)=a_i\otimes a_i$. We show $E=U^{-1}$ works. Use invariant metrics on one and two wires. Write $c_{ij}=a_i\otimes a_j$. The local centroid $b$ lies strictly between the calibrations since $Db=b$. No invariant displacement exists since $F$ fixes only the calibrated line and the mixer moves it. The pair centroid is $b\otimes b$ by invariance under $D_1D_2$ and independent local averaging.

Write $a_0=b-pz,a_1=b+qz$ with $p,q>0$. The squared displacement of $(b+xz)\otimes(b+yz)$ from the pair centroid is
\[
 \lambda(x^2+y^2)+\mu x^2y^2,
\]
by independent averaging and swap, with positive coefficients. Comparing $c_{10},c_{11}$ gives $p=q$, rescaled to one. Comparing their distances from the fixed $c_{00}$ gives $4(\lambda+\mu)=8\lambda$. Give the centroid squared norm $\lambda$ orthogonal to displacements. The four corners are now orthogonal and equal in length. Their projection coefficients are the joint probabilities since $D_1D_2$ is orthogonal projection onto their span.

On $U(x\otimes a_j)$ the sum of the $00,11$ probabilities is therefore $1-j$. Certainty fixes a local calibration by purity and midpoint erasure. Conditioning gives $D_1=D_2=D_1D_2$ on these outputs. Hence for $J=UF_2U^{-1},C=F_1F_2$,
\[
 \operatorname{Fix}J=U(V\otimes L)\subseteq\operatorname{Fix}C .
\]
The orthogonal involutions commute. Their product $T$ fixes $c_{00},c_{11},c_{01}+c_{10}$ and both mixed parity spaces. The sum follows by fixing the centroid.

The first marginal map on $T(x\otimes a_0)$ fixes $a_0$, acts identically on $W$ and takes $a_1$ to $(1-c)a_0+ca_1$, $0\le c\le1$, since projection onto $W\otimes L$ is preserved. If $c<1$, iterating on $b+w$ for small nonzero $w\in W$ gives the forbidden certain state $a_0+w$ in the limit. Thus $c=1$. Positivity and the fixed corner sum give $D_1D_2Tc_{10}=c_{10}$. Equality of norms removes any orthogonal remainder. Both off-diagonal corners are fixed.
\newpage
\sect{Why this is an encoder}
Now $T$ fixes both readout ranges pointwise, so preserves both marginals. Pure products therefore retain their product statistics by conditioning. They span $V\otimes V$. Projecting there gives
\[
 \pi U D_2 U^{-1}=\pi (I+TC)/2=(I+C)/2
 \quad\text{on }V\otimes V.
\]
The intermediate output of $D_2U^{-1}$ lies in $V\otimes L$, where product tests separate it. This proves full retention and hence tomography and complex registers as above.

\textbf{Two weak signals.} On established three-balls with full erasure even a change of both output marginals when varying only the first input suffices. If the connected visible group were local, its conjugated first rotation group would have to act on both outputs to change both. Each nontrivial projection is an automorphism of $\mathrm{SO}(3)$. A unit-speed input rotation would then have frequency two on the visible tensor product, by multiplying two frequency-one eigenvectors. This contradicts similarity on the entire pair to a single rotation acting trivially on hidden coordinates. Thus the exchange proof applies.

\sect{A different control assumption}
We now drop the bit, the square root and the six-step mixer. Given a pure $\Psi_{AB}$ and a target $\tau_{AR}$ with the same marginal $\rho_A$, can a channel on $B$ alone produce $\tau$? Chiribella's universal extension allows a nonzero success factor \cite[Def.~13]{01b-ch}. We seek deterministic output. No existence of a purification for arbitrary marginals is assumed.

On every finite register assume the following.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Reversibles are transitive on pure states. A test distinguishes pure calibrations $a_i$ whose uniform mean $\chi$ is invariant. Both purity and the invariant means multiply under products.
\item Each calibration outcome on part of a pure state leaves a pure ray or zero.
\item For a nontrivial register, a reversible gate on it and a fixed finite pure pointer blank $o$ fixes each $a_i\otimes o$ except the first. It takes $a_1\otimes o$ to $a_1\otimes v_\epsilon$ with blank probability $1-\epsilon$, $v_\epsilon\to o$, for some $\epsilon\downarrow0$ through positive values. The blank is a pointer calibration.
\end{itemize}

Use simultaneous operational closure, including inverse coordinates for reversible gates. The matrix bounds on state bases give compactness in the product topology, using subnets if necessary. Finite circuit identities pass to limits. Compose each marking gate on the right with the inverse of a cluster limit along a convergent subnet. Appending the blank and testing its return gives branches $F_\epsilon\to I$, scaling $a_1$ by $1-\epsilon$ and fixing all other calibrations. They preserve pure rays up to possible zero, also with any fixed spectator.
\newpage
\sect{From faint records to physical filters}
Eventually on each fixed register the branch is invertible. Its normalized action embeds the compact pure orbit in itself with injective differential, by local projective inversion. The image is open and closed, hence all components by finiteness and injectivity. Thus the map is a cone automorphism.

Write $w=\sum_i a_i$. This is interior by transitivity and averaging. Its cone automorphism orbit has tangent containing $a_1$, since $F_\epsilon w=w-\epsilon a_1$ and the matrices approach identity. Use the local constant-rank chart at identity \cite[Prop.~4.12]{01b-cartan}. Conjugation supplies all pure directions, so the orbit is open. It is relatively closed in the interior. Indeed $cw\le gw\le Cw$ bounds both $g$ and $g^{-1}$ in the order-unit norm for fixed $0<c<C$, giving a convergent subsequence for any interior limit. The interior is connected.

By \cite[Thm.~25, Cor.~44]{01b-buv} each cone is Euclidean Jordan. Write $L_x y=x\circ y$, $P(x)=2L_x^2-L_{x^2}$. Use the spectral theorem and \cite[Prop.~3.3]{01b-bgw}, making discard trace by the quadratic representation of the square root of its interior density. Daggers use the trace pairing. Primitive idempotents are the pure states. Zero overlap of positives implies orthogonality. Indeed for a projection $p$, $L_p$ is positive semidefinite since $\langle x,L_px\rangle=\langle x^2,p\rangle\ge0$. Thus $\langle x^2,p\rangle=0$ gives $L_px=0$, and spectral decomposition suffices for positives.

Reversibles preserve primitive orthogonality since it is equivalent to separation by some mathematical effect between zero and the unit (use its endpoint eigenspaces). They preserve frames, hence the unit and pairing. Thus $\chi$ is normalized unit by transitivity. The orthogonal calibration sum proportional to the unit equals it. Test densities dominate their primitives by saturation and sum to the unit, hence equal them. The same argument applies to product frames using the product mean. In particular $(a\otimes b)^\dagger=a^\dagger\otimes b^\dagger$ for all primitives by local transitivity.

Appending a primitive has adjoint testing it, even with spectators, by pairing against primitives. Reversible adjoints are inverses. Reversing any circuit of such branches implements its adjoint. A pure marginal forces a product. On pure inputs its sharp test yields a pure second state and their product has overlap one with the input. Use extremality for mixtures.
\newpage
\sect{Controlling the failure branch}
Mark any primitive $a$ by conjugation. The adjoint of $F_\epsilon$ has the same diagonal action on its frame, by positivity and zero cross overlaps. On any enlarged register $N=F_\epsilon^\dagger F_\epsilon$ is eventually a positive definite self-adjoint order automorphism with $N1=1-(2\epsilon-\epsilon^2)Q$, $Q=a\otimes1$. Indeed its discard is known on the isolated system and extends by discarding the spectator. Thus
\[
 N=P(1-\epsilon Q).
\]
Both sides send the unit to the same point. Their quotient fixes the unit and is orthogonal, since it preserves the extreme effects (projections) and their orthogonal sums. Polar uniqueness gives equality. The right side is positive definite by $P(\exp x)=\exp(2L_x)$ \cite[Prop.~3.3(c)]{01b-bgw}.

Take powers with $(1-\epsilon)^k\to1-t$. The exponential identity gives continuation $P(1-tQ)=I-2tL_Q+t^2P(Q)$, $0\le t\le1$. Group all other outcomes as a click with effect $(2t-t^2)a^\dagger$. Continuation preserves pure rays by compactness. Removing a list of orthogonal labels yields compression onto the complementary projection, also with spectators. Indeed $[L_p,L_q]=0$ for orthogonal projections by the Jordan identity applied to $p+2q$. Multiply exponentials then take limits. For any projection $p$, $P(p)$ projects onto the $L_p=1$ space by taking the limit of $\exp(-sL_{1-p})$ as $s\to\infty$.

\sect{Compiling a transfer test}
Write $\rho_A=\sum_{i=1}^r p_i a_i$ spectrally, $p_i>0$ decreasing weakly. Testing $a_i$ gives $p_i b_i$ on $B$, with $b_i$ pure. Testing back gives $q_i c_i$ on $A$. Since $q_i c_i\le\rho_A$,
\[
 p_i=q_i\langle a_i,c_i\rangle\le q_i\le\langle c_i,\rho_A\rangle\le p_1 .
\]
Equality at $i=1$ forces $c_1=a_1$ and $b_1$ orthogonal to later $b_i$ by the joint probabilities. Thus $c_2$ is orthogonal to $a_1$, improving the upper bound to $p_2$. Induction including ties gives $q_i c_i=p_i a_i$ and orthogonal $b_i$.

Prepare a new $\Psi$ and test its $B$ with input $A'$ for $\Psi^\dagger$. The surviving map $L$ sends $a_i$ to $p_i^2a_i$ by the two tests and adjunction. Off support it kills the remaining frame. Its adjoint has the same frame action.
\newpage
\sect{Preserving the entire support}
Let $m_0=\min_i p_i$. Compose the continuation filters on $A$ to scale each occupied $a_i$ by $m_0^2/p_i^2$, with map $C$. Both $M=LC$ and $M^\dagger$ scale each occupied primitive by $m_0^2$ and kill the rest of the frame. On a pure state $z$ with marginal supported there, $M^\dagger z$ is pure up to its weight $m_0^2$. Suppress identity spectators. Now
\[
 \langle z,MM^\dagger z\rangle=\|M^\dagger z\|_2^2=m_0^4\ge u(MM^\dagger z).
\]
Equality forces $MM^\dagger z=m_0^4z$. Mixtures extend this to the whole supported face. In particular no invisible coordinate was discarded.

On $A'B$ take the pure ray $(LCC^\dagger\otimes I)\Psi$. Its weight is
$\sum_i p_i p_i^2(m_0^2/p_i^2)^2=m_0^4\Gamma$, where $\Gamma=\sum_i1/p_i$. Call its normalization $f$. Testing $f^\dagger$ against the given resource returns $LCC^\dagger L^\dagger/(m_0^4\Gamma)$ by adjunction. This is identity times $\lambda=1/\Gamma$ on supported inputs. Inserting $\rho_A$ into $f^\dagger$ gives $\lambda Q^\dagger$ on $B$ with $Q=\sum_i b_i$, since $CC^\dagger L^\dagger$ sends $p_i a_i$ to $m_0^4 a_i/p_i$. A single primitive test with common identity probability $c$ needs overlap $c/p_i$ with each $a_i\otimes b_i$. Summing gives $c\le\lambda$.

\sect{What remains after failure}
Prepare a fresh $\tau_{A'R}$, test $f$ weakly at strength $t$, return $R$ on a click and discard $A'R$ on continuation. On $\Psi$ the click gives $(2t-t^2)\lambda\tau$. For continuation discard $R$ first. Let $V_i$ append $a_i$ and $H=f\otimes1$ on the enlarged register. Discarding $A'$ dominates testing for its return, so for any positive input $z$ on $B$ and a spectator,
\[
 T_t z\ \ge\ \sum_i p_i V_i^\dagger P(1-tH)V_i z
 \ \ge\ z-2t\lambda L_{Q\otimes1}z .
\]
Indeed $V_i$ preserves squares by taking frames to orthogonal primitives. Polarization and associativity of the pairing give $V_i^\dagger L_H V_i=L_{V_i^\dagger H}$. Use the insertion formula above and positivity of $P(H)$.
\newpage
\sect{A trial budget independent of small weights}
On $\Psi$, $L_{Q\otimes1}$ acts as identity by orthogonality to the complementary projection. The continuation therefore contains $(1-2t\lambda)\Psi$ plus positive remainder of weight $t^2\lambda$. For $r\ge2$, $\Gamma\ge r^2$ by Cauchy--Schwarz. For $r=1$ simply prepare the other marginal.

With no trials left return a fixed state. If the $n$-trial output dominates $(1-e_n)\tau$, prepending a trial gives error at most $(1-2t\lambda)e_n+t^2\lambda$. Charge the entire remainder to error. Completing the square gives $t=e_n$ and
\[
 e_0=1,\quad e_{n+1}=e_n-e_n^2/\Gamma,\qquad e_N\le\Gamma/(\Gamma+N).
\]
The sequence stays in $[0,1]$ and reciprocals increase by at least $1/\Gamma$ until zero. A cluster channel therefore gives exact transfer in closure.

For a uniform estimate choose $m\ge2$. Retain weights at least $1/(rm^2)$ and let $q$ be discarded mass. Then $qm^2\le1$. Compress both states on $A$ by the retained projection $P_0$ and normalize. The same reduced spectrum remains on both, by discarding the other wire first. The source stays pure and the new reciprocal sum $g$ is at most $r^2m^2$. Design the channel for this pair but run it on the original source. No physical action on $A$ is required at run time.

\begin{theorem}
With $m,q,g$ as above suppose $N\ge r^2m^3$. For two paths $a+tc+t^2 b$, $A+tC+t^2 B$ in $[0,1-q+t^2q]$ for all real $t$, assume $|a-A|\le(1-q)g/(g+N)$. At $t=1$ their difference in absolute value is at most $3/m+1/m^2$.
\end{theorem}
The constant difference is at most $1/m$. Evaluating at $\pm m$ gives $2m|c|,2m|C|\le1-q+m^2q\le2$. The quadratic coefficients lie in $[0,q]$ by division and passage to infinity. Add the bounds.

For each output effect evaluate the channel output and target on the respective states filtered by $P(P_0+t(1-P_0))$ on $A$, with projections extended by the spectator unit. Positivity and total weight give exactly these paths, and the compressed estimate supplies the constant bound. This works for every mathematical effect, hence bounds half the base norm. The count concerns ideal trials, with no uniform cost for synthesizing a weak instrument.
\newpage
\sect{Finite precision at fixed size}
For the copying route, fix $n\ge3$ and cap dimensions through $n+1$. Measure both inverse errors uniformly in half base norm, with spectators. Let calibration, pure-product and conditional-ray errors, equilibrium drift and pure-state transitivity errors tend to zero. Keep the connected calibration exchange as a continuous path of approximate symmetries with compatible lifts. The companion collapse manuscript (06) gives the compactness argument conditional on the exact classification. Products, readings and any fixed finite list of connected rotations then approach matrix data through $n$ in suitable affine charts. The modulus is existential. This controls a fixed finite weak-writing schedule within the cutoff. It gives no uniform retry depth and cannot justify rounding a measured rank or dispensing with the copying hypotheses on the discrete route.

\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.29\linewidth}p{.665\linewidth}@{}}
\toprule
Premise & What can fail\\\midrule
Square root of $F$ & A real qubit has a disk, an exact copier and full erasure. Its odd direction has dimension one.\\[4pt]
Six-step mixer & Stabilizer qubits have the phase root and controlled XOR, but all signed axis permutations fix each axis line at power six. Their body is octahedral.\\[4pt]
Joint erasure or tomography & The sign register on page 3 keeps perfect rank and a hidden bit. The four-level model on page 7 distinguishes actual erasure from a random gate.\\[4pt]
Weak recording & A fixed stabilizer pointer has finitely many pure states. Its sharp records do not provide the limiting controls. The restricted deterministic channel set is analyzed in \cite{01b-p1}.\\[4pt]
Objective collapse & A microscopic two-qubit CNOT can be undone without demonstrating control of a macroscopic pointer or observer. Assuming macroscopic reversal would prejudge a test of GRW or CSL. Spin records can have zero mass-density exposure. Single-wire precision need not persist on large registers.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
A rectangle above $4\epsilon$ in absolute value excludes every mixture of local orthogonal maps and permutations at the certified probability accuracy. This test requires independent preparations and the same device throughout. The inference to a register theory additionally uses exact structural premises. Rank can jump under arbitrarily small errors. The uniform trial guarantee would fail if any output test exceeded the stated bound for the specified protocol and inputs.

\newpage
\sect{Verification}
Run \texttt{python3 verify.py}. In namespace \texttt{F01b}, \texttt{parity}, \texttt{blockCeiling}, \texttt{rankDimension}, \texttt{normalizerRank}, \texttt{totalError}, \texttt{rectangleNoise}, \texttt{cutoff}, \texttt{retry} and \texttt{uniformRetry} prove the numerical statements in their indicated coordinates. Python checks exact rank, exchange and probability identities and simulates the retry channel. The group, cone and circuit arguments are proofs on paper. No literature axiom enters Lean.

\clearpage\endgroup

%% file: sections/02.tex
% Adapted from papers/manuscripts/02_probabilities_and_selection/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 02}
\fancyhead[R]{\small\sffamily Readout and selection}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{02  Record probabilities, transport, and selection bounds}{qf02}
{\LARGE\bfseries\raggedright Record probabilities, transport,\\and selection bounds\par}
\medskip
{\color{ink}\large Comparing each event with a single bit fixes the entire frequency law to within $4e$ for three labels and $3e$ for four. We determine the sharp bound for every register size. Even exact agreement leaves open which trial produces which record.\par}
\textbf{Scope of the transport argument.} The pointer echo in Theorem 4 assumes the dispersionless impulsive limit, disjoint translated packets and absolute continuity of the actual configuration law, $\mu\ll|\Psi|^2\,dx\,dr$. The comparison of copied records below is a separate argument.
\sect{The copied record}
On a register of $n$ labels prepare the coherent state
\[
 \sum_i\sqrt{p_i}\ket i_A\ket i_M\ket 0_B,\qquad
 p_i\ge0,\quad \sum_i p_i=1 .
\]
Treat $p_i$ as squared coefficients. Let $q$ be the observed probability law on $A$. Two comparisons connect $q$ to $p$.

First put $M$ with $B$ and compute the membership bit $1_S(i)$ reversibly into $B$. If this choice cannot signal to $A$ and unsupported pairs never occur, the bit has success probability $q(S)$. Here we use ordinary addition of probabilities for disjoint readouts.

Next put $M$ with $A$. At fixed $t=p(S)$ the two branches of the resulting state have lengths $\sqrt{1-t},\sqrt t$ and orthogonal companion vectors on $AM$. Extending the normalized nonzero vectors to bases relates any two such states by a unitary on $AM$. If that operation cannot signal to the bit, its probability is a function $f(t)$ of $t$ alone.

Identifying the bit laws for the two placements requires a further hypothesis. The specified final state and readout must have the same statistics in both realizations. A law sensitive to the location history of $M$ can fail this test. For imperfect devices, add the worst changes of the two marginals, the membership error and the discrepancy between placements. Call the resulting uniform allowance $e$.
\[
             |q(S)-f(p(S))|\le e \quad\text{for every }S. \tag{1}
\]
One law $q$ must work for all events of a list. A new list can have a new $q$, with the same $f$. We allow lists of at most $n$ labels. Tests on exactly $n$ suffice by padding with zero weights and grouping the extra labels with an existing one. A claim about a physically different device requires a separate comparison.
\newpage
\sect{The exact price of imperfect comparisons}
\begin{theorem}
Let $n\ge3$ and $e\ge0$. Require (1) for all weight lists of length at most $n$. Over admissible families and lists the supremum of
$\mathrm{TV}(q,p)=\max_S|q(S)-p(S)|$ is
\[
             b=\min\{1,B\},\qquad B=\frac{2(n-1)}{n-2}\,e .
\]
\end{theorem}
\textit{Upper bound.} Fix an event of weight $t$. Set $m=n-1$ and mark the unit circle at
$r_j=\{jt\}$ for $0\le j\le m$, using fractional parts. Consecutive distinct marks in circular order delimit at most $n$ cells. Use their lengths as the next list. Take half-open cells, starting at the mark on the left. For its single law $q'$ put
\[
      d_j=q'([0,r_j))-r_j .
\]
Travel forward a distance $t$ from $r_j$ to $r_{j+1}$. The arc consists of whole cells. Its probability is $t+d_{j+1}-d_j$, since crossing zero adds one to both the probability and the length differences. This includes the empty arc at zero and the whole turn at one. Adding the $m$ comparisons cancels every intermediate discrepancy, giving
\[
 |m(f(t)-t)-d_m|\le me .
\]
If the original event had absolute error $z$, (1) now gives
$z\le 2e+|d_m|/m$. The residual is again an event error, at weight $\{mt\}$. Iterate on these residuals. After $L$ lists,
\[
 z\le B+(z_L-B)m^{-L}\le B+(1-B)m^{-L}.
\]
The limit and the trivial bound one give the assertion. No regularity of $f$ enters.

\sect{A finite test for one event}
The same inequality uses only the lists along this path, the designated event and the arcs at each step. If $m^Lt$ is integral then $z_L=0$ because the last prefix is empty. With four labels an event of weight $1/3$ therefore costs at most $2e$ after just one list. A grid of such tests alone gives no guarantee between its points.
\newpage
\sect{Matching laws}
\textit{Lower bound.} Put $a=nb/[2(n-1)]$ and $u=b-a$. Then
$0\le u\le e$, $a\le 1$ and $(n-2)a=nu$. Take
\[
 f(0)=0,\quad f(1)=1,\qquad f(t)=(1-2a)t+a \quad(0<t<1).
\]
For a list with $s$ positive weights give those labels probabilities
\[
                 q_i=(1-2a)p_i+2a/s
\]
and give the rest zero. The sum is one. Even when the slope is negative the entries are at least $1-2a+2a/n=1-b$ on the support. For $0<k<s$ positive labels in an event the discrepancy from $f$ is
$a|2k/s-1|\le a(1-2/n)=u$. Events of weight zero or one agree exactly.

Change the law of a binary list $(t,1-t)$, $0<t\le1/4$, assigning its first label probability
\[
                        y=(1-2a)t+b .
\]
This lies between $b$ and $1/2+u$, both probabilities since $u\le 1/2$. The two singleton discrepancies from $f$ are $u$ and $-u$. Yet $y-t=b-2at$ approaches $b$ as $t$ decreases to zero. Padding this example with zero labels preserves every comparison. This proves sharpness as a supremum. \hfill$\square$

If a single $f$ works for every finite size, the sharp answer becomes $\min(1,2e)$. Take the limit in the upper bound. For the reverse inequality use $a=u=\min(e,1/2)$, $b=2a$, the same $f$ and the exceptional binary law, with $q=p$ elsewhere.

\sect{What is assumed about probability?}
The criticism of envariance arguments in \cite{02-sf} concerns the passage from swaps to probabilities in \cite{02-p0}. Here (1) states the statistical comparison explicitly. Zhang's Lemma 1 \cite{02-zh} explains how strong normalization can already impose additivity. We assume finite additivity for $q$ and derive a constraint on $f$. Galley and Masanes \cite{02-gm} instead restrict families of measurement rules across quantum systems using structural conditions on purification or local tomography.
\newpage
\sect{The cost of selecting a single record}
Shift the two registers of $m^{-1/2}\sum_j\ket j\ket j$ by independent uniform $X,Y$ modulo $m$. The final state depends only on $D=Y-X$. At a fixed independent seed let the outputs $A,B$ be arbitrary deterministic functions of the shifts. Put
\[
 R=A-X,\qquad E=B-Y-R .
\]
Exact support means $E=0$. In the $m$ by $m$ table each cell has three multiplicities. Write $a$ for the number of occurrences of its $A$ in its row $X$, $b$ for occurrences of its $B$ in its column $Y$, and $c$ for occurrences of its $A$ on its diagonal $D$. For an error code with probability law $\pi$ positive on observed errors define the cost in bits
\[
 C=\log_2(m/a)+\log_2(m/b)+\log_2(m/c)-\log_2\pi(E).
\]
\begin{theorem}
For the uniform table, $\mathbb E C\ge\log_2 m$. For any $k\ge1$,
\[
        \Pr\{abc\,\pi(E)\ge k^2m^2\}\le 1/k .
\]
Thus the fraction of trials saving at least $s\ge0$ bits below $\log_2 m$ is at most $2^{-s/2}$.
\end{theorem}
\textit{Proof.} Let $h_r$ count all cells with $R=r$. In a cell form the two positive quantities
\[
       U=\frac{ab\,\pi(E)}{h_R},\qquad V=\frac{c h_R}{m^2}.
\]
Both have mean at most one. For $V$, in a class with fixed $(D,A)$ every $R$ occurs at most once since it recovers $X=A-R$ and hence $Y$. The sum of $h_R$ on that class is at most $m^2$. Multiply by the class size $c$ and sum over classes.

For $U$, write $a_x(r)$ for the number of cells with offset $r$ in row $x$ and $b_y(j)$ for the count of output $j$ in column $y$. In a cell of offset $r$ we have $a=a_x(r)$ and
\[
 b\,\pi(E)\le w_y(r):=\sum_z\pi(z)b_y(y+r+z).
\]
\newpage
\sect{From cell counts to information}
For each occupied $r$ enlarge its set of cells to the whole rectangle. All terms are nonnegative, so
\[
 \sum_{R=r}U\le \frac{\sum_x a_x(r)}{h_r}\sum_y w_y(r)=\sum_y w_y(r).
\]
For fixed $y$ summing over all $r$ gives $m$, since each translate of the column histogram has total $m$. This proves $\sum U\le m^2$.

Now $C-\log_2m=-\log_2(UV)$. Averaging $\ln t\le t-1$ for each factor gives the mean bound. On $UV\ge k^2$ we have $U+V\ge2k$, proving the fraction bound. \hfill$\square$

At each seed choose its actual error law for $\pi$. Average over the seed $\Lambda$. The first two terms have means $L_A=I(Y;A\mid X,\Lambda)$ and $L_B=I(X;B\mid Y,\Lambda)$ by determinism. The third has mean $K=H(A\mid D,\Lambda)$. Thus
\[
     L_A+L_B+K+H(E\mid\Lambda)\ge\log_2m .
\]
For $m>1$ and error rate $\eta$, recording whether an error occurred and then its nonzero value costs at most $h_2(\eta)+\eta\log_2(m-1)$ bits of entropy. The fraction bound also survives seed averaging.

\sect{Identical observations, different answers at a seed}
For a uniform seed $J$ independent of the shifts, the following three rules give the same uniform distribution on the supported pairs. Entries at right are in units of $\log_2m$ for $m>1$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}\toprule
$A$&$B$&$L_A$&$L_B$&$K$\\\midrule
$J$&$J+D$&0&1&0\\
$J-D$&$J$&1&0&0\\
$J+X$&$J+Y$&0&0&1\\\bottomrule
\end{tabular}
\end{center}
Mixing these rules with the choice included in the seed fills the equality triangle. Thus dependence at known seed need not signal in the observed law. With fixed controls an atom of the full varying input maps to one word. Its mass is at most $2^{-N}$ for $N$ fair independent bits. One seed law serving all $N$ must be atomless.
\newpage
\sect{Which weight is conserved?}
The preceding results start with weights. For a free massless spinor, conservation itself restricts their form. Holland \cite[Eq.~(2.28)]{02-holland} treats the Dirac four-current under state dependence and transformation assumptions. We use a different set of tests on independent Weyl slots. They require no differentiation of the current as a function of the state.

Let $z\in(\mathbb C^2)^{\otimes n}$ with $n\ge1$. For one slot and a spatial unit direction $r$, write $S=r\cdot\sigma$ on that slot, with $\sigma$ the Pauli matrices. The free equation for variation only along coordinate $s$ in that direction is $\partial_t z=-S\partial_s z$. Take a real density $D(z)\ge0$ and directional current $J(z)$, both zero at zero, without explicit spacetime or derivative dependence.

Use profiles $z=z_0+\chi(s\mp t)x$ where $Sx=\pm x$ and $\chi$ is a smooth step from zero to one with constant tails. Assume the two fields on each profile are locally integrable and $\partial_t D+\partial_s J=0$ in distributions. In the traveling coordinate this says $J\mp D$ has zero distributional derivative. The values on the two plateaux must agree. Thus
\[
        J(z_0+x)-J(z_0)=\pm[D(z_0+x)-D(z_0)] .
\]
For opposite eigenvectors $x,y$ compute $J(x+y)$ by adding them in either order. Equating the answers yields
\[
       D(x+y)=D(x)+D(y),\qquad J(x+y)=D(x)-D(y).
\]

\begin{theorem}
If the density splits as above on the two eigenspaces of the polar and all equatorial directions in each slot, then
$D(z)=C\sum_j |z_j|^2$ for some $C\ge0$.
\end{theorem}
The polar splits separate the bit strings $j$ one bit at a time. Thus $D$ is a sum of nonnegative one-coordinate functions. Let $f,g$ belong to two strings differing at a single bit. For $|x|=|y|$ the vectors $(x,y)$ and $(x,-y)$ lie in opposite eigenspaces of an equatorial Pauli operator because $y/x$ is a phase when $x\ne0$. The zero case is immediate.
\newpage
\sect{Why the scalar is common}
Adding this pair, or negating the second vector first, gives
\[
 f(2x)=2f(x)+g(y)+g(-y),\qquad
 g(2y)=2g(y)+f(x)+f(-x).
\]
Set $y=x$ and add the equations at opposite arguments. The even parts of $f,g$ coincide. Consequently $f(2x)=3f(x)+f(-x)$. The even part scales by four under doubling and the odd part by two. Positivity bounds the absolute odd part by the even part. Applying this at $2^{-k}x$ and multiplying by $2^k$ forces the odd part to vanish. The same holds for $g$.

Now $f=g$, and the first equation for general $|y|=|x|$ gives $f(x)=f(y)$. Write $f(x)=F(|x|^2)$. The phase-one split of $(x,x)+(y,-y)$ yields
\[
 f(x+y)+f(x-y)=2f(x)+2f(y).
\]
Taking $x=\sqrt s$, $y=i\sqrt t$ gives $F(s+t)=F(s)+F(t)$ on the positive ray. Nonnegativity makes $F$ increasing in the weak sense. Rational bracketing gives $F(s)=sF(1)$. Every two bit strings are connected by single-bit changes, so all coefficients agree. \hfill$\square$

The difference formula for $J$ gives $Cz^\dagger S z$ by spectral projection. If separate conservation holds for every tensor component with a time index in the tested slot, repeat with the other indices fixed. The already inserted operators commute with the new projections, so the difference inserts the next Pauli matrix. This recovers the tensor $Cz^\dagger(\bigotimes_k\sigma_{\mu_k})z$, $\sigma_0=I$. Currents depending on wave derivatives require separate analysis.

\sect{The boundary of the flux argument}
For a single pure two-component spinor the spatial current has magnitude equal to the density. A distribution of velocities of norm at most one with this unit mean must concentrate on that direction, by projection along the mean. This argument excludes nodes. In many slots an entangled spin tensor generally admits no joint distribution of causal tangents reproducing every cut. Such a distribution would express the spin state as a mixture of products of qubit states $(I+v\cdot\sigma)/2$, by Pauli inversion.
\newpage
\sect{What an identity circuit moves}
Take compactly supported ready packets and translate far enough for disjoint cells. Use the dispersionless von Neumann impulsive limit $\tau\ll m_{\rm ptr}\Delta x^2/\hbar$ for pointer mass $m_{\rm ptr}$ and packet width $\Delta x$. We neglect free Schrödinger spreading and any instantaneous tails of the Hegerfeldt kind.
The current calculation supplies no rule for the actual positions of detector pointers. Consider instead a specified deterministic transport. For a pulse $g(t)D(-i\partial_x)$ with Hermitian $D$ independent of $x$, only $x$ moves. Use velocity $g\Psi^\dagger D\Psi/(\Psi^\dagger\Psi)$. Integrating the continuity equation from the left boundary preserves the cumulative rank of $x$ conditional on all spectator positions. Take the inverse conditional distribution as the transport rule, with absolute continuity of the actual ensemble relative to the reference law to discard null boundaries.

Two ready packets have ranks $u,v\in[0,1)$, the latter conditional on spectators $r$. Their internal resource is an independent Bell pair in the wavefunction. The actual ranks may be correlated. A split translates branches into ordered disjoint cells. A rank in a cell interval of length $p$ is recentered at its left endpoint and divided by $p$. A merge inverts this rescaling with the conditional weights at that step.

Let Alice send label $j$ to cell $j\oplus c$ and Bob send it to cell $j$. Use the hidden time order Alice split, Bob split, Alice merge, Bob merge. If $a=\lfloor2u\rfloor$, Alice first reaches rank $2u-a$. Bob then has a definite cell $a\oplus c$ with internal rank $v$. His separated position makes Alice's merge deterministic. At Bob's final merge both wave branches have equal weight again. The wave is restored and
\[
 L_c(u,v)=(2u-a,(v+(a\oplus c))/2).
\]
For output $u',v'$ recover $b=\lfloor2v'\rfloor$, then $v=2v'-b$ and $u=(u'+(b\oplus c))/2$. Each piece preserves area. If Alice idles, Bob retraces his split.

Berndl et al.\ \cite[Sec.~2]{02-berndl} distinguish equilibrium on a chosen foliation from agreement across spacelike cuts.
Valentini \cite[Sec.~3]{02-val} compares masses of opposite transitions. Goldstein and Struyve \cite[Sec.~4]{02-gs} assume a local equivariant density functional. Here a fixed input law is tested under different programs. The comparison requires the stated interleaving, faithful final cell readings and preparation independent of these choices. Completing both of Alice's pulses before Bob starts would instead give the identity on positions.
\newpage
\sect{One cycle at finite resolution}
Let $\nu_m$ denote the idle law of Bob's first $m$ bits. Averaging the two active laws prepends an independent fair bit pointwise, regardless of Alice's rank. At depth $m$ this maps the idle prefix law at depth $m-1$ to $K\nu_{m-1}$, where $(Kp)(bw)=p(w)/2$. Write $U_m$ for the uniform law.
\begin{theorem}
Assume compact ready packets, disjoint translated supports in the dispersionless impulsive limit $\tau\ll m_{\rm ptr}\Delta x^2/\hbar$, the specified rank transport, and $\mu\ll |\Psi|^2\,dx\,dr$ for the full configuration law (excluding singular measures, including singular fractal laws). If each active law at depth $m\ge1$ differs from idle by at most $e$ in TV, then $\mathrm{TV}(\nu_m,U_m)\le me$. The coefficient is attained for every $0\le e\le(2^{m+1}-2)^{-1}$.
\end{theorem}
Projecting to any shorter prefix preserves the error bound. The averaged law therefore costs at most $e$ at every step. Since $K$ preserves TV and carries one uniform law to the next, the triangle inequality adds at most $e$ per bit.

For equality let $B$ vanish on the empty word and put
\[
 B(bw)=B(w)/2+(-1)^b\,{\bf1}\{w=b^{|w|}\}.
\]
Summing over the last bit returns the parent value by induction, starting with $B(0)+B(1)=0$. At depth $k$ the absolute value is at most $2-2^{1-k}$. Thus $\nu_k(w)=2^{-k}+eB(w)$ gives consistent probabilities through depth $m$. In the two constant words the added terms have the same sign as the inherited terms whenever those are nonzero. Consequently the sum of absolute values increases by two per level, giving TV exactly $me$. Make Bob uniform within each last cell and give Alice an independent fair leading bit. Either active program then has law $K\nu_{m-1}$ and costs exactly $e$. \hfill$\square$

\sect{Repeated pulses}
With $m$ active unmasked steps, Bob's first $m+n$ digits are Alice's first $m$ reversed followed by his own first $n$. An average over masks on all $m+n$ steps makes this prefix uniform at each initial pair. The distance from the first schedule with $n$ final idles is exactly the original joint prefix distance from uniform, by permutation. The identity survives adjoining a spectator label with its original marginal. Thus checking every depth forces joint uniformity independent of the protected spectators.
\newpage
\sect{Can separate sectors have the wrong weights?}
Even exact conditional ranks can leave a spectator marginal undetermined. Consider two uniform squares $[0,1]^2,[2,3]^2$ of equal reference mass but actual masses $3/4,1/4$. Both coordinate conditionals are correct. Moving the upper square down by two aligns the spectator coordinates. The idle lower-half probability is now $3/4$, while the average active probability is $1/2$.

In fact a countable set of shears suffices. Let $g,u$ be Bob's reference and actual Lebesgue densities at $(x,r)$ with $r\in\mathbb R^{d-1}$, $u=0$ wherever $g=0$. Allow every rational vector $s$ in the shear $z=r-sx$ before the pulse. Conditional translation with velocity $-s_j x$ in each spectator coordinate transports both densities to $g_s(x,z)=g(x,z+sx)$ and similarly $u_s$.

Require exact agreement of idle and both active programs on all finite rank and spectator cells at each such shear. Averaging the programs prepends a fair digit independently of the spectator event. Iterating the equality of laws fixes every prefix jointly with that event. Inverse conditional ranks then give
\[
 u_s(x,z)g_s(x',z)=g_s(x,z)u_s(x',z)
\]
almost everywhere. The density maps vary continuously in $L^1$ with $s$, first by approximation with continuous compactly supported functions and then by the unit Jacobian. For each real $s$, along a rational sequence take a subsequence giving almost everywhere convergence for both densities. The displayed equality passes to this limit. Tonelli now allows integration over $s$. Off $x=x'$ the change $(z,s)\mapsto(r,r')$ has absolute Jacobian $|x'-x|^{d-1}$. Hence $u/g$ agrees at almost every pair of independent reference points. Normalization forces $u=g$ almost everywhere.

The input law must be fixed before the shear choice. Nothing here fixes the law of a preparation with the auxiliary resources removed. Even in equilibrium the unmasked rank map is a two-sided Bernoulli shift. Finite cylinders become independent after separation, hence the shift is mixing by approximation. A measurable event invariant under that loop has probability equal to its square. Identifying the loop with identity on hidden records would therefore lose every nonconstant binary record of the ranks.
\newpage
\sect{What a classical switch can reveal}
A laboratory receives a classical port $i$ and sends a control bit $F(i)$. A program can inspect both proposed answers before choosing the control. We use the normalization test of Baumeler and Wolf \cite[Definition 3 and Theorem 2]{02-bw}. The same table of weights must be used when a program changes. The following bounds concern this access model.

\sect{Two parties}
Let $p_{xy}(i,j)$ be four normalized tables with signs $a_x(i),b_y(j)$. For all programs require
\[
 \left|\sum_{ij}p_{F(i),G(j)}(i,j)-1\right|\le\epsilon.
\]
Write $\Delta=p_{00}-p_{01}-p_{10}+p_{11}$. Alternating $F,G$ with their complements gives $|\sum lm\Delta|\le4\epsilon$ for any local signs $l,m$, by taking $l=(-1)^F,m=(-1)^G$.

Define $(-1)^f=a_0a_1$, $(-1)^g=b_0b_1$, $R=(-1)^{f+g}$ and $H=a_0b_0(-1)^{fg}$. In one cell the four signs $(-1)^{xy}a_xb_y$ agree with $H$ except at $(1-g,1-f)$. Hence the CHSH score satisfies
\[
 S=\sum_{ij}\sum_{xy}(-1)^{xy}a_xb_y p_{xy}=\sum_{ij} H(2p_{gf}-R\Delta).
\]
Since $2HR=-a_0b_0+a_1b_0+a_0b_1+a_1b_1$, the second term costs at most $8\epsilon$. Expanding the indicators for $x=g,y=f$ gives
\[
 2\sum p_{gf}=2+2d_A+2d_B+\tfrac12\sum R\Delta ,
\]
where $d_A$ averages $P_{0y}(g=0)-P_{1y}(g=0)$ over $y$, and $d_B$ interchanges parties. Thus $|S|\le2+2|d_A|+2|d_B|+10\epsilon$. The proof uses just five sign pairs and their complements.

\sect{A sharp defect}
Draw a fair sign $r$ independently of flags $f,g$ with probabilities
$[5+(-1)^{f+g+x+y}]/20$ per pair. Set $a_k=r(-1)^{f(k+x)}$ and $b_k=r(-1)^{xy+g(k+y)}$. Both port marginals are uniform and $S=4$. For each of the $16^2$ program pairs sum the selected weights in units of $1/40$ over the 16 port pairs. The largest absolute deviation from 40 is 8, as checked by the accompanying integer or rational enumeration. Hence $\epsilon=1/5$ suffices.
\newpage
\sect{Three parties and two kinds of receiver}
Each port consists of two signs $i_0,i_1$. For each of eight settings $x$ let $p_x$ be the law of the three ports. Require exact normalization after selecting entries according to every triple of local programs. Change one sender's program while holding the others fixed. Maximize total variation over programs and roles for the joint port law of the other two sites ($\delta_2$) or just one of them ($\delta_1$). Write $\eta$ for the pair maximum restricted to constant programs at all sites.

For even $e$ score $Q_e=(-1)^{|e|/2}\prod_l i^{(l)}_{e_l}$. Let $V$ be the mean score at the four matching settings. A sign occurs twice in $\prod_e Q_e$, so this product is $-1$.
\begin{theorem}
At $0\le V\le1$ put $w=(2V-1)_+$. A triple of upper limits on $(\eta,\delta_2,\delta_1)$ is feasible exactly when it dominates, component by component, the following triple for some $0\le h\le1$.
\[
 \left(\frac{wh}{3},\quad
       \max\left\{\frac{wh}{3},\frac{w(2-h)}6\right\},\quad
       \frac{w(1-h)}{12}\right).
\]
\end{theorem}
In particular, at full visibility the least pair signal is $2/9$ at $h=2/3$, with single signal $1/36$. Suppressing the single signal completely costs pair signal $1/3$. For $V>1/2$ (so $w>0$), passive pair invariance forces $h=0$.

\textit{Lower bounds.} Alternate the eight normalizations obtained by giving each lab either constant zero or the indicator of one port value. Only that port triple survives, so $\sum_{x\ {\rm even}}p_x=\sum_{x\ {\rm odd}}p_x$ entrywise. Alternating at two sites gives zero mixed difference of their pair marginal at fixed third control.

Average $E_{p_x}Q_e$ over adjacent odd $x$ to define $a$ and over other even $x$ to define $b$, with uniform $e$ in both averages. Put $T_l=i^{(l)}_0i^{(l)}_1$. Average $(-1)^{x_k}E_{p_x}T_lT_m$ over uniform settings and unordered pairs $l,m$ with remaining site $k$ to define $p$. This is an average of half differences of sign expectations, hence $|p|\le\eta$.
\newpage
\sect{Two comparisons at the receiver}
For $f$ differing from $e$ at $l,m$,
$Q_e Q_f=-(-1)^{e_l+e_m}T_lT_m$. Restricting uniform settings to even ones multiplies weights by $1+(-1)^{\sum x_l}$. The mixed difference cancels the first term. The mean product at $x=e$ is therefore $-p$. At odd $x$ with $e$ its complement the mean is $p$, since both exponent bits reverse.

Write $q=Q_e$ and $N=\sum_{f\ne e}Q_f$. Pointwise $N(1-q)\le3(1-q)$ and $N(1+q)\le1+q$ by the negative fourfold product. Average the first at matching even settings and the second at complementary odd settings. In the latter average $N+q$ has mean $V+3b$ by entrywise equality. Thus
\[
 b\le1-V-p,\qquad 6a\le1+V+3b-3p .
\]
For adjacent settings let the changed site use its even control when its even-entry sign is positive, the other control otherwise. Subtract the complementary program. Multiplying by the two receiving signs and the test prefactor gives exactly the change in the $Q_e$ expectation between the two settings. Its magnitude is at most $2\delta_2$.

Next use those sign programs at two sites. Alternate the four expectations of the third sign with prefactor. This gives the mixed difference of the $Q_e$ expectation on the face, of magnitude at most $4\delta_1$ by two single-sender comparisons. Averaging gives
\[
 \delta_2\ge\frac{V-a}{2}\ge\frac{2V-1}{3}+\frac p2,\qquad
 \delta_1\ge\frac{V-2a+b}{4}\ge\frac{2V-1+3p}{12}.
\]
Use $\delta_2\ge\eta\ge -p$ and choose $h=\min(1,3\eta/w)$ when $w>0$.

\sect{A matching family}
At $V=1$ assign each port triple the following weights in units of $1/192$, indexing the odd settings by the complement $\bar e$ of $e$.
\[
 W_e=3+3q+hN+hqN,\qquad W_{\bar e}=3+(1+h)N-hqN .
\]
For $q=1$, $N$ is $1$ or $-3$. For $q=-1$ it is $3$ or $-1$. All entries are nonnegative and $W_e$ vanishes for $q=-1$. Each nonconstant sign monomial has zero sum over ports, giving mass one for constant programs.
\newpage
\sect{Checking every program}
Take the first site as sender by symmetry. Write the receiving ports as $(b,bu),(c,cv)$ and their programs as signs $Y(b,u),Z(c,v)$ encoding the controls $y,z$ by $(-1)^y,(-1)^z$. Set $\tau=uv$. For sender program sign $\Omega(i)$ the pair difference against its complement, multiplied by 48, is
\[
 D=\tfrac14\sum_i\Omega(i)(W_{0yz}-W_{1yz}).
\]
Expanding the four tests $bc(i_0,-i_0uv,-i_1v,-i_1u)$ gives, for $\Omega=1,i_0,i_1,i_0i_1$ respectively,
\begin{align*}
 L&=-2h\tau,\\
 M&=bc[1-\tau+(1+\tau)(1-h)(Y+Z)/2],\\
 P&=bcu[1+\tau-(1-\tau)(1-h)(Y-Z)/2],\qquad 0.
\end{align*}
Each sums to zero over all 16 receiver pairs by a free sign. These functions of the sender span all programs. A difference between arbitrary programs is half the difference of their two complementary contrasts. Hence every program triple normalizes, and it suffices to bound complementary contrasts.

The pair TV is $\sum|D|/96$. For $L$ this gives $h/3$. For $M,P$ the absolute value is 2 on half the cells and at most $2(1-h)$ elsewhere. The remaining programs up to sign differ from a constant in one place. Their contrast is $(\sigma L+\alpha M+\beta P)/2$ for signs $\sigma,\alpha,\beta$. Its sign when nonzero is $\beta bcu$ at $\tau=1$, $\alpha bc$ otherwise, since the smaller terms cost at most $h+(1-h)$. Thus
\[
 |D|=1+\tfrac{h\sigma bc}2[\alpha(1-\tau)-\beta u(1+\tau)]
     +\tfrac{\alpha\beta(1-h)}2(vY+uZ).
\]
The sum is 16. For one receiver, sum over $c,v$ first. Only the $Z$ terms survive, giving at most $2(1-h)$ per $(b,u)$, also for the half combinations. This proves all three upper bounds.

For $V=1/2$ take the uniform law on the 32 port triples losing just one test. Indeed each of four losses leaves three free signs, since the four binary parity equations have rank three. Use this law independent of settings. Mix in the constructed process at weight $w$ above half visibility, or dilute the local law with uniform noise below half. \hfill$\square$
\newpage
\sect{Conditional laws of the singlet}
For projective spin tests the singlet is not extreme among no-signaling laws. Cerf et al.\ \cite{02-cerf} simulate it with shared randomness and one PR box. At fixed shared directions each local output is the fair box bit up to a relabeling, so the conditional law still cannot signal. The conditional parity is definite. For perpendicular settings both parities occur with equal probability after averaging. Splitting the seed according to that parity gives distinct no-signaling laws even on the full setting space. It predicts a joint parity without predicting either local bit. For finite Bell scenarios de la Torre et al.\ \cite[Result~1 and Appendix, Thm.~1]{02-torre} constrain maximal randomness by counting zeros at extreme points. Their finite count alone does not treat a continuum.
\newpage
\sect{Scope and boundary cases}
\small
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Three labels & Binary complementation alone permits nonlinear responses such as $f(t)=t^2/(t^2+(1-t)^2)$.\\[4pt]
Independent seed & A seed containing both shifts can reproduce exact support with zero conditional costs.\\[4pt]
Specified velocity & A different transport law can change the echo map.\\[4pt]
Adaptive port access & Constant controls alone conceal the masked cyclic signal.\\[4pt]
Objective collapse & Reversing a microscopic two-qubit CNOT does not establish reversal of a macroscopic pointer or observer. Assuming such an echo would prejudge a test of GRW or CSL.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
A comparison family exceeding the TV limit, a table with more than $1/k$ of cells in the stated tail, or a nonquadratic density obeying all splits would refute Theorems 1--3 respectively. For Theorem 4 test the same cells after both active masks. For Theorem 5 a normalized fixed table below the cost region would suffice.
\sect{Verification}
Run \texttt{python3 verify.py} for the event grids, shift tables, Pauli jumps, echo masks and switches. The Lean namespace is \texttt{F02}. No external axioms are used.

{\small\begin{tabular}{@{}p{.19\linewidth}p{.78\linewidth}@{}}
1. Events & \texttt{optimalTV}, \texttt{sharpMenus}, \texttt{boundedWalk}, \texttt{allSizes}\\
2. Shifts & \texttt{shiftBudget} in nats, \texttt{shiftTail} on a fixed table\\
3. Current & \texttt{weylDensity}, \texttt{spinorPair}, \texttt{fluxSplit}, \texttt{weylAxes}\\
4. Echo & \raggedright\texttt{echoBudget}, \texttt{biasCost}, \texttt{biasRange}, \texttt{biasProject}, \texttt{baker}, \texttt{echoWord}, \texttt{maskPermutation}\tabularnewline
5. Ports & \texttt{ghzCosts}, \texttt{ghzFace}, \texttt{ghzRegion}, \texttt{ghzWeights}, \texttt{ghzExpansion}, \texttt{ghzNormalize}, \texttt{ghzPair}, \texttt{ghzSingle}\\
\end{tabular}}

The two-party estimate is \texttt{switchBound}. Seed averaging, the traveling-profile argument, continuous transport, passage to setting averages and mixing are on paper.
\begingroup\footnotesize\setlength{\parskip}{0pt}\let\oldbib\thebibliography\renewcommand{\thebibliography}[1]{\oldbib{#1}\setlength{\itemsep}{1pt}}

\endgroup
\clearpage\endgroup

%% file: sections/03.tex
% Adapted from papers/manuscripts/03_network_and_povm_boundaries/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 03}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{03  Two sources near the quantum boundary}{qf03}
{\LARGE\bfseries Two sources near the quantum boundary\par}
\medskip
{\color{ink}\large One accurate hub setting limits all the others. The error in the resulting test can grow as the square root of the calibration error. Two qubits per link and one random bit suffice to exhibit this loss.\par}

\sect{A test on measured correlations}
Independent sources connect Alice and Charlie to a common hub. Alice and Charlie each choose one of two settings $x,z$. The hub chooses $y$ from a finite set. Choices are free and there is no communication. All outcomes are signs. Write
\[
  T^y_{xz}=E[ABC\mid x,y,z].
\]
We allow finite-dimensional quantum sources and binary POVMs. We test only these moments. The law $(1+abcT^y_{xz})/8$ is equivalent for feasibility. Multiply the outputs by $U,UV,V$ using independent fair signs shared on the respective links. This removes every lower moment.

\begin{theorem}
Fix $t^2+s^2=1$, $ts\ne0$. From one setting form
\[
 e=1-tT^0_{00}-sT^0_{11}+\tfrac32\min(|T^0_{01}|,|T^0_{10}|).
\]
Then $e\ge0$. If $\eta=12e/(ts)^2<1/2$, every $M=T^y$ obeys
\[
 \|M_{\cdot0}\pm M_{\cdot1}\|_2
 \le (1+\sqrt\eta/2)(1+2\sqrt\eta)
\]
for both signs, or all obey the corresponding row bounds. A single orientation works throughout. At $e=0$ these tests suffice. The exponent $1/2$ cannot be increased uniformly.
\end{theorem}

For $T^0=I/\sqrt2$ the next matrix can have every entry equal to $b$ precisely for $|b|\le1/\sqrt8$. Taken separately the two matrices pass a common covariance test even at $b=1/2$. Thus measurements at one hub can distinguish two models that agree on every setting tested in isolation.

The proof uses an exact description for several hub settings. We then give a cheaper test for a single setting, an exact classical distance and an example with retained source flags.
\newpage
\sect{A common set of directions}
Use independent finite labels $i,j$ with probabilities $p_i,q_j$. Their matrices $L_i,R_j$ have two rows each, all unit vectors in the real plane. The criterion for $k$ settings is
\[
 T^y=E[L_i H^y_{ij} R_j^\top],\qquad \|H^y_{ij}\|_*\le1,                 \tag{1}
\]
where the norm sums singular values. Only $H$ can depend on $y$.

\textbf{Necessity.} Dilate each outer contraction $A$ to a reflection with diagonal blocks $A,-A$ and both off-diagonal blocks $\sqrt{I-A^2}$. Embed the state in the first summand of the common doubling. For two reflections $D,E$, the unitary $DE$ is conjugated to its inverse by $D$. An eigenvector and its $D$ image span an invariant space of dimension at most two. Iterate on its orthogonal complement. This is the local reduction behind two-setting qubit results \cite{03-qm}. A global mixture of extreme correlations could correlate the sources.

Pinch both leaves into these blocks. This preserves all probabilities and the labels are independent. In an irreducible qubit block take the Pauli plane $P=(X,Y)$ containing both axes. A scalar block uses a fixed $X$ eigenstate and signed $X$ tests. In each label pair the two subnormalized outer states $S_\pm$ for the hub results sum to $\rho_i\otimes\sigma_j$. Set $\Delta=S_+-S_-$ and $H_{kl}=\tr[\Delta(P_k\otimes P_l)]$. This gives the formula in (1).

For complementary strings $a,b$ equal to $00,11$ or $01,10$, positivity and Cauchy--Schwarz give
\[
 |\Delta_{ab}|\le\sum_\pm\sqrt{(S_\pm)_{aa}(S_\pm)_{bb}}
 \le\sqrt{p(1-p)q(1-q)}\le\tfrac14,
\]
where $p,q$ are the probabilities of the first string's two local bits. Write $H=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$. The two squared moduli times 16 are
\[
 (A-D)^2+(B+C)^2,\qquad (A+D)^2+(B-C)^2.
\]
Their maximum is $\|H\|_F^2+2|\det H|=\|H\|_*^2$. This proves the bound even for singular local states.
\newpage
\sect{Realization and finite labels}
Conversely send a Bell pair and a copy of the label along each link. The leaves measure the indicated axes. On the two central qubits take the sign observable
\[
 \left(\sum_{kl} H_{kl}P_k\otimes P_l\right)^\top .
\]
Its only nonzero entries can connect complementary strings. The two off-diagonal amplitudes have squared moduli given by the last two expressions on page 2. Thus it is a contraction. The transpose in the Bell identity and Pauli orthogonality give exactly (1).

Holding one law fixed, the other takes a convex combination in $\mathbb R^{4k}$. Above $4k+1$ terms there is an affine dependence. Move along it to zero out a weight. Repeat on both sides in sequence, as in classical cardinality arguments \cite{03-card}. The bounded label model is compact, hence includes limits of finite-dimensional realizations.

\sect{Proof of Theorem 1}
Transpose if necessary to make $|T^0_{01}|$ the smaller cross entry. Denote the two row overlaps by $u_i,v_j$ and their means by $U,V$. Stack $L_{ix}\otimes R_{jz}$ over label pairs with weights $\sqrt{p_iq_j}$, treating rows as vectors. Call the resulting unit vectors for $00,01,11$ respectively $A,B,D$. Stack the anchor matrices $H^0_{ij}$ with the same weights into $K$. Then $\|K\|\le1$ since $\|H\|_F\le\|H\|_*$. The three inner products with $K$ are the three observed entries. Also
\[
 A\cdot B=V,\qquad B\cdot D=U,\qquad A\cdot D=UV .
\]
Set $r=tT^0_{00}+sT^0_{11}$ and $c=tV+sU$. Expanding a square gives
\[
 0\le\|K-tA-sD+cB\|^2
 \le2(1-r+cT^0_{01})-t^2V^2-s^2U^2 .
\]
Since $|c|\le\sqrt2<3/2$, the last two squares sum to at most $2e$. In particular $tsUV\le e$ and $|U|,|V|\le\sqrt\eta$.

The means alone say little about the directions in a typical block. We next control their second moments using both singular values.
\newpage
\sect{Why the same orientation works}
Suppress indices. Let $h\ge l$ be the singular values of $L^\top\operatorname{diag}(t,s)R$ and put $d=tsuv$. Then
\[
 h^2+l^2=1+2d,\quad h^2l^2=t^2s^2(1-u^2)(1-v^2).
\]
A rank-one expansion of $H^0$ by singular values gives $r\le E h$ by (1). Since $|d|\le1/2$ and $h\le\sqrt2$,
\[
 1+d-h=\frac{d^2+l^2}{1+d+h}\ge\frac{d^2+h^2 l^2}{6}.
\]
Let $P=Eu^2,Q=Ev^2$. Taking expectations, using independence and $1+tsUV-r\le2e$, gives
\[
 PQ+(1-P)(1-Q)\le\eta.
\]
The left side is at least $\min(P,1-P)$ and likewise for $Q$. It is at least $1/2$ when $P,Q$ lie on the same side of $1/2$. After exchanging parties if needed we have $P\le\eta$ and $1-Q\le\eta$.

For any further menu, the triangle inequality bounds the column combinations by $E\|L\|_{\rm op}\ E\|R_0\pm R_1\|_2$ where the subscripts denote rows. Indeed $\|H^y\|_{\rm op}\le1$ and the two factors are independent. Use
\[
 \sqrt{1+|u|}\le1+|u|/2,\qquad
 \sqrt{2(1\pm v)}\le1\pm v+\sqrt{1-v^2}.
\]
Cauchy--Schwarz and $|V|\le\sqrt\eta$ give the stated bound.

\textbf{Equality.} When $e=0$ the left axes are orthogonal almost surely, the right ones collinear with fair relative sign. For sufficiency take orthogonal left axes and share a fair right sign $j$. The right leaf returns $j^z$. On its half of a left Bell pair the hub measures along $M_{\cdot0}+jM_{\cdot1}$ for each requested $M$, using the transposed axes. Its length is at most one. Averaging gives both columns exactly, including the anchor. Transpose throughout for the other orientation.
\newpage
\sect{How fast the bound can deteriorate}
Let $r^2+z^2=1$ with $r,z\ge0$. Write $W=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ and $L=W/\sqrt2$. Use two equiprobable right labels with
\[
 R_+=W\operatorname{diag}(r,z),\qquad R_-=W\operatorname{diag}(z,r).
\]
For the first hub setting take $H^0_+=\operatorname{diag}(1,0)$ and $H^0_-=\operatorname{diag}(0,1)$. For the next use $\operatorname{diag}(1,0)$ in both blocks. Multiplication gives
\[
 T^0=rI/\sqrt2,\qquad T^1=\frac{r+z}{\sqrt8}
 \begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Here $e=1-r$. Either orientation has sum norm $r+z=1+\sqrt{2e-e^2}-e$. This proves the rate claim. We do not assert optimal constants.

\sect{One fixed hub measurement}
The single-setting version admits a smaller description. For $a,b\in\{+1,-1\}$ form the Walsh coefficients
\[
 D_{ab}=\tfrac14\sum_{xz}a^xb^zT_{xz},\qquad T_{xz}=\sum_{ab}a^xb^zD_{ab}.
\]
Choose probability vectors $p,q$ on the two signs. The necessary and sufficient quantum condition is
\[
 D_{ab}=\sqrt{p_a q_b}\,F_{ab},\qquad\sum_{ab}F_{ab}^2\le1               \tag{2}
\]
for some such choice. For classical independent sources replace (2) by $|D_{ab}|\le p_a q_b$. Indeed one can include private randomness in each classical source. The deterministic outer responses are signs times $a^x,b^z$. Absorb both signs into the hub mean and condition on the two labels. Conversely use conditional mean $D_{ab}/(p_a q_b)$ on supported cells.

For (2) take the half-sum and half-difference of the rows of each $L_i$. They are orthogonal with lengths $\alpha_{ia}$ whose squares sum to one. Define $\beta_{jb}$ for $R_j$ likewise. Complete missing axes arbitrarily to orthonormal bases.
\newpage
\sect{One Bell pair suffices}
Write $G_{ij}$ for $H_{ij}$ in these bases. Then
\[
 D_{ab}=E[\alpha_{ia}\beta_{jb}(G_{ij})_{ab}],\qquad
 D_{ab}^2\le E[\alpha_{ia}^2]E[\beta_{jb}^2]E[(G_{ij})_{ab}^2].
\]
Use the first two expectations as $p_a,q_b$. Put $F_{ab}=0$ on zero cells. The Frobenius bound in (1) proves (2).

For attainment let the left axes be $(\sqrt{p_+},(-1)^x\sqrt{p_-})$. The vectors $k_b=\sqrt{q_b}F_{\cdot b}$ satisfy $\sum_b\|k_b\|\le1$ by Cauchy--Schwarz. Choose right probabilities $\pi_b\ge\|k_b\|$ summing to one. Return $b^z$ on the right. On the left Bell half at the hub measure along $k_b/\pi_b$ in the transposed basis, omitting zero weights. This gives exactly the inverse Walsh transform.

Equivalently the auxiliary response $D_{ab}/(p_aq_b)$ has mean square at most one. Its magnitude can exceed one. It is a projection coefficient. The corresponding covariance test uses four products of simulated independent sign pairs. Their Gram matrix is $G(U)\otimes G(V)$ where $G(w)$ has diagonal one and off-diagonal $w$, and $U,V$ are the two mean relative signs. Appending a unit hub vector with products $T_{xz}$ is possible precisely under (2), by projecting onto the four orthogonal Walsh modes and adding an orthogonal residual. This matched-product hypothesis goes beyond the separate intensity fluctuations of macroscopic locality \cite{03-ml}. With $U=V=0$ it requires only $\sum T_{xz}^2\le1$, explaining the example on page 1.

\begin{theorem}
For $T=\operatorname{diag}(t,s)$ in the probability square, the masked law
\[
 P_T(a,b,c\mid x,z)=(1+abcT_{xz})/8
\]
is quantum exactly when $t^2+s^2\le1$. Its minimum distance to a bilocal law in maximum setting-wise total variation is
\[
 \tfrac12\max(0,\sqrt{|t|+|s|}-1).
\]
\end{theorem}
For necessity use the projection on page 3 with $(t,s)$ normalized. One zero cross entry suffices. For attainment use the fair sign construction on page 4. At the origin use independent fair outputs.

The independent sign masks on page 1 preserve bilocality and contract total variation. Thus the distance of $P_T$ is also the minimum over all completions of $T$. An unmasked law can be farther away because of its lower-order moments.
\newpage
\sect{The closest classical law}
Relabel to take $t,s\ge0$. When $t+s\le1$, use a fair right sign $j$ and two independent fair left signs $a_0,a_1$. Report $a_x,j^z$ and draw a hub sign with mean $ta_0+sja_1$.

Otherwise let $p=\sqrt{t+s}/2$. Then $D_{++}=D_{--}=p^2$. At distance $\epsilon$ let their new values be $I,J$. Each correlation changes by at most $2\epsilon$. The sum and difference of the two coefficient changes each average two correlation changes, so
\[
 |I-p^2|+|J-p^2|\le2\epsilon.
\]
In a bilocal law there are $a,b\in[0,1]$ with $|I|\le ab$ and $|J|\le(1-a)(1-b)$, by the classical criterion on page 5. This specializes the independent-source inequality of Branciard et al.\ \cite{03-p0}. Set
\[
 u=\min(p,(a+b)/2),\qquad v=\min(p,1-(a+b)/2).
\]
The coefficient errors are at least $p^2-u^2,p^2-v^2$. Since $u+v\le1$ and both are capped by $p\ge1/2$, the squares sum to at most $p^2+(1-p)^2$ by moving mass to the larger coordinate. Hence $\epsilon\ge p-1/2$.

For equality take both plus probabilities $p$ independently. Use the coefficient matrix
\[
 \begin{pmatrix}p^2&(t-s)/4\\ (t-s)/4&(1-p)^2\end{pmatrix}.
\]
It satisfies the classical bounds since $|t-s|\le2-4p^2\le4p(1-p)$. Inversion subtracts $2p-1$ from the diagonal and adds it to both off-diagonal entries. Masking makes each distance exactly $(2p-1)/2$.

\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.28\linewidth}p{.66\linewidth}@{}}
\toprule
Assumption & What can change\\\midrule
Independent links & A shared seed reaches the square corners.\\
Common sources & Repreparing for each hub setting admits the incompatible pair on page 1.\\
Separate flags & Joint selection on equality of two fair bits leaves a common seed.\\
\bottomrule
\end{tabular}

An unrestricted shared seed can realize the entire square. Draw fair $a_0,a_1,b$ independently and independent noises $n_0,n_1$ of means $t,s$. Report $a_x,b,ba_zn_z$. Source independence is essential to both conclusions. CE11, \emph{A Bell test on eight noisy singlets}, gives a separate one-pair sampler for three fixed Pauli axes in Theorem~2.
\newpage
\sect{Replacing the classical link}
For $t=s=1/\sqrt2$ use two Bell pairs, left axes $Z,X$ and central left observable $(Z+rX)/\sqrt2$. Measure $Z$ on the right hub qubit to obtain $r$. On the right leaf, setting zero outputs one and setting one measures $Z$. With each pair independently replaced by white noise with probability $1-v$ the first diagonal is then $v/\sqrt2$ and the second $v^2/\sqrt2$. To make both scale as $v^2$, deliberately flip the constant-setting response with probability $(1-v)/2$. At $v=4/5$ the resulting bilocal score is $\sqrt{\sqrt2\,v^2}\simeq0.9514$, compared with $\sqrt{\sqrt2\,v}\simeq1.0637$ for the coin. Without the extra flip the score is $\sqrt{(v+v^2)/\sqrt2}>1$ at the same visibility. The apparent crossing depends on that extra choice. It establishes no optimization over quantum protocols.

\sect{An additional constraint when flags are kept}
Given two separately generated source flags, undo the masks. Take the conditional triple matrix $\operatorname{diag}(t,s)$ and an unbiased hub. Assume $EA_0=EC_0=\alpha$, $EA_1=EC_1=0$, $E[A_0B]=E[BC_0]=m$ with the other two pair moments zero. Take $t=\alpha m$. Put $\gamma=1-\alpha^2>0$. Use the identity, the centered first observable divided by $\sqrt\gamma$, and the second observable. The last two are orthogonal to identity and have norm at most one. The two single-party sectors of $K$ cost at least $2m^2/\gamma$. In the remaining product sector the diagonal is $(-t/\gamma,s)$. Applying the same orthogonal-vector bound in that sector gives
\[
 s^2+2m^2/\gamma+t^2/\gamma^2\le1 .
\]
At $\alpha=6/11$, $m=3/88$ the added cost is $927/231200$. Taking $s=999/1000$ violates this test while $s^2+t^2<1$. Positivity can be checked directly. With $A,C$ values $i,k$, their probabilities are independent and their means are $a=\alpha(1-x)$ and $c=\alpha(1-z)$. The conditional hub mean is
\[
 [im(1-x)+km(1-z)+ikT_{xz}]/[(1+ia)(1+kc)] .
\]
Its magnitude is at most one by substitution. This construction conditions on independent external labels and makes no claim that adding labels by local processing to a quantum law can take it outside the quantum set.

Compress Hermitian matrices to $\operatorname{supp}(\rho)$ for each leaf state $\rho$ so that $\tr(\sqrt\rho F\sqrt\rho H)$ is a nondegenerate inner product. In an eigenbasis of $\rho$, the squared norm of a contraction is at most one by $2\sqrt{p_i p_j}\le p_i+p_j$ and the row bound. Purify each link at the hub. Expanding in Schmidt bases makes $K$ the transpose of its compressed observable in the product inner product. Centering then gives the orthogonal sectors used above. In the product sector remove the projection of the first right vector onto the second. The zero cross entry preserves the first diagonal and makes the two tested products orthogonal, even for zero vectors.
\newpage
\sect{Test conditions}
At fixed error use upper confidence bounds for $e$ and lower bounds on the norms. A violation must exclude both orientations, possibly with different settings. An observed excess excludes independent quantum sources under the stated sampling assumptions. It cannot separate source dependence from communication or a failed measurement model. The coefficient test concerns triple moments alone. Treat flags as additional outputs whenever the experiment retains them.

\sect{Verification}
Run \texttt{python3 verify.py}. It checks the Pauli entries and the Bell transpose, singular label choices, the exact example approaching the boundary, the classical optimizer and the flagged table. Seeded complex examples check the change of basis separately.

The Lean files \texttt{HubParity} and \texttt{HubWalsh} check the positive-minor bound, norm formula, weighted inequality and coin budget. \texttt{HubGap} and \texttt{HubMenu} check the projection, singular-value loss, independent averages, orientation and transfer bounds. \texttt{HubDistance} checks the distance optimization. \texttt{F03} treats the Schmidt pairing and the disk directly. No external axioms enter these calculations. The local block reduction, interpretation of matrix entries as measurements and compactness argument are analytic steps in this paper.

\sect{Provenance}
Two working notes in \texttt{sources/01-Papers/}, \emph{Two-Source-Records} and \emph{Composition-Boundary}, contain the original distance example, the exact criteria and the equality case. The estimates with a nonzero cross entry, the rate example, the complementary-string proof and the full diagonal distance calculation are developed here. No priority claim is made.
\clearpage\endgroup

%% file: sections/04.tex
% Adapted from papers/manuscripts/04_decoherence_and_branching/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 04}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.04}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{04  Accessible records and history weights}{qf04}
{\LARGE\bfseries Accessible records and history weights\par}
\medskip
{\color{ink}\large A coherent exchange of three copies forbids a common orthogonal refinement even though the state never moves. A different preparation leaves an arbitrarily accurate archive untouched during a two-party Bell test.\par}
\medskip
\sect{An exchange with a fixed state}
Composition of histories places constraints beyond any one final measurement \cite{04-p0,04-p1}. Let a pure state $\psi$ split into orthogonal components $\psi_i=P_i\psi$ with $p_i=\|\psi_i\|^2$ and $p_0p_1>0$. Prepare $\Psi=\psi^{\otimes3}$. Words $w$ label product components $v_w$.

\begin{theorem}
During evolution generated by $H=\sum_{i<j}(I-S_{ij})$, where $S_{ij}$ exchanges whole copies, $\Psi$ is stationary. At time $\pi/3$ the evolved word components and final word components have no common refinement into real-orthogonal descendants.
\end{theorem}
Each exchange fixes $\Psi$, hence $H\Psi=0$. Put $x=v_{001}$, $y=v_{010}$ and $z=v_{100}$. One transposition fixes $x$ and the other two move it to $y,z$. Thus $Hx=2x-y-z$, with the two cyclic versions. For $m=(x+y+z)/3$ we have $Hm=0$ and $H(x-m)=3(x-m)$. At $\pi/3$ the two phases are $1,-1$. Consequently $Ux=2m-x$.

If $Uv_w=\sum_j d_{wj}$ and $v_j=\sum_w d_{wj}$ with distinct cells real-orthogonal, then $\Re\langle Uv_w,v_w\rangle=\|d_{ww}\|^2$. But for $w=001$ both shifted words are orthogonal to it. The overlap is $-p_0^2p_1/3$.

\sect{What is being tested}
A real overlap is a two-time quasiprobability \cite[Eq.\ (2.1)]{04-ha}. The negative entry rules out the indicated ancestry of the component vectors. A definite history defined by a different rule need not obey this refinement. The exchange acts on entire copies, including the records. If a copy escapes, the accessible exchange need no longer permute the whole word.

We give quantitative tests for four related questions. Can an earlier label name the ordering of an almost symmetric preparation? How much Bell correlation can coexist with imperfect untouched records? Can a calibrated click identify an erased event? How much must proposed histories change under a partially informative meter? These use separate preparations.
\newpage
\sect{The mixed-state criterion}
\begin{proposition}
Let $\rho$ be the finite-dimensional accessible density matrix and $P,Q=I-P$ the initial alternatives. For every number of identical independent accessible copies, every intervening unitary and every final projective readout common to the alternatives, the two-time word histories weakly decohere if and only if $B=P\rho Q=0$. Three copies suffice to detect any exception.
\end{proposition}
Weak decoherence requires zero real cross trace between distinct histories. Different final projections are orthogonal. If $B=0$, every off-diagonal word block of $\rho^{\otimes n}$ is zero by factorization, even before applying the unitary.

Conversely let $C$ cyclically permute three copies. The exchange pulse is $U=2(I+C+C^*)/3-I$ since the two nontrivial cyclic characters have phase $-1$ at this time (on the symmetric and alternating sectors the phases are both one). Indeed the transposition sum vanishes on the nontrivial cyclic sectors by summing the three roots of unity. The product density is stationary. For $E=P\otimes P\otimes Q$, $F=C^*EC$, purify to $\Omega$ without acting on its reference. The two histories ending at $E$ have vectors $-E\Omega/3$ and $2EC\Omega/3$. Contracting the cycle in a product basis gives the cross term
\[
 -\tfrac29\tr(EC\rho^{\otimes3})=-\tfrac29\tr(A BB^*),\qquad A=P\rho P.
\]
Since $\rho^2\le\rho$, $A\ge A^2+BB^*$. Hence $\tr(ABB^*)\ge\tr[(BB^*)^2]\ge\|B\|_{\rm HS}^4/\dim\mathcal H$. A nonzero block gives a strictly negative real overlap. This tests projected histories, not a fit to two isolated marginals. Further intermediate splits and later control of the purification change the question.
\newpage
\sect{Guessing an ordered string}
Use $n$ identical copies with finitely many orthogonal labels. A word $w$ gives the ordered outcomes of the product label test. Its count vector $k$ identifies an orbit of $M_k=n!/\prod_i k_i!$ words. A second test projects onto the fully symmetric subspace by averaging all permutations. Call this projection $S$.

Consider any positive ensemble of states on these copies. A classical ensemble label permits a guess of one word before the test is chosen. Write $G$ for the probability of a correct guess, $\epsilon$ for the probability of failing $S$ and $p_k$ for the observed count frequencies. We may insist that the observed word law is uniform within each count, as it is for identical independent preparations.

\begin{theorem}
For every $\lambda\ge0$ the exact maximum at fixed count frequencies is
\[
 \max(G-\lambda\epsilon)=
 \sum_k p_k\,\frac{1-\lambda+\sqrt{(1-\lambda)^2+4\lambda/M_k}}{2}.
\]
The maximum is unchanged if uniformity within counts is imposed.
\end{theorem}

\textbf{Proof.} The count projections commute with both tests, so refine the ensemble by the counts and then into pure states. This can only help the guess. In a fixed count let $P$ project onto the guessed word and put $c=1/\sqrt{M_k}$. For any symmetric vector $v$ of this count all word projections have equal norm. Thus $\|Pv\|=c\|v\|$, also for higher rank labels.

Write $g=\|Px\|$, $a=\|Sx\|$ for a unit vector $x$. The cross term is at most $cga$. Let $r$ be the larger root of $(r-1)(r-\lambda)=\lambda c^2$. Since $r>\lambda$, completing a square gives
\[
 \|(P+\lambda S)x\|^2
 \le g^2+2\lambda cga+\lambda^2a^2\le r(g^2+\lambda a^2).
\]
The second slack times $r-\lambda$ equals $\lambda((r-\lambda)a-cg)^2$. Cauchy--Schwarz now gives $g^2+\lambda a^2\le r$. Subtract $\lambda$ and average. At $\lambda=1$ this is the two-projection inequality of Miyadera and Imai \cite[Thm.\ 2]{04-mi}.
\newpage
\sect{Saturating the ordering test}
Choose one unit vector per local label. Let $|w\rangle$ be the product for the guessed word and $\sigma$ the normalized sum of the distinct product words of its count. Then
\[
 S|w\rangle=c\sigma,\qquad P\sigma=c|w\rangle.
\]
The nonzero vector $(r-\lambda)|w\rangle+\lambda c\sigma$ has eigenvalue $r$ for $P+\lambda S$. Sample the count with law $p_k$, choose a uniform preferred word, store its name and prepare this normalized vector. Randomizing the preferred word gives the required uniform law. This finishes the proof.

For zero failure, $G\le\sum_k p_k/M_k$, attained by keeping only the count. For ten fair bits it is $11/1024$. For a prescribed failure allowance the upper boundary is the infimum over $\lambda\ge0$ of the theorem's right side plus $\lambda$ times that allowance. Indeed the attaining family's failure is continuous in $\lambda$, starts at $\sum_k p_k(1-1/M_k)$ and tends to zero. Larger allowances permit $G=1$.

\sect{Which historical premise matters?}
Diósi \cite{04-p0} considers composition without interaction. Two purely imaginary cross terms can multiply to give a real one. Here a physical interaction between initially separate preparations suffices for a different obstruction. Riedel \cite[Main Result]{04-re} gives simultaneous compatibility for redundant records when no observable pair-covers another. A record guaranteed at a single time need not be left untouched by our permutation. The gate-count definition of interference in \cite[Def.\ 3]{04-p1} also requires a specified operation set.

For example local conservation of total parity on two qubits allows $X_1X_2$. It commutes with $Z_1Z_2$ while exchanging the two strings in either parity sector. A memory copying parity stays readable. Separate permanent records of both strings would remove that coherence. CE05 on two Bell pairs gives the explicit readout. A pulse restricted to block-diagonal operations in every old label permits an exact classical replacement for those labels.
\newpage
\sect{A Bell test leaving all records untouched}
In a different experiment prepare a Bell pair. Conditional on the first qubit's computational label $i$, coherently prepare
\[
 E_i=\sqrt{1-e}\ket i^{\otimes m}+\sqrt e\ket{1-i}^{\otimes m},
 \quad 0<e<1/2,\quad m\ge2 .
\]
Prepare a biased coherent blank, flip it controlled by the first qubit, then copy its computational label into $m-1$ blanks. The state is $(\ket{00}E_0+\ket{11}E_1)/\sqrt2$. Tracing out Bob and any missing archive wire leaves the same classical binary channel for every nonempty proper fragment. Its information about Alice's $Z$ result is $1-h_2(e)$ bits, with $h_2$ binary entropy. All fragments share the same error. They are correlated even at fixed pointer value, unlike independent, identically distributed records.

Ignoring the entire archive leaves the density operator
\[
 \tfrac12\begin{pmatrix}1&\kappa\\ \kappa&1\end{pmatrix},
 \quad\kappa=2\sqrt{e(1-e)}
\]
in the $00,11$ subspace. The $ZZ,XX$ correlations are $1,\kappa$. Use $Z,X$ at Alice and $(Z\pm\kappa X)/\sqrt{1+\kappa^2}$ at Bob. The CHSH score is $S=2\sqrt{1+\kappa^2}$. Independent pure conditional copies of the same imperfect record would instead give overlap $\kappa^m$.

\sect{Scale of the signal}
At $e=10^{-6}$ each fragment predicts with $99.9999\%$ success. The ideal excess over two is $0.000003999992\ldots$. A visibility scaling every correlation must exceed $1/\sqrt{1+\kappa^2}$. In independent trials with uniform settings score the usual CHSH win, product $(-1)^{xy}$. The win rate exceeds $3/4$ by $(S-2)/8$. For a one-sided Hoeffding radius $\sqrt{\log(1000)/(2N)}$ smaller than that gap, $1.4\times10^{13}$ trials suffice. This compares a radius to a mean. It gives no guarantee of observing a violation at a specified power.

To turn this Bell experiment into a test with earlier observations requires two additional reversible memories. The archive itself can stay outside both laboratories.
\newpage
\sect{Two earlier observations}
Before the independent later choices, couple Alice's qubit to a blank memory in the $Z$ basis and Bob's to another in the $B_0=(Z+\kappa X)/\sqrt{1+\kappa^2}$ basis. For either observable $O$ with projectors $P_\pm$ the coupling is
\[
 U_O=P_+\otimes I+P_-\otimes X .
\]
At setting zero read the memory in its computational basis. At setting one apply $U_O$ again and measure the alternative observable on the qubit. The first option induces $P_\pm$ on the input. The second does so for the alternative because $U_O^2=I$. Thus the four correlations on the preceding page survive exactly. Neither choice acts on any archive wire.

For the local friendliness interpretation count the two memory writes as actual observations $C,D$, including on trials where they are undone. This is an additional premise. Following Bong et al.\ \cite[Assumptions 1--3]{04-bo}, require a joint law of $A,B,C,D$ for each actual pair, setting-independent $C,D$, and at fixed $C,D$ a marginal for each outside result independent of the remote setting. Setting zero must return the corresponding earlier sign.

Draw $(A,B,C,D)$ from context $11$. Then $(C,D),(C,B),(A,D),(A,B)$ reproduce contexts $00,01,10,11$ respectively. For example, the middle left pair uses invariance of Bob's conditional law when Alice changes her setting, followed by exact readout. Thus $CD+CB+AD-AB=\pm2$ gives $S\le2$. This is the known two-setting reduction. The extra feature here is the specified fidelity of a separate, untouched archive.

If the first three transferred pair laws differ from their targets in total variation by $u,v,w$, then
\[
 S\le 2+2(u+v+w).
\]
At $e=10^{-6}$ the ideal signal therefore requires a combined discrepancy greater than $1.999995\times10^{-6}$ in any such model. The errors refer to proposed history laws. Measuring fragment fidelity alone cannot bound them. The circuit assumes coherent control of both memories, without an additional irreversible copy of either observation.
\newpage
\sect{From common errors to disagreeing records}
Now let $m$ jointly readable signs $F_j$ be stored outside the measured pair. They can be read before the two independent choices. Require conditional quantum statistics and include every run. Let $T=\sum_j F_j/m$, $c=E[TA_0]\ge0$ and $s=ET^2$. The mean error in predicting the first Alice observable $A_0$ is $(1-c)/2$. The mean pair disagreement $\delta$ gives $s=1-2(m-1)\delta/m$ by squaring the sum.

Let $L<R$ be neighboring points of
\[
 \{(2j/m-1)^2:0\le j\le m\}
\]
bracketing $s$ inclusively. Write $p=(R-s)/(R-L)$ and let $D$ take values $\sqrt L,\sqrt R$ with probabilities $p,1-p$.

\begin{theorem}
At fixed $s$ the exact maximum over finite quantum systems is
\[
 \max(S/2+\lambda c)=E f(\lambda D),\qquad
 f(x)=\begin{cases}\sqrt{2+2x^2}&0\le x\le1,\\1+x&x\ge1,\end{cases}
 \quad \lambda\ge0 .
\]
At fixed feasible $s,c$, subtract $\lambda c$ and minimize the right side over $\lambda\ge0$ to obtain the exact maximum of $S/2$.
\end{theorem}

\textbf{Conditional bound.} At each record string let $u$ denote half the conditional score and $b$ the conditional $A_0$ mean times the sign of $T$ (choose plus at zero). The sharp disk $u^2+b^2\le2$ follows from Pironio et al.\ \cite[Appendix A.1]{04-pi}. Here is the reduction.

Dilate each pair of binary contractions to reflections by doubling, and decompose each side into blocks of dimension at most two using eigenvectors of their product and their reflected images. Pinch into blocks and refine into pure states. Commuting blocks admit deterministic local instructions on one side and obey $|u|\le1$. In a nontrivial qubit block write the Schmidt weights $a,1-a$, $z=2a-1$, $k=2\sqrt{a(1-a)}$. Then $b^2\le z^2$ and the Pauli correlation matrix is $\operatorname{diag}(k,-k,1)$.
\newpage
\sect{Why two neighboring counts suffice}
The half-sum and half-difference of Bob's axes are orthogonal and their squared lengths sum to one. Write $v,w$ for the third components of the two unit directions, completing a zero direction orthogonally. Cauchy--Schwarz gives
\[
 u^2\le(k^2+z^2v^2)+(k^2+z^2w^2)\le1+k^2 .
\]
The disk is convex, so it holds before refinement.

Maximizing $u+xb$ on this disk with $|b|\le1$ gives $f(x)$. For $0\le x\le1$ take $b=2x/f(x)$, $u=2/f(x)$. Above one take $b=u=1$. Thus $S/2+\lambda c\le E f(\lambda |T|)$. As a function of $T^2$ the last integrand is concave. Both square-root pieces have decreasing slopes and the slopes agree at the join. For any grid point outside $[L,R]$ the extended chord through $L,R$ lies above the curve. There is no grid point strictly between them. Averaging the chord gives $E f(\lambda D)$ as claimed.

\textbf{Attainment.} Sample $|T|=D$ and give its sign a fair flip. Uniformly permute a corresponding record string. Place the necessary classical controls locally at the two stations before the choices. Conditional on this label use the Schmidt state with bias $z=b\,\operatorname{sign}(T)$ and the page 5 axes with $k=\sqrt{1-b^2}$ in place of $\kappa$. These operations leave the external records untouched and attain every conditional optimum. The mean $E[Db]$ varies continuously from zero to $ED$. No larger $c$ is possible, by the same chord argument applied to $|T|$. This proves the second statement. For $T=0$ take $b=0$.

With no disagreement the score bound becomes $S\le2\sqrt{2-c^2}$. Page 5 attains it with no classical control at the stations. At two records the formula specializes to
\[
 S/2\le\sqrt{2(1-\delta)^2-c^2}+\sqrt2\,\delta .
\]
Thus even a single pair-disagreement statistic can constrain the interpretation of the information plateau.
\newpage
\sect{Can a later click identify an erased record?}
Take $m\ge2$ mutually orthogonal earlier labels with projections $P_i$ summing to the identity. A common filter succeeds with effect $H$. After success choose which label to test. The complete click effects $F_i$ satisfy
\[
 0\le F_i\le H\le I,\qquad F_i=P_iF_iP_i .
\]
The last condition is calibration on isolated inputs. If a click certified the earlier label even for the coherent input, and the choice left the earlier label and success law unchanged, the click probabilities would sum to at most the success probability $h$.

\begin{theorem}
For $h=\langle H\rangle$ the sharp bound on $u=\sum_i\langle F_i\rangle$ is
\[
 u\le\frac{mh}{1+(m-1)h},\qquad
 \max(u-h)=\frac{\sqrt m-1}{\sqrt m+1}.
\]
\end{theorem}

\textbf{Proof.} Purify the input to $x$. The vectors $z_i=mP_ix-x$ sum to zero and $\sum\|z_i\|^2=m(m-1)$. On $x+h z_i$ the $i$th supported effect sees its input multiplied by $1+(m-1)h$. Thus
\[
 [1+(m-1)h]^2u
 \le\sum_i\langle x+h z_i,H(x+h z_i)\rangle
 \le mh+m(m-1)h^2 .
\]
Cancel the positive factor. After clearing denominators the second inequality has slack $(\sqrt m-1)((\sqrt m+1)h-1)^2$.

Use the uniform superposition $x$ of $m$ basis labels, $H=I-(1-h)xx^\dagger$ and $F_i=mhP_i/[1+(m-1)h]$. For $h>0$, $H^{-1}$ has constant diagonal $[1+(m-1)h]/(mh)$. Thus $H^{-1/2}F_i H^{-1/2}$ is a projector after the common $\sqrt H$ filter. At zero use zero effects. Take $h=1/(\sqrt m+1)$ for the maximum.

For two labels the excess is $3-2\sqrt2$. The isolated-input inference therefore needs an extra premise. A retained external copy would remove the off-diagonal terms already at the input.
\newpage
\sect{Partial access to two GHZ records}
Prepare $\mathrm{GHZ}_+=(|000\rangle+|111\rangle)/\sqrt2$. Coherently record local $X$ signs $R,S$ at Alice and Bob. Setting zero later reads the sign. Setting one undoes that coupling and measures $Y$. Charlie measures $X,Y$ at $z=0,1$. Call the final signs $A,B,C$.

Before those choices each recorded negative sign flips its local half of the shared meter $\cos\theta\,\Phi^++\sin\theta\,\Psi^+$, $0\le\theta\le\pi/4$. Measure both meter bits in the computational basis, keeping their product sign $M$. A single flip interchanges the two Bell terms. Each bit is fair conditional on the parity. With $O=X_AX_B$ and $P_\pm=(I\pm O)/2$ the effective operators for the two products are
\[
 K_\pm=\cos\theta\,P_\pm+\sin\theta\,P_\mp.
\]
Let $d=\cos2\theta,k=\sin2\theta$. Ignoring the meter multiplies anticommuting strings by $k$ and fixes commuting ones. Weighting by $M$ sends a test $Q$ to $d\{O,Q\}/2$. Applying these identities to the GHZ state gives
\[
 16P(a,b,c,m|xyz)=1+t_{xyz}abc+d(1-x-y)abm+d(1-z)cm ,
\]
where $t_{000}=1$, $t_{011}=t_{101}=-k$, $t_{110}=-1$, the rest zero. Extra random application of $O$ allows any $d,k\ge0$ in the unit disk.

\sect{The history comparison}
Allow a joint law of the six named signs in each actual context. Fix the earlier law of $R,S,M$ across contexts. Require $A=R$ at $x=0$ and $B=S$ at $y=0$. Let $D_j$ be the greatest total variation change on at most $j$ named signs between contexts agreeing on the settings of all included final signs. Grouping several signs as one can change the question.

Xiang \cite[Thm.\ 1]{04-xi} uses an all-$Y$ context with three friends and exact transfers. Here two records can be erased and one partial meter survives. We charge each change explicitly, with no joint assignment to unperformed tests.
\newpage
\sect{A tradeoff between three and four signs}
\begin{theorem}
Put $x_*=(d+k-1)_+/2$. Every history obeys
\[
 D_3\ge x_*,\qquad D_5\ge D_4\ge\max(D_3,k-3D_3).
\]
For every $x_*\le h\le k/2$ one can attain
\[
 D_2=0,\quad D_3=h,\quad D_4=D_5=\max(h,k-3h).
\]
In particular the minimum for either larger menu is $\max(x_*,k/4)$.
\end{theorem}

\textbf{Proof.} At $111$ form
\[
 U=-RBC,\quad V=-ASC,\quad W=RSM,\quad Z=-ABM.
\]
The means of $W,Z$ are $d$ by the earlier law and the last measurement. Transfer $U$ from $011$ and $V$ from $101$. Both means are at least $k-2D_3$. Since $UV=-WZ$, their sum is at most twice the probability $\beta$ that $W\ne Z$. Thus $k-2D_3\le\beta\le1-d$.

The same disagreement at $110$ has probability $\alpha$. There $AB=-C$, so disagreement means $RSC=-1$, impossible at $000$. Hence $\alpha\le D_3$. In either context $WZ=-RSAB$ uses only four signs with fixed settings. Therefore $\beta-\alpha\le D_4$, giving both inequalities.

\textbf{Attainment.} Set $\beta=k-2h$, $\alpha=\min(h,\beta)$. Where a pair $W,Z$ is requested at disagreement $b=\alpha$ or $\beta$, put mass $(1+wd-b)/2$ on $(w,w)$ and $b/2$ on each opposite pair. This is possible since $0\le\alpha\le\beta\le1-d$.

At $111$ take this pair at $\beta$. For opposite signs put $U=V=1$. On equal signs set $U=-V$ with fair orientation. Draw $A,B,C$ independently fair and recover $R=-UBC$, $S=-VAC$, $M=-ZAB$. This gives $E U=E V=\beta$. At $110$ use the pair at $\alpha$ with independent fair $R,S,A$. Set $M=WRS$, $C=WZRS$, $B=-AC$.
\newpage
\sect{Completing and comparing all eight contexts}
The joint law of $(W,U)$ at $111$ is $(1+dw+\beta u)/4$. Turn mass $h$ of the negative $U$ into positive signs, keeping $W$ unchanged. This is possible since $2h\le1-\beta$. Call the modified pair $(W,J)$, so $EJ=k$. The same starting law applies to $(W,V)$.

At $011,101$ draw this modified pair and independent fair $A,B,M$. Put $C=-ABJ$. Take $(R,S)=(A,AMW)$ or $(BMW,B)$ respectively. At $001$ draw independent fair $R,S,C$, set $A=R,B=S$ and $M=RSW$ using an independent $W$ of mean $d$. At $000,010,100$ draw $R,S,H$ fair and independent, and $W$ as at $001$. Use $C=RS$, $M=CW$ and respectively $(A,B)=(R,S),(R,H),(H,S)$.

These laws give the measured table on page 10. At $110$ the observed pair $C,M$ has product $Z$ while at $111$ the pair $AB,M$ has product $-Z$. At mixed $z=1$ settings $ABC=-J$ and $M$ is independent of those three signs. Everywhere $R,S$ are fair independent signs independent of $W$.

\textbf{All comparisons.} With $z=0$ fixed the only change is the $110$ disagreement $\alpha$ visible in $RSC$. Any retained setting-one output when one side changes is an independent fair sign. With $z=1$ fixed the comparison of $111$ with $011$ reduces to $(W,U)$ versus $(W,J)$ with common independent fair $B,C,M$. The change is $h$, already visible in $RBC$. Only $U$ and $WU=-SCBM$ moments change, so pairs agree. Exchange sides for $101$. Other comparisons at $z=1$ keep $R,S,M$ with independent fair $C$ and any duplicate readouts.

When $z$ changes, retaining at most one final sign leaves identical laws, since each nonduplicate response alone is fair independent of $R,S,M$. Retaining both $A,B$ changes nothing except at $xy=11$. There both laws use independent fair $R,S,A$ with $M=WRS$, $B=-WZRSA$. The pair law changes by $\beta-\alpha$, visible already in $RSAB$. This proves attainment. Balancing the two terms subject to $h\ge x_*$ gives the final minimum.
\newpage
\sect{Independent records and residual phase}
For a fair pointer with accessible off-diagonal block $B$, the contrast of opposite phases is $D_1=2\|B\|_1$. Purification and the trace norm variational formula identify this with the root fidelity of the full complementary conditional states. Discarding part of the complement can only increase fidelity. For conditionally independent fragments the fidelities multiply. A readout with mean error $e_j$ bounds each by $2\sqrt{e_j(1-e_j)}$ by Cauchy--Schwarz on the two classical outcomes. Thus ten independent 99\% records give $D_1\lesssim9.74\times10^{-8}$. With pure conditional fragment states of product overlap $v=(.0396)^5$, 95\% discrimination requires $n\ge\log(.19)/\log(1-v^2)\simeq1.75\times10^{14}$ preparations for equal priors. Indeed, the environmental Helstrom sign applied to the phase-flipped purification restores overlap $\sqrt{1-v^2}$ without affecting the accessible state. On $n$ copies the accessible trace distance is thus at most $\sqrt{1-(1-v^2)^n}$ and must reach $.9$. For general product repeats only $D_n\le nD_1$ is used.

Correlated errors can give a flat Quantum Darwinism plateau without independent evidence. Under unrestricted coherent control the three-copy test above excludes exact two-time autonomy for any $B\ne0$. Repeating a distinguishing experiment amplifies any nonzero bias, so a fixed local tolerance need not hold on all powers. These statements leave practical decoherence intact and imply neither a single world nor deterministic outcome selection.

\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule
Assumption & Boundary case\\\midrule
Whole-copy exchange & Swapping just two accessible wires leaves an escaped record attached to its original labeling.\\[4pt]
External records & A late comparison chosen from the Bell outputs need not define any conditional quantum experiment.\\[4pt]
Isolated calibration & Without the support conditions the same successful effect can be counted for every label.\\[4pt]
Faithful readout & If an earlier sign need not be returned, add two independent earlier signs to the measured table in each context. All shared marginals then agree.\\[4pt]
Objective collapse & The two memory writes use microscopic two-qubit CNOTs. Undoing them does not demonstrate reversal of a macroscopic pointer or observer. Assuming such control would prejudge a test of GRW or CSL. In the simulated Lindblad pulse of CE04, complete initial dephasing ($\eta=0$) shifts the rotated history weight $q$ from $-.043515$ to $+.004479$.\\
\bottomrule
\end{tabular}

\newpage
\sect{Test conditions}
For exchange compare the measured symmetric acceptance and any advance word guess at the observed count frequencies. For the archive, test a fixed multiplier using the observed pair-disagreement rate and the two marginal prediction and CHSH scores. For the filter retain the failure runs in the denominator. For the meter the four observed moments give
\[
 \langle ABM\rangle_{001}-\langle ABC\rangle_{011}
 -\langle ABC\rangle_{101}-\langle ABM\rangle_{111}\le 2+4D_3 .
\]
This follows by the same transfers on page 11 and $U+V+W+Z\le2$. It applies without an ideal visibility model, under the stated history premises. The sharp four-sign formula uses the entire specified table.

\sect{Verification}
\begingroup\small\raggedright Run \texttt{python3 verify.py}. For Proposition 2, \texttt{Collapse.mixedHistories} checks the scalar criterion after trace reduction. The kernel proofs use \texttt{F04.orbit}, \texttt{negative} and \texttt{refinement} for the pulse, \texttt{OrderGuess.conditioned} and \texttt{attain} for the two projections, \texttt{ArchiveQubit.disk} and \texttt{ArchiveScore.chord} for the grid, \texttt{FriendReadout.transfer} for the history bound, \texttt{ErasedFilter.fixed} for the filter, and \texttt{MeterTrade.lower}, \texttt{rates} and \texttt{flip} for the tradeoff. These rely on the coordinate reductions given here. The physical dilations and classification of shared history marginals are on paper. Python checks the constructions, including all five-qubit circuit outcomes at one interior point. No external axioms enter the kernel proofs.\par\endgroup
\newpage
\sect{Origins of the questions}
The five working notes cited here are archived in \texttt{sources/01-Papers/}.
The stationary orbit and exact symmetry limit come from \emph{Exchange and Branches}. The optimization at nonzero failure uses the same count spaces. \emph{Branch Algebra} gives the parity example. \emph{Local Branching} motivates the shared error construction. The pulse in CE04 leaves its own state stationary. The archive Bell experiment here requires no such pulse.

The binary application of the filter is due to \emph{Erased Records}. The proof here eliminates the inverse of the success effect from the upper bound and treats any number of choices. \emph{Partial Access} supplies the meter and the minimum three-sign cost. Its attaining construction for triples need not minimize the discrepancy on larger subsets. The two disagreement parameters on page 11 separate these requirements.
\clearpage\endgroup

%% file: sections/05.tex
% Adapted from papers/manuscripts/05_spin_outcome_prediction/main.tex
\newgeometry{margin=.84in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 05}
\fancyhead[R]{\small\sffamily Prediction}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.04}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{05  Optimal prediction of one noisy spin outcome}{qf05}
{\LARGE\bfseries Optimal prediction of one noisy spin outcome\par}
\medskip
{\color{ink}\large With no-signaling conditional probability tables, one bit can predict the spin outcome along a single preselected axis with certainty at 70\% visibility in three dimensions. The observed spin law violates a Bell inequality. The optimal guarantee for one axis is the infimum of a sequence of chained bounds. A single construction attains it on the entire sphere.\par}

\sect{One target, all settings}
Alice and Bob choose unit vectors $a,b$ in a real inner product space of dimension at least two. Their signs $X,Y$ are unbiased, with
\[
 P_{ab}(X\ne Y)=q(a,b)=\tfrac12(1-v\langle a,b\rangle),\qquad 0\le v\le1.
\]
In three dimensions this is the noisy singlet law after reversing Bob's sign. A flag $Z$ has a setting-independent distribution. Changing the distant setting changes the law of $(X,Z)$ or $(Y,Z)$ by at most $e\ge0$ in total variation. At $e=0$ the extension is no-signaling across each of these cuts. We impose no quantum realization on the conditional tables.

Fix a target $t$ before designing the extension. A single decoder $G=G(Z)$ takes values $\pm1$. Its guarantee is $\inf_b P_{tb}(X=G)$.

\begin{theorem}
The largest guarantee is $(1+D)/2$, where
\[
 D=\min\left\{1,\ \inf_{m\ge1}
 \big[m(1-v\cos(\pi/(2m)))+(2m-1)e\big]\right\}.
\]
The infimum runs over integers. A fair binary flag suffices.
\end{theorem}

The chained marginal bounds of Barrett, Kent and Pironio \cite{05-bkp} and Colbeck and Renner \cite{05-chain} give the obstruction at $e=0$. The issue is whether satisfying every chain bound leaves room for \emph{one} extension fitting even the off-chain pairs. We construct that extension below.
\newpage
\sect{Reduction to two real numbers}
In context $(a,b)$ put $A=P(X=G)-1/2$ and $B=P(Y=G)-1/2$. Exactly one guess is correct when the signs differ. On agreement both are correct or both are wrong. Hence
\begin{equation}
 |A-B|\le q,\qquad |A+B|\le1-q. \label{diamond}
\end{equation}
At fixed $a$, the range of $A$ over $b$ has length at most $e$, since guessing correctly is an event of $(X,Z)$. The analogous assertion holds for $B$ at fixed $b$.

Conversely, given these numbers in all contexts, draw a fair sign $Z$, guess $G=Z$, and use the conditional table
\[
 P_{ab}(x,y\mid z)=\tfrac14[1+2z(xA+yB)+xy(1-2q)] .
\]
Inequalities \eqref{diamond} ensure positivity. Averaging over $z$ returns the observed law. Conditional on $z$, the two match probabilities are $1/2+A$ and $1/2+B$. The total variation between two $(X,Z)$ tables is precisely the absolute change of $A$, and likewise for $B$.

\sect{Upper bound}
Take a great semicircle from $t$ to $-t$ with $2m$ equal steps. Alternate Alice and Bob, starting with Alice. At the final vertex use the \emph{original} measurement $t$ with outcome negated. In particular there is no assumption about a hypothetical relation between two different apparatus settings.

Follow the match bias. Across each step its change is bounded by $(1-v\cos(\pi/(2m)))/2$ by \eqref{diamond}, using the sum inequality at the last step. Each of the $2m-1$ internal vertices costs at most $e$ when its neighbor changes. For guarantee $p$ the initial value is at least $p-1/2$ and the last at most $1/2-p$. Summing gives $2p-1\le D$. At $v=1,e=0$ the chain cost is at most $\pi^2/(8m)$, recovering conditional fairness for the fixed target.
\newpage
\sect{Simultaneous attainment}
Write $\alpha,\beta$ for the angles of $a,b$ from $t$. Set
\[
 Q(x,y)=\tfrac12(1-v\cos(x-y)),\qquad g(x)=1-v\cos(x/2)+2e .
\]
Cauchy--Schwarz on the components perpendicular to $t$ gives
$q\ge Q(\alpha,\beta)$ and $1-q\ge Q(\pi-\alpha,\beta)$, the latter by replacing $a$ with $-a$.

For $0<x\le\pi$ define
\[
 C=1+e,\qquad L(x)=\min\{C,\inf_{n\ge1} n g(x/n)\},\qquad L(0)=0.
\]
Then $L$ is nondecreasing and $L(\pi)=D+e$. For $x\ge y$ in this interval, including zero,
\[
 L(x)-L(y)\le g(x-y).
\]
Indeed, $g$ is convex on $[0,\pi]$. For $y>0$, apply convexity to $n$ copies of $y/n$ and one of $x-y$ to bound $(n+1)g(x/(n+1))$ by $ng(y/n)+g(x-y)$. Take the infimum and cap at $C$. For $y=0$ use $n=1$.

Center Alice's permitted range at $H(x)=[L(\pi-x)-L(x)]/2$. Thus $H(0)=(D+e)/2$, $H(\pi-x)=-H(x)$ and $|H|\le C/2$. For Bob at $\beta$ intersect $[-C/2,C/2]$ with all the intervals
\[
 [H(x)-Q(x,\beta)-e,\ H(x)+Q(x,\beta)+e],\quad 0\le x\le\pi .
\]
They intersect pairwise, since
\[
 |H(x)-H(y)|\le g(|x-y|)\le Q(x,\beta)+Q(y,\beta)+2e .
\]
The last inequality is the cosine sum identity with $\cos((x-y)/2)\ge0$. The supremum $K(\beta)$ of the lower ends therefore belongs to every interval. It is Lipschitz as a supremum of functions with a common Lipschitz constant. Monotonicity of $L$ suffices for measurability of $H$.
\newpage
\sect{Fitting the observed pair}
Put $h=H(\alpha)$ and $k=K(\beta)$. The constraints for $\alpha$ and $\pi-\alpha$ give $|h-k|\le q+e$ and $|h+k|\le1-q+e$. Clip $h-k$ to $[-q,q]$ and $h+k$ to $[-(1-q),1-q]$. Use the clipped numbers as $A-B$ and $A+B$.

Each correction has size at most $e$. If both are needed their total size is
\[
 |h-k|+|h+k|-1=2\max(|h|,|k|)-1\le e.
\]
Consequently $|A-h|,|B-k|\le e/2$. This proves the two range conditions and gives $A(t,b)\ge D/2$ for every $b$. The binary table on page 2 completes the proof of Theorem 1. \hfill$\square$

\begin{theorem}
Perfect prediction of one prescribed outcome is possible precisely when $\sqrt2\,v\le 1+3e$.
\end{theorem}
The two-pair chain gives necessity. For sufficiency keep the two-pair inequality and use $\sqrt2\ge7/5$ to estimate the remaining costs. The one-pair cost is $1+e$. For $m=3,4$ and $m\ge5$, respectively, the chain costs are bounded below by
\[
 3(1-7v/8)+5e,\qquad 4(1-19v/20)+7e,\qquad 5(1-v)+9e .
\]
Here $\cos(\pi/6)\le7/8$ and $\cos(\pi/8)\le19/20$ follow by squaring. Each affine bound is at least one on $0\le v\le1$, $e\ge0$, $7v/5\le1+3e$, as is seen at the lower vertices $(0,0),(5/7,0),(1,2/15)$. \hfill$\square$

At $v=1$ the threshold is $(\sqrt2-1)/3$. A guarantee of $7/12$ requires much less. The least drift is
\[
 \max_{m\ge1}\frac{1/6-m(1-\cos(\pi/(2m)))}{2m-1}
 =0.00291362404\ldots
\]
at $m=15$. To check this, put $b=0.0029136240410$. Using $\pi/30=\pi/5-\pi/6$ and $\cos(\pi/5)=(1+\sqrt5)/4$ places term 15 strictly between $b$ and $b+10^{-13}$. For $x=\pi/(4m)$ use $\sin x\ge x-x^3/6$ and $(\sin x-x)^2\ge0$. Thus
\[
 m^2(1-\cos(2x))\ge \pi^2/8-\pi^4/(384m^2)
 >1.23369-0.254/m^2 .
\]
On the integer ranges $1$--$7$, $8$--$12$, $13$--$14$ and $16$ onward, the quadratic $m(1/6-(2m-1)b)$ takes its maximum at $7,12,14,16$, respectively. In each range this maximum lies below the last bound evaluated at the left endpoint. This excludes every other integer.
\newpage
\sect{Scope and boundary cases}
At $v=7/10$ and $e=0$ Theorem 2 applies. Yet in three dimensions the 97-setting inequality of Designolle et al.\ \cite{05-wer}, Eq.~(5), places the local threshold below $0.70$. If the same flag predicted every Alice setting perfectly via setting-specific decoders, condition on it on this finite test. Alice's outputs are then determined and Bob's conditional marginal is independent of Alice's setting. This gives a local model, a contradiction. The construction depends on the target.

\begin{tabular}{@{}p{.32\linewidth}p{.62\linewidth}@{}}
\toprule
Condition & What changes without it\\\midrule
A semicircle of tests & With only one Alice setting, a fair flag equal to $X$ works for every $v$ at zero drift.\\[4pt]
Joint drift bound & Set $Z=X$ in every context. The flag stays fair while Bob's joint law with it changes by $v$ between opposite parallel settings.\\[4pt]
Fixed decoding & A context-dependent sign reversal can turn a perfect match into a certain error while leaving the guessed sign fair.\\[4pt]
Specified spin law & Keeping only the two uniform marginals permits $X=Y=Z$ at every pair.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
For a proposed advantage, any chain with cost below twice that advantage rejects the guarantee at the stated drift. A single negative conditional cell or an excessive range in the construction would invalidate attainment.

\sect{Verification}
Run \texttt{python3 verify.py}. In Lean, namespace \texttt{F05}, \texttt{matchBound}, \texttt{branches} and \texttt{matchTV} check the reduction. \texttt{optimalSpin} and \texttt{sharpConstruction} prove the bounds on the bias tables. \texttt{perfectForecast}, \texttt{idealZero} and \texttt{SpinSeven.maximum} give the thresholds. No external axioms are used. Python also solves finite programs independently. The Bell inequality comparison uses the cited result.
\begingroup\footnotesize\setlength{\parskip}{1pt}

\endgroup
\clearpage\endgroup

%% file: sections/06.tex
% Adapted from papers/manuscripts/06_reversibility_and_collapse/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad 06}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{06  Reversibility and objective collapse}{qf06}
{\LARGE\bfseries Reversibility and objective collapse\par}
\medskip
{\color{ink}\large A spin can return perfectly while its carrier undergoes arbitrarily frequent localization. For a qubit whose coherence is exposed, four return probabilities instead give a sharp dissipation budget.\par}

\sect{Scope and assumptions}
The reconstruction concerns effective finite-dimensional Type I registers. Type $\mathrm{III}_1$ local algebras and Reeh--Schlieder vacuum entanglement fall outside it. With additive energy conservation, finite clock asymmetry limits noncommuting measurements by the Wigner--Araki--Yanase mechanism \cite{06-way}. A compactness argument supplies no clock. The dynamical bounds below start independently with complex quantum channels.

\sect{Scope and boundary cases}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Uniform inverse & A classical copier tests only the labels. All superpositions can lose their phase.\\[4pt]
Counted output & A record of a random phase flip lets the controller undo it exactly.\\[4pt]
Unselected readout & A detector accepting only favorable phase errors can report full contrast.\\[4pt]
Objective collapse & Reversing a microscopic two-qubit CNOT does not establish reversal of a macroscopic observer or pointer. Assuming that control would prejudge a test of GRW or CSL. Spin encodings with zero spatial exposure and error accumulation across powers likewise defeat a universal inference. The separate Lindblad simulation in CE04 gives a rotated history weight of $-.043515$ with initial coherence and $+.004479$ without it.\\
\bottomrule
\end{tabular}
\normalsize
\sect{Test conditions}
Randomize four inputs from two orthogonal Pauli axes and count every failure. An independently certified dephasing exposure $\mathcal X$ together with a mean return probability above $(3+e^{-\mathcal X})/4$, after calibration and sampling allowances, would contradict the closed Markovian qubit model. The protocol below specifies the allowances.
\newpage
\sect{What persists at finite precision}
Let a causal register have a compact convex normalized base spanning its ordered space, unique discard, separating tests, conditioning, independent bilinear products, permutations and circuit composition. Its base norm has unit ball the convex hull of the base and its negative. Write $d_B$ for half that norm distance. Positive deterministic maps contract it.

Fix $n\ge3$ and a dimension cap through $n+1$ wires. On a bit let $a_0,a_1$ be pure calibrations with binary readout $e_0,e_1$ and midpoint $\chi$. Set $\chi_j=\chi^{\otimes j}$. For a copier $E$ and physical decoder $D$ require both $DE,ED$ within $\epsilon$ of identity uniformly on normalized inputs including every allowed spectator. Require $d_B(E(a_i\otimes a_0),a_i\otimes a_i)\le\kappa$.

\begin{theorem}[Fixed cutoff, conditional on the exact copying classification]
Let the inverse and calibration errors vanish. Require the same vanishing inverse errors for candidate symmetries with simultaneous compatible lifts, transitivity up to vanishing error on every pair of pure states, and a continuous path of such operations from identity reaching the other calibration from $a_0$ up to vanishing error. Require vanishing drift of the product equilibria under these maps, the copier and their reverses. Readout errors vanish, pure products approach pure states and calibrated conditional outputs on pure inputs approach subnormalized pure rays or zero, all uniformly in base norm. Keep normalization and composition exact.

Up to affine charts, the bodies through $n$, product embeddings and calibrated readings approach the real or complex matrix models. Every fixed finite list of connected ideal rotations with compatible lifts through $n$ can be approximated by physical circuits. The modulus is existential.
\end{theorem}
\textbf{Proof.} Suppose a sequence stays a positive distance away. Pass to fixed dimensions. In affine dimension $k$ put each body in John position between concentric balls of radii one and $k$ (\href{https://people.math.sc.edu/howard/Notes/john.pdf}{R. Howard, The John Ellipsoid Theorem, Thm.~1}). A point needs no rescaling. Base norms are then uniformly equivalent to coordinate norms. Evaluating on a fixed interior affine basis, or pairs thereof, bounds every matrix and product coefficient in homogeneous coordinates.
\newpage
\sect{Which properties survive the limit?}
Take simultaneous Hausdorff limits of bodies, closed pure sets, compact closures of candidate tuples with lifts and inverses, and the connected path images. Extract converging calibration data, effects and products as well. Positivity, circuit equations, marginal identities and inverse relations pass to these limits. The limit $P$ of the closed pure sets generates the limiting body by convex hull, since each decomposition needs at most $k+1$ terms. Limits of gates connecting approximants act transitively on $P$. At least one member of $P$ is extreme. Reversible maps preserve extremality, so all are extreme. This proves the requisite purity statements, also for conditional outputs of vanishing weight.

Close the group generated by limiting symmetries, copier and inverses with their allowed placements. Bounded actions and inverses make it compact. The limiting path image is connected and contains identity and a calibration exchange. It lies in the identity component of this matrix group. No uniform speed assumption enters. With exact transitive background symmetries one can equivalently identify the invariant state with the centroid by averaging the pure orbit. Centroids converge by full dimensionality.

\textbf{Where the extra wire enters.} Append a blank, copy, rotate both outputs, decode and condition on the blank. Near identity this branch is invertible and maps pure rays onto pure rays by the compact orbit argument of the companion copying-reconstruction manuscript (01A). The next two sections supply motion of its central ray arbitrarily close to identity. The paired Lie algebra of manuscript 01A lifts this direction to each register using just the blank. For $z=a_0-\chi$, the limiting copier sends $\chi\otimes z$ to $z\otimes z$. Copies, permutations and transitivity spread the tangent to the full span.

The homogeneity and Jordan steps \cite[Thm.~25 and Cor.~44]{06-buv}, \cite[Sec.~3]{06-bgw} precede the use of product independence. Separation by an arbitrary sequence of test families could fail. Here the exact frame argument gives sharp tests for every primitive by transitivity. Their products separate the product span. The rank, face and rotation argument of manuscript 01A fixes the field with three wires and needs no enlargement above the cutoff for these conclusions.

For each required gate, first choose a finite word in limiting generators within half the required tolerance, then approximate its factors along the subsequence. Composition is continuous for that word. This contradicts the assumed distance and proves the assertion, including any finite weak-writer schedule fitting inside the cutoff. \hfill$\square$
\newpage
\sect{A four-setting test with noisy copying}
Keep the exact transitive background symmetries, connected calibration exchange, conditional purity and pure products. Use invariant Euclidean coordinates with pure displacements of length one. Both signs of each rotated $z$ occur. Write the unnormalized return as
\[
 (I\otimes e_0)D[(\chi+x)\otimes(\chi+y)]=p\chi+v,\qquad
 \Delta=p^2-\|v\|^2\ge0.
\]
For independent fair signs $s,t$ on $x,y$ let $b=\mathbb E[stp]$, $C=\mathbb E[stv]$ and $\bar\Delta=\mathbb E\Delta$. The expansion in $1,s,t,st$ is orthogonal. After averaging squares, constant and single-input squares cancel under $\mathcal R f=f_{00}+f_{11}-f_{10}-f_{01}$ on $\{z,x_*\}\times\{z,y_*\}$. Rotate separately toward $-z$ and stop at zeros $b_{10}=b_{01}=0$ by continuity. Consequently
\[
 \mathcal R(b^2)=\mathcal R(\|C\|^2)+\mathcal R\bar\Delta,\qquad
 \|C_{11}\|^2\ge b_{00}^2-\|C_{00}\|^2-\bar\Delta_{00}-\bar\Delta_{11}.
\]
This allows mixed returns. Mixing simultaneous opposites gives vectors $v_0\pm C_{11}$ for the two relative signs. At least one length reaches $\|C_{11}\|$. Copy error costs at most $2\kappa$ by base-norm contraction.

Put $h=\epsilon+\kappa$, $\zeta=d_B(D\chi_2,\chi_2)$ and $q=h+\zeta$. Paired inputs decode within $h$ of the desired preparations. Their average has blank probability at least $1-h$ and displacement at most $2h$. Averaging all signs instead gives probability within $\zeta$ of $1/2$ and displacement at most $2\zeta$. Subtract to get $b_{00}\ge1/2-q$, $\|C_{00}\|\le2q$.

For pure joint input $\psi$ write $D\psi=\sum w_j f_j$ with pure $f_j$. Let $u,u_j$ be the centered vectors of $\psi,Ef_j$. Then
\[
 \sum w_j\|u_j-u\|^2\le 2(1-\langle u,\textstyle\sum w_j u_j\rangle)\le4\epsilon.
\]
The last step tests $ED\psi-\psi$ against a functional bounded by one on the base. With inscribed radius $\rho$ some $d_B(Ef_j,\psi)\le\sqrt\epsilon/\rho$ by taking opposite points in that ball.
\newpage
\sect{From the witness to small rotations}
Apply $D$ and use the other inverse error. The decoded state is within $a=\epsilon+\sqrt\epsilon/\rho$ of $f_j$. Relative to its pure conditional branch the probability changes by at most $a$ and displacement by $2a$. Factoring differences of squares gives $\Delta\le\min(1,6a)$. For $q<1/2$ the actual rotated midpoint therefore has unnormalized return length at least
\[
 B_*=\left[\sqrt{[(1/2-q)^2-4q^2-2\min(1,6a)]_+}-2\kappa\right]_+ .
\]
In joint affine dimension $k$, $(ED-I)$ has induced base norm at most $2\epsilon$ on differences by positive and negative decomposition. For $\epsilon<1/2$ the volume ratio of $ED$ is at least $(1-2\epsilon)^k$, by the inverse norm bound. Since $E$ maps the body into itself the ratio of $D$ is at least as large. The image centroid is $D\chi_2$. Splitting uniform measure between image and complement gives
$\zeta\le1-(1-2\epsilon)^k$ since the base has $d_B$ diameter one.

\textbf{Finite interpolation.} Suppose $B_*>0$. In the compact connected rotation images take one-parameter groups reaching the witness settings at time one. Disjoint actions commute. Project on the final unit direction. The signal $f$ is linear in the joint rotation, so orthogonalization yields at most $m$ complex exponential modes with real frequencies, $m$ the two-wire span dimension. For $N\ge m$, put $a_j=f(j/N)$. The series of $a_j$ has denominator $\prod_{\ell=1}^m(1-\xi_\ell s)$ with unit-modulus roots, padding unused modes. Its numerator has degree below $m$ and coefficients bounded by $2^m\max_{j<m}|a_j|$. Expanding the reciprocal as geometric series bounds its degree-$k$ coefficient by $\binom{k+m-1}{m-1}$. Comparing degree $N$ gives
\[
 \max_{0\le j<m}|f(j/N)|\ge
 \frac{B_*}{m\,2^m\binom{N+m-1}{m-1}} .
\]
At zero the baseline can already reach $2\epsilon$. A noisy branch need not be an order automorphism. In the exact case the baseline vanishes, so the argument supplies arbitrarily small motion without analytic continuation. A fraction of the path gives no uniform physical angle without generator bounds.
\newpage
\sect{Recovery cannot replace lost volume}
For a channel $\mathcal N$ on a fixed complex $d$-level system and a deterministic CPTP recovery $\mathcal R$ on its output alone put $Q=\mathcal R\mathcal N$ and $V=-2\log|\det\mathcal N|/d^2$. The determinant acts on the whole operator space. Compare the channel determinant and semigroup formulas of Wolf and Cirac \cite[Thms.~2, 6]{06-wolf}.

\begin{theorem}[Recovery]
For $\delta=\|Q-I\|_\diamond/2<1/2$, $V\le-\log(1-2\delta)$. If only the isolated register is tested, with uniform trace-distance error $\epsilon<1/2$, then $V\le-2(1-d^{-2})\log(1-2\epsilon)$.
\end{theorem}
\textbf{Proof.} Trace norm contraction puts channel spectra in the unit disk, so $|\det Q|\le|\det\mathcal N|$. Each eigenvalue $z$ of $Q$ obeys $|1-z|\le2\delta$. For $\delta>0$, convexity on $[1-2\delta,1]$ bounds $-\log|z|$ by the endpoint chord, hence by
\[
 \frac{-\log(1-2\delta)}{2\delta}(1-\Re z).
\]
The superoperator trace is $\sum_j|\tr K_j|^2=d^2 F_e$ for Kraus operators of $Q$ by expansion in matrix units. Here $F_e$ is the probability of return of a maximally entangled pair with the reference untouched. Since $1-F_e\le\delta$, summation gives the result. At zero error the determinant is one. For isolated inputs positive and negative decomposition bounds $Q-I$ by $2\epsilon$ on traceless Hermitians in induced trace norm. The image of the unit ball contains the ball of radius $1-2\epsilon$. Take volumes in dimension $d^2-1$, using trace preservation for the last coordinate. \hfill$\square$

\textbf{An unassisted error floor.} For a time-local Lindblad equation Liouville's formula integrates the generator trace. The supertrace of $X\mapsto AXB$ is $\tr A\tr B$. The Hamiltonian commutator contributes zero. The jump and anticommutator terms give
\[
 V=2\int_0^T\sum_a\left(\frac{\tr L_a^\dagger L_a}{d}
             -\frac{|\tr L_a|^2}{d^2}\right)dt,\qquad
 \delta\ge\tfrac12(1-e^{-V}).
\]
This also holds for $\delta\ge1/2$. Every summand is a nonnegative uniform-state variance. Ancilla-free error correction on the full register cannot remove this cost. A smaller code subspace or a correlated syndrome record changes the problem.
\newpage
\sect{Four or six return probabilities}
Let localization alone attenuate the two transverse Bloch axes at rate $\gamma(t)$ in an instantaneous basis. Write $\mathcal X=\int\gamma(t)\,dt$. Even with additional Markovian noise and arbitrary Hamiltonian control,
\[
 |\det Q|\le e^{-2\mathcal X},\qquad
 \mathcal X\le-\log(1-2\delta),\qquad
 \mathcal X\le-\tfrac32\log(1-2\epsilon)
\]
in the respective error regimes. Static dephasing is a phase flip with probability $(1-e^{-\mathcal X})/2$. The diamond error equals that probability by testing an equatorial state and using convexity. Three successive dephasings about orthogonal axes with exponent $\mathcal X/3$ each contract every component by $e^{-2\mathcal X/3}$, attaining the isolated bound. Thus the isolated coefficient is 50\% larger.

\begin{theorem}[Complementary bases]
Let $F_j$ be the mean return over both signs of each of $j$ orthogonal Pauli axes with the same recovery. Then
\[
 \mathcal X\le-\log(4F_2-3)\quad(F_2>3/4),\qquad
 \mathcal X\le-\log(3F_3-2)\quad(F_3>2/3).
\]
\end{theorem}
\textbf{Proof.} Translation cancels between signs. The tested diagonal sum is $2jF_j-j$, bounded by the first $j$ singular values summed in decreasing order $1\ge s_1\ge s_2\ge s_3$. Proper rotations give signed diagonal $s_1,s_2,\pm s_3$. A Bell expectation of the normalized Choi state is $(1-s_1-s_2\pm s_3)/4\ge0$ since its local marginals in the test are maximally mixed. For $t=4F_2-3>0$, both $s_3$ and $s_1s_2$ exceed or equal $s_1+s_2-1\ge t$. For $t=3F_3-2>0$, the sum is at least $1+2t$, so $s_3\ge t$. Expand $\prod_i(t+(s_i-t))$ through linear order to obtain at least $t^2$. In both cases $t^2\le|\det Q|$. \hfill$\square$

A static dephaser along a tested axis attains both bounds. Equal sharing between the two tested axes gives $F_2=(1+e^{-\mathcal X/2})/2$, below the static value by $(1-e^{-\mathcal X/2})^2/4$. Three-axis sharing gives the still smaller $(1+e^{-2\mathcal X/3})/2$ for positive exposure. Compare the Markovian decoupling obstruction in \cite{06-gn}.

The four- and six-state determinant bounds allow a time-varying axis. For pure dephasing about a fixed axis, an antipodal equatorial pair has exit trace distance $e^{-\mathcal X}$. Contractivity bounds correct discrimination $F>1/2$ by $(1+e^{-\mathcal X})/2$, giving $\mathcal X\le-\log(2F-1)$.
\newpage
\sect{Mass profiles and arms of nonzero width}
Normalize $g_q(x)=(\pi r_C^2)^{-3/4}e^{-|x-q|^2/(2r_C^2)}$, so $\langle g_0,g_d\rangle=K(d)=e^{-|d|^2/(4r_C^2)}$. The localization rate between configurations is half the squared distance of the Lindblad profiles. Independent GRW hits \cite[Eq.~(1)]{06-grw} use separate $\sqrt{\lambda_G}g_{q_j}$, giving $N\lambda_G[1-K(d)]$ for $N$ equal displacements. For mass-proportional white CSL \cite[Eq.~(7)]{06-csl} sum profiles with mass weights before squaring. The difference of branch mass distributions $\Delta\mu$ gives
\[
 \gamma_C=\frac{\lambda_C}{2m_0^2}\iint K(x-y)\,\Delta\mu(dx)\Delta\mu(dy).
\]
The mass-squared multiplier is exact for a point mass and approximates a rigidly translated body of diameter $\ll r_C$.

\begin{theorem}[Moving arms]
In a comoving frame let the Hamiltonian and Hermitian $L_a$ preserve orthogonal arms. Let $g(t)$ be the distance between the convex sets of expectation vectors $(\tr\rho L_a)_a$ of arm states. For the off-diagonal block $X$,
\[
 \|X(t)\|_1\le\|X(0)\|_1\exp\left(-\tfrac12\int_0^t g(s)^2\,ds\right).
\]
\end{theorem}
\textbf{Proof.} Remove block unitaries. On a singular dyad $|u\rangle\langle v|$, center each jump by the midpoint of its two means. This leaves the dissipator unchanged. For mean difference $h_a$ and variances $A_a,B_a$, the parallel derivative is $-\sum_a(h_a^2+A_a+B_a)/2$. The two singly perpendicular parts can be absorbed into first-order tilts of the unit vectors, changing their lengths only at second order. The doubly perpendicular part is a sum of outer products of perpendicular jump vectors, of trace norm at most $\sum_a\sqrt{A_a B_a}$. Thus the upper norm derivative is at most $-\sum_a[h_a^2+(\sqrt{A_a}-\sqrt{B_a})^2]/2$. Sum with singular weights and integrate. For bounded profiles with integrable squared operator norms the dyad estimates are summable on trace-class inputs. \hfill$\square$

For a fair binary record $D_1=2\|X\|_1$ (see the companion decoherence manuscript, 04). For positive mass confined in balls of radius $w$ at distance $d>2w$, project on $(g_0-g_d)/\sqrt{2(1-K(d))}$. Each signed projection before normalization reaches at least $K(w)-K(d-w)$ by monotonicity. With compact large-distance rate $\Lambda$, this gives $g^2/2\ge\Lambda[K(w)-K(d-w)]^2/[1-K(d)]$. Tails and inter-arm transfer require separate bounds.
\newpage
\sect{A closed displacement interferometer}
Assume common quadratic motion with controlled displacements, identical rigid orientations and ideal propagators agreeing up to phase at recombination. In each arm's interaction picture $Q_j(t)=Q_{\rm common}(t)+q_j(t)I$. Fourier transformation of the Gaussian profile gives momentum kicks $e^{ik\cdot Q}$ with positive spectral rate measure $\nu$. The two arms see the same ordered motional product, times a relative phase $k\cdot d(t)$ per kick, $d=q_0-q_1$. Taking the full motional trace cancels that product even for noncommuting kicks. The Poisson characteristic functional is
\[
 \exp\!\left(\int dt\int\nu(dk)[e^{ik\cdot d(t)}-1]\right)
 =\exp\!\left(-\int\gamma(d(t))\,dt\right).
\]
This uses the ensemble generator and requires no narrow wave packet. For an extended rigid body, retain this integral with the squared spatial form factor in the CSL part of $\nu$. Cross terms between separated masses can reduce the decay rate relative to a point mass.

For a point mass, take $d(t)=v\min(t,2T-t)$ and $a=vT/(2r_C)$. Integrating $1-K$ gives the following ceiling, which approximates the result for a compact body of diameter $\ll r_C$.
\[
 H=2T\left[1-\frac{\sqrt\pi}{2a}\operatorname{erf}a\right],\quad
 C\le e^{-H[N\lambda_G+(M/m_0)^2\lambda_C]} .
\]
Here all additional mechanisms independently reduce contrast. The limits are $2T$ for large $a$ and $v^2T^3/(6r_C^2)$ for small $a$. Compare \cite[App.~A]{06-vowe} and \cite[Eq.~(4)]{06-zhu}. Momentum selection spoils the trace cancellation (see the companion atom-interferometry comment, CE13).

\sect{Eight conditional limits from rubidium}
Use Zhu et al.\ \cite[Table I]{06-zhu}, first-order Bragg speed $v=11.77$ mm/s, $N=M/m_0=87$ as benchmarks for a single atom. The cloud does not form one coherently translated body.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$T$ (ms)&10&60&120&150&180&210&230&250\\
$100C$&99.0&99.0&95.2&80.0&72.9&59.8&58.8&49.7\\
$100s$&1.7&1.8&0.9&2.3&2.5&2.6&2.6&2.9\\\bottomrule
\end{tabular}
\end{center}
Suppose these are unconditional contrasts with unbiased Gaussian errors of standard deviations at most $s_i$. With $L_i=C_i-\Phi^{-1}(1-.05/8)s_i$, the union bound gives simultaneous 95\% lower limits without independence. Minimize $-\log L_i/H_i$ over positive rows at each radius. The same event covers every radius. At 100 nm the multiplier is 2.49771 and the 120 ms row gives $L=.929521$, hence $87\lambda_G+7569\lambda_C\le .304564$ s$^{-1}$ to shown precision.
\newpage
\sect{How much selection can the bound tolerate?}
Assume a bounded sign at opposite phases, with contrast half the mean difference and possible upward bias $b$. For each phase let the retention be $p'\ge p$, retained mean $m$ and missing mean $u$. Since $(p'-p)m+(1-p')u$ has magnitude at most $1-p$, the completed mean lies in $pm\pm(1-p)$. Therefore $L_i^{\rm all}=[p(L_i-b)-(1-p)]_+$. This vanishes for $p\le1/(1+L_i-b)$ when the denominator is positive, in particular at half retention for $L_i-b\le1$. The correction presumes meaningful two-port completions. It cannot reconstruct an unknown measurement.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Scenario at 100 nm & GRW (s$^{-1}$)& CSL (s$^{-1}$)\\\midrule
Unselected, Gaussian &$3.50\,10^{-3}$&$4.02\,10^{-5}$\\
99\% retained &$4.51\,10^{-3}$&$5.18\,10^{-5}$\\
95\% retained &$8.75\,10^{-3}$&$1.01\,10^{-4}$\\
90\% retained &$1.46\,10^{-2}$&$1.68\,10^{-4}$\\
50\% retained & unbounded & unbounded\\
Unselected, $b=.01$ &$4.02\,10^{-3}$&$4.62\,10^{-5}$\\
Unbiased, variance only &$8.44\,10^{-3}$&$9.70\,10^{-5}$\\\midrule
Unselected, Gaussian & GRW (s$^{-1}$)& CSL (s$^{-1}$)\\\midrule
100 nm &$3.50\,10^{-3}$&$4.02\,10^{-5}$\\
10 $\mu$m &$3.54\,10^{-3}$&$4.07\,10^{-5}$\\
100 $\mu$m &$4.00\,10^{-3}$&$4.60\,10^{-5}$\\
1 mm &$2.43\,10^{-2}$&$2.79\,10^{-4}$\\
10 mm &$2.11$&$2.42\,10^{-2}$\\\bottomrule
\end{tabular}
\end{center}
These are axis intercepts. At a common length, varying the time alone cannot separate the two rates. A second mass changes their relative weights. The variance-only row uses Cantelli's one-sided multiplier $\sqrt{159}$, since $1/(1+159)=.05/8$. The other rows change one assumption at a time.

Zhu et al.\ report $1.27\,10^{-5}$ s$^{-1}$ at $10\,\mu$m after apparatus correction and fitting. We subtract no simulated losses. Finite pulses, Raman acceptance and the likelihood of the reported fits require calibration. Neither the retention fractions nor a universal inverse follow from fringe summaries.
\newpage
\sect{Further boundary cases}
The six countermodels below delimit the hypotheses of Theorems 1--4.

\begingroup\small\raggedright
\begin{tabular}{@{}p{.035\linewidth}p{.92\linewidth}@{}}
\toprule
1. & \textbf{A perfect classical echo with zero phase information.} Copy the two labels, completely dephase in the copied basis, then apply the inverse gate. Both labels and the blank return perfectly. A balanced superposition becomes an equal mixture. The same label data allow any dephasing exponent, however large. A bound based solely on classical copying is impossible.\\[5pt]
2. & \textbf{A perfect channel echo with zero exposure.} Encode the bit in spin while both logical states have identical spatial mass profiles and identical motion, uncoupled to spin. GRW and mass-density CSL can act on position at any rate with no loss of spin coherence. Even a zero diamond error for that bit gives no upper bound. An uncounted protected memory gives the same counterexample by swapping the state out and back.\\[5pt]
3. & \textbf{A recovery with a side record.} The dephasing channel is a mixture of identity and a phase flip. Give the controller a record of the chosen error and it can undo either one. This is a mathematical counterexample to a recovery bound with correlated side information. Physical access to collapse noise is not assumed in GRW or CSL. The recovery in Theorem 2 is a channel on the counted output alone.\\[5pt]
4. & \textbf{A selected subensemble.} Record only events with a favorable phase error. The apparent contrast can approach unity while the unconditional coherence approaches zero. This is why arm geometry and acceptance are separate assumptions. An echo test that quietly discards failed trials has the same problem.\\[5pt]
5. & \textbf{Control and environment.} Hamiltonian control alone cannot replace lost volume within the same Markovian register. A non-Markovian bath can give that volume back. Colored collapse, dissipative variants, changing dimensions and interventions with hidden memory require separate derivations. A decay attributed entirely to collapse gives an upper limit only when the remaining effects do not restore the measured quantity.\\[5pt]
6. & \textbf{Composition.} A dephasing exponent $x$ attenuates a single coherence by $e^{-x}$. On the coherence between $0^n$ and $1^n$ independent copies give $e^{-nx}$. Fixed single-wire precision cannot guarantee a small joint error on unbounded powers. Collective CSL can amplify differently. This prevents reading Theorem 1 as a dimension-independent perturbation theorem.\\[5pt]
\bottomrule
\end{tabular}
\endgroup
\newpage
\sect{An unconditional experiment}
Fix the encoding and exposure before choosing the four inputs. Keep the label from the recovery. Test return in the preparation basis. Log losses, failed preparations, leakage and missing detections as failures. Establish separately that the scored success probability is bounded above by the modeled return plus $\beta$. A detector that repeats the requested label fails this calibration. A bound on half diamond implementation error can be included additively in $\beta$.

For $k>0$ successes among $m$ independent identically distributed trials invert the binomial upper tail at $\alpha$, giving the one-sided Clopper--Pearson limit $F_L=\operatorname{BetaQuantile}(\alpha;k,m-k+1)$, zero for $k=0$. Indeed, for any true probability the probability of observing a count with upper tail below $\alpha$ is at most $\alpha$ by monotonicity. If $F_L-\beta>3/4$, the four-state test yields
\[
 \lambda_G A_G+\lambda_C A_C\le-\log[4(F_L-\beta)-3]
\]
for validated lower exposures per unit rate. Allocate confidence jointly for uncertain exposures and calibration. Counting failures cannot by itself justify a closed two-level generator.

With zero failures in $10^5$ trials and $\alpha=.05$, $F_L=.05^{1/10^5}$. The exponent ceilings are $1.20\,10^{-4}$ at zero bias and $4.13\,10^{-3}$ at $\beta=.001$. For hypothetical resolved exposures $10^6$ and $10^{12}$ seconds the zero-bias intercepts are $1.20\,10^{-10}$ and $1.20\,10^{-16}$ s$^{-1}$. These are design sensitivities.

\sect{Verification}
Run \texttt{python3 verify.py}. The standard-library checks sample affine maps, interpolation, supertraces, Pauli channels and moving blocks, and recompute the tables. Lean checks the rectangle identity and its lower bound, the spectral chord sum, the dyad variance estimate, the singular-value inequalities, the two-axis comparison and the missing-event inequalities. Compactness, the conditional classification, operator reductions, dynamics and statistical interpretation remain paper arguments.
\newpage\begingroup\small
\raggedright

\endgroup
\clearpage\endgroup

%% file: sections/CE01.tex
% Adapted from papers/counterexamples/ce01_ketterer_holonomy/main.tex
\newgeometry{margin=.88in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\VolumeTwelve
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE01}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
\setlength{\emergencystretch}{2em}
\linespread{1.015}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE01  An exposed no-signaling law from an irrational rotation}{qfCE01}
{\LARGE\bfseries An exposed no-signaling law\\ from an irrational rotation\par}
\medskip
{\color{ink}\large One atom forces an extreme law onto a finite cycle. Without an alphabet bound, the loss sets a sharp limit on guessing any output.\par}

\sect{Four graphs on a circle}
Ketterer, Laversanne-Finot and Aolita conjecture that every extreme no-signaling law with compact outputs is a continuous-variable PR box \cite[v2, Conjecture~1]{CE01-p0}. In their Definition~2 and Eqs.~(12)--(13) an order-$q$ box uses four lists $a_0,a_1,b_0,b_1$ of $q$ distinct entries each. It draws a uniform index $i$ modulo $q$ and returns $(a_x(i),b_y(i+xy))$. We use the irrational circulation of Lovász \cite[Example~4.1]{CE01-flow} to give a counterexample.

Each input pair $x,y\in\{0,1\}$ specifies a Borel law on $[-1,1]^2$. No-signaling means that each local marginal depends only on the local input. Read both coordinates $u,v$ on $G=\mathbb R/2\mathbb Z$, with distance $d(s,t)=\min_{k\in\mathbb Z}|s-t-2k|$. Put $r=1-\sqrt2$.
\begin{theorem}
Draw $u$ uniformly on $G$, set $v=u+rxy$, and report representatives in $[-1,1)$. This behavior is the unique no-signaling minimizer of the continuous linear loss
\[
 L=\sum_{x,y=0}^1\mathbb E_{xy}\,d(v,u+rxy).
\]
It is therefore exposed.
\end{theorem}
\begin{proof}
Translation preserves normalized length, so the law is no-signaling and gives zero. Every minimizer lies almost surely on the four specified graphs. The three diagonal graphs identify all four circle marginals. The last graph makes their common law invariant under translation by $r$. Its integer translates are dense, hence integration of each continuous function is invariant under every translation. The common law is normalized length. It gives the identified endpoints zero mass, so the lift to the closed interval is unique. Each graph law is now fixed. A unique linear minimizer is extreme. Its atomless marginals exclude every finite order.
\end{proof}
\newpage
\sect{The finite-output minimum}
Write $\|t\|=d(t,0)$. For $N\ge1$ set
\[
 a_N=\min_{1\le j\le N}\frac{\|jr\|}{j}.
\]
\begin{theorem}
If any one local marginal is supported on at most $N$ points, the minimum of $L$ is $a_N$. More generally, if that marginal has mean distance $e$ to a nonempty set $S$ of at most $N$ points, then $L+2e\ge a_N$.
\end{theorem}
\begin{proof}
For any 1-Lipschitz $f$ and any local circle marginal $\mu$,
\[
 \int [f(t+r)-f(t)]\,d\mu(t)\le L .
\]
Indeed follow the contexts around the cycle
$A_1\to B_1\to A_0\to B_0\to A_1$, beginning at $\mu$. Use $f(\cdot+r)$ until the first arrow $A_1\to B_1$, switch there to $f$, and finish with $f$. Each difference of expectations is bounded by its edge loss. Intermediate terms cancel by no-signaling.

Give the arrow $s\to t$ weight $a_N-d(t,s+r)$ for $s\in S$, $t\in G$. Every simple cycle of length $j$ has nonpositive weight, since its distances sum to at least $\|jr\|$ by the triangle inequality. Define $f(t)$ as the maximum weight of a path ending at $t$, allowing the empty path. Removing loops never decreases weight. Thus we need only the finitely many lists of distinct sources in $S$. The endpoint may be arbitrary. Only the last edge depends on it, making $f$ 1-Lipschitz.

Appending $s\to s+r$ gives $f(s+r)-f(s)\ge a_N$ on $S$. Off $S$ one loses at most $2d(t,S)$. Integration proves the bound.

For equality take $s_i=ir$, $0\le i<j$, with $j$ minimizing the ratio. Draw $i$ uniformly and return $(s_i,s_{(i+xy)\bmod j})$. Irrationality gives distinct points, so this is an order-$j$ box. Only the closing jump costs anything, giving $L=\|jr\|/j$.
\end{proof}
\sect{Resolution and limits}
For any $j\ge1$, $|m^2-2j^2|\ge1$ and $|m+j\sqrt2|\le1+2j\sqrt2<4j$ for $m$ nearest to $j\sqrt2$ among integers of parity $j$, so $\|jr\|=|m-j\sqrt2|$. Hence $a_N\ge1/(4N^2)$.

The order-$j$ cycles have losses at most $1/j$. Weak compactness on the closed square, closed marginal constraints and continuity of the loss force convergence to the unique minimizer. The sequence in Appendix~C of \cite{CE01-p0} has a nonextreme limit. Both examples agree with the density theorem there.

\newpage
\sect{Which extreme laws can have atoms?}
Barrett et al.\ classify the finite-output vertices \cite[Theorem~1]{CE01-finite}. The following condition suffices even if the remaining mass could be continuous. Here an atom means a point of positive probability.
\begin{theorem}
If any local marginal has an atom, the behavior is extreme if and only if it is a finite-order PR box, including deterministic laws at order one.
\end{theorem}
\begin{proof}
Tag the four local output intervals by $A_1,B_1,A_0,B_0$ in that cyclic order. Orient the joint laws along the arrows and give each weight $1/4$. No-signaling says that the resulting edge measure $\gamma$ has equal first and second marginals. Conversely, balance forces equal mass at all four tags. Restriction to the four arrows and rescaling recover the behavior.

This affine correspondence turns extremality into a simple test. Every balanced $0\le\nu\le\gamma$ must be proportional to $\gamma$, since otherwise normalizing $\nu$ and $\gamma-\nu$ gives a proper decomposition.

Write $\gamma(du,dv)=\pi(du)K_u(dv)$ by disintegration on a standard Borel space. Fix an atom $a$ of $\pi$ and a Borel set $B$. Starting from zero iterate
\[
 T\nu=\gamma|_{\{a\}\times B}+(\nu_2|_{\{a\}^c})K ,
\]
where the second term retains both coordinates and $\nu_2$ is the second marginal. This map is increasing and preserves $[0,\gamma]$ since $\nu_2\le\pi$ and the terms use disjoint rows of $\gamma$. Monotone convergence gives a fixed point. Its marginals agree off $a$, hence at $a$ by equality of totals.

The fixed point is therefore proportional to $\gamma$. Its row at $a$ retains precisely the part in $B$, so $K_a(B)$ is zero or one. For each set in a countable separating family, choose the side of full measure. The intersection still has measure one and contains at most one point. This gives a unique successor. Balance makes its mass at least that of $a$. Iterating visits finitely many points and yields a cycle. The minimum edge mass on this cycle supplies a nonzero balanced part, so the whole law is uniform there.

The tags give a cycle of length $4q$. Label the $q$ visits to each tag modulo $q$, starting just after the first arrow, so that only $A_1\to B_1$ increments the index. The cycle has distinct vertices. Reading each pair in its original coordinate order gives the order-$q$ law. Conversely, balance makes any dominated circulation on this cycle constant on its edges.
\end{proof}
\newpage
\sect{The price of a correct guess}
Let $p$ be the required probability of guessing one local output exactly. A guess may use a classical flag independent of the inputs if the law conditioned on the flag is no-signaling. Average both success and loss over the flag.

Start with $(h,q)=(1,1)$ and write $(H,Q)=(3h+4q,2h+3q)$ for the next pair. For consecutive pairs set
\[
 x=q\sqrt2-h,\quad y=Q\sqrt2-H,\quad
 t=\frac{x-y}{Q-q},\quad c=x+qt=y+Qt .
\]
\begin{theorem}
For $1/Q\le p\le 1/q$ the minimum loss at success at least $p$ is $cp-t$. The corners occur at $p=1,1/5,1/29,1/169,\ldots$ and accumulate at $(p,L)=(0,0)$. In particular $p^2\le 2\sqrt2\,L$ with best possible constant.
\end{theorem}
\begin{proof}
First suppose $\|jr\|+jt\ge c$ for every integer $j\ge1$. For a guess $z$ on the circle use the 1-Lipschitz function
\[
 f(u)=\min_{n\ge0}\bigl(nt+d(u+nr,z)\bigr).
\]
Only $nt\le1$ matters. The quantity $t+f(u+r)-f(u)$ is nonnegative by shifting the index. At $z$ it is at least $c$ since $f(z)=0$. Theorem~2’s integral inequality gives $L+t\ge cp$. More generally a hit within circle distance $\eta$ gives $L+t\ge(c-2\eta)p$ when $p$ denotes the hit probability. Apply each line conditionally and average with the common flag law.

To check the premise, the recurrence gives $h^2-2q^2=-1$, odd $h,q$, $qH-Qh=2$, $Q\ge5q$ and $0<y=(3-2\sqrt2)x<x/5$. Write $\|jr\|=|j\sqrt2-m|$ with $m\equiv j\bmod 2$. The determinant gives integer coordinates $(j,m)=a(q,h)+b(Q,H)$ since both Cramer numerators are even. Thus
\[
 \|jr\|+jt=|ax+by|+jt\ge (a+b)c .
\]
If $a+b\le0$, then $j>0$ forces $b\ge1$ and $a\le-1$. Since $qt\le x/4$ and $Qt=c-y$, the alternative bound is
\[
 -a(x-qt)+b(Qt-y)\ge 2(x-y)>c .
\]
At the indicated denominators $\|qr\|=x$ since $0<x<1$ and $h$ has the correct parity. The cycles of Theorem~2 give pairs $(1/q,x/q)$ and $(1/Q,y/Q)$ for the same guess $0$. Mixing them fills the segment. At zero use Theorem~1. Finally $2\sqrt2\,qx=1+x^2$ proves the quadratic bound at the corners and convexity extends it between them. As $x\to0$, the ratios $p^2/L$ approach $2\sqrt2$.
\end{proof}
\newpage
\sect{What two possible outputs cost}
A binary marginal guarantees a guess with $p\ge1/2$. With just two possible outputs Theorem~2 gives $a_2=\sqrt2-1$. With only a guessing requirement, the first segment of Theorem~4 gives
\[
 L_{\min}(1/2)=\tfrac14-(\tfrac32-\sqrt2)=\sqrt2-\tfrac54 .
\]
The attaining mixture uses order one with probability $3/8$ and order five otherwise. Its mass at zero is $3/8+(5/8)/5=1/2$.

\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Irrational $r$ & For $r=2/j$ every translate of the uniform $j$-point grid attains zero.\\[3pt]
Extremality & Mixing a deterministic law and Theorem~1 gives atoms and a continuous part.\\[3pt]
\shortstack[l]{Conditional\\no-signaling} & Revealing $u$ in Theorem~1 predicts Alice exactly. Bob's conditional law at $y=1$ depends on $x$.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
A second no-signaling zero-loss law, a code beating $a_N-2e$, a branching atom in an extreme law or a guess above $(L+t)/c$ would refute the respective result under the stated assumptions.
\sect{Verification}
{\small Run \texttt{python3 verify.py} for exact circulation, transport and return tests. Lean proofs in \texttt{CE01} use no external axioms. See \texttt{exposed}, \texttt{quantizedBound}, \texttt{sharp}, \texttt{extremeAtom}, \texttt{guessMinimum}, \texttt{guessAttain}, \texttt{sharpRate} and \texttt{halfGuess}.\par}
\clearpage\endgroup

%% file: sections/CE02.tex
% Adapted from papers/counterexamples/ce02_colbeck_renner_single_isometry/main.tex
\newgeometry{margin=.84in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE02}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{4pt}
\setlength{\emergencystretch}{2em}
\linespread{1.0}\raggedbottom
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Tr}{\operatorname{Tr}}
\normalfont\normalsize
\pdfbookmark[0]{CE02  Optimal forecasts for a Schmidt measurement}{qfCE02}
{\LARGE\bfseries Optimal forecasts for a Schmidt measurement\par}
\smallskip
{\color{ink}\large A fair record has optimal forecast accuracy $7/8$ in a fixed five-dimensional apparatus. With collective tests, Schmidt rank $192$ is the least auxiliary rank that can reduce the optimum to $3/5$.\par}

\sect{A fixed experiment}
Consider a pure state $\sum_i\sqrt{p_i}\ket{ii}$ in finite dimension. A binary flag $G$ has a setting-independent distribution. For each pair of finite local POVMs the joint table, summed over $G$, must agree with the Born rule. Within each branch of positive mass, local marginals must be independent of the distant setting. Procedures are settings. The conditional tables need neither a local hidden-variable model nor a quantum realization.

Write $w_i=\Prob(G=0,i)$ when a Schmidt basis is read. Both wings give the same $w_i$ by perfect agreement. Against the full basis on the other wing, any specified grouping gives the corresponding sums of these masses. This follows because each forbidden cell stays zero on both branches.

\begin{theorem}
The possible vectors $w$ are exactly those satisfying
\[
 0\le w_i\le p_i,\qquad 0\le w_j-w_i\le p_j-p_i
 \quad\text{when }p_i\le p_j .
\]
For a binary grouping $X$ of the labels, sort the two lists of weights separately in decreasing order as $a_i,b_i$ and pad with zeros. Then
\[
 \max \Prob(G=X)=\sum_i \max(a_i,b_i).
\]
\end{theorem}
An arbitrary predictor can be reduced to its binary guess. Requiring guesses to be balanced adds just $\sum_i w_i=1/2$. The spectral conditions apply to a single fixed state. Extension to auxiliary systems is a separate requirement. This distinction matters for the completeness claims in \cite{CE02-p0,CE02-later}.

\sect{Why the weights must be ordered}
Take two labels with weights $u^2\ge v^2$, $u>0$. At either wing use the binary test for the real unit vector proportional to $(1,x)$ on these labels. Write $F(x)$ for the average over the wings of the joint mass of $G=0$ and a yes. In particular $F(0)$ is the heavy label's mass. Denote the light label's mass by $w_\ell$.

On a pair of tests the difference between the flagged yes masses is at most the unconditional probability of yes followed by no. Indeed, the joint yes-yes cell cancels. Average the bound over both orientations. The two Born calculations give
\[
 F(x)-F(y)\le\frac{(vx-uy)^2}{(1+x^2)(1+y^2)},\qquad
 w_\ell-F(x)\le\frac{v^2}{1+x^2}.
\]
For the first, subtract the joint yes probability $(u+vxy)^2/[(1+x^2)(1+y^2)]$ from $(u^2+v^2x^2)/(1+x^2)$.

For every positive integer $n$,
\[
 F(x)-F(0)\le u^2x^2/n .
\]
Take $y=0$ for the base case. At the induction step put $y=(v/u)xn/(n+1)$. Dropping the denominators in the first bound and applying the induction hypothesis at $y$ gives
\[
 (vx-uy)^2+u^2y^2/n=v^2x^2/(n+1).
\]
First send $n$ to infinity, then $x$ to infinity. Thus $w_\ell\le F(0)$. Applying the same argument to $G=1$ bounds the complementary masses. The proof includes ties. Zero weights have zero mass.

This comparison uses the chain principle of \cite{CE02-chain} and two-label tests related to the Hardy ladders in \cite[Appendix~A]{CE02-ladder}. Here the finite estimate works at every weight ratio. It already bounds the hit rate, since for paired masses $c_i,d_i$ on the zero branch, $c_i+b_i-d_i\le\max(a_i,b_i)$.

\sect{Constructing the joint tables}
Interpolate the points $(p_i,w_i)$ and $(0,0)$ linearly, continuing constantly above the largest weight. Call the result $B$. Both $B(t)$ and $A(t)=t-B(t)$ are nonnegative and nondecreasing for $t\ge0$. Set $\rho=\operatorname{diag}(p_i)$ and $H=\sqrt\rho$. Write Bob's effects transposed in the paired basis.

For any effects $P,Q$ one has
\[
 \Tr(PHQH)\le\Tr(PA(\rho))+\Tr(QB(\rho)). \tag{1}
\]
To see this, take a singular value $s>0$ of $\sqrt P H\sqrt Q$, with left and right unit vectors $\xi,\eta$. Put $x=\sqrt P\xi$ and $y=\sqrt Q\eta$. For $t\ge0$,
\begin{align*}
 &[A(t)+B(s^2)][B(t)+A(s^2)]-s^2t\\
 &\hspace{2em}=[A(t)-A(s^2)][B(t)-B(s^2)]\ge0 .
\end{align*}
Apply the arithmetic--geometric mean inequality with these two bracketed factors at $t=p_i$ multiplying $|x_i|^2,|y_i|^2$. Since $x^\dagger Hy=s$ and both vectors have norm at most one, summation gives
\[
 2s^2\le x^\dagger A(\rho)x+y^\dagger B(\rho)y+s^2.
\]
Sum over orthonormal singular families. The remaining sum of squared singular values equals the squared Hilbert--Schmidt norm, and $\sum xx^\dagger\le P$, $\sum yy^\dagger\le Q$. This proves (1).

For POVMs $E_i,F_j$, seek the branch $G=0$ as a subtable of $q_{ij}=\Tr(E_i H F_j H)$ with row and column masses $\Tr(E_i B(\rho))$ and $\Tr(F_j B(\rho))$. They have equal total. For every row subset $S$ and column subset $T$ the requested mass difference is at most $q(S,T^c)$. This is (1) with $P=\sum_{i\in S} E_i$ and $Q=\sum_{j\in T} F_j$, after rearrangement.
\newpage
\sect{Sufficiency of the subset bounds}
Among $0\le t\le q$ minimize the sum of squared row and column errors. Write $r_i,s_j$ for the requested totals minus the achieved ones. Increasing cell $ij$ by $\delta$ changes the objective by $2\delta(\delta-r_i-s_j)$. Thus at a minimum $t_{ij}=q_{ij}$ for $r_i+s_j>0$ and $t_{ij}=0$ for $r_i+s_j<0$.

Choose $S=\{i:r_i>0\}$ and $T=\{j:s_j<0\}$. The achieved difference is $t(S,T^c)-t(S^c,T)=q(S,T^c)$. The subset bound gives $\sum_S r_i-\sum_T s_j\le0$. Thus all row errors are nonpositive and all column errors nonnegative. Their sums agree, so every error vanishes. The complementary subtable supplies $G=1$. Each wing's branch marginals depend only on its own measurement, as required.

\sect{Attaining the optimum}
Label the two groups zero and one. Choose $B(t)$ to be the length of
\[
 (0,t]\ \cap\ \bigcup_{i:b_i<a_i}(b_i,a_i].
\]
Every interval $(a_j,b_j]$ with $a_j<b_j$ misses this union. Indeed for $i\le j$ we have $b_i\ge b_j$, and for $i\ge j$ we have $a_i\le a_j$. Thus $B(a_i)-B(b_i)=\max(a_i-b_i,0)$ for every pair. The constructed flag attains every term of the upper bound simultaneously. This proves Theorem~1.

The same constraints give a finite linear program for a prescribed guess frequency. Keep one variable for each distinct positive weight. It suffices to enforce the two difference bounds between neighbors in sorted order, starting at zero. All other bounds follow by addition.

\sect{A fair pointer}
Take weights $(1/2,1/8,1/8,1/8,1/8)$ and group the heavy label against the four light ones. The event masses are $x$ on the heavy label and $y$ on each light one. Hence
\[
 0\le y\le1/8,\qquad 0\le x-y\le3/8.
\]
The accuracy $x+1/2-4y$ reaches $7/8$ at $(3/8,0)$. Under $x+4y=1/2$ it reaches $4/5$ at $(2/5,1/40)$.

\sect{One independent copy}
Suppose the flag extends to two copies with all collective local measurements and preserves the original flagged readout on the first. The weights of $(i,j)$ and $(j,i)$ coincide, so Theorem~1 forces equal flag masses on these labels. Summing shows that the flag has the same joint law with either grouped bit. Independence from the second bit alone therefore removes every advantage on the first.

This independence is stronger than appending an independently prepared pair. The auxiliary calculation below permits a flag correlated with both readouts.
\newpage
\sect{Which measurement is fixed?}
The published supplement to Colbeck and Renner \cite{CE02-p0} specifies the instrument in (S1)--(S2), permits one realization in footnote~2 and states Theorem~1 on p.~4. The corresponding preprint labels are (S.9)--(S.10) and footnote~1.
\begin{theorem}
With that single realization and the listed free-choice variables, QMa, QMb and FR permit the preceding fair pointer and its $7/8$ forecast. The Markov conclusion fails under these quantifiers.
\end{theorem}
Take the constant input $A=\bar a$, the pure qubit $\ket{+}$ and Kraus operators $\ket{x}\!\bra{x}$ for $x=0,1$. In system, device and environment order use the isometry
\[
 V\ket0=\ket{000},\qquad V\ket1=\tfrac12\sum_{j=1}^4\ket{1jj}.
\]
The images are orthonormal. Projecting the device onto label zero or its complement and tracing out device and environment kills off-diagonal terms and returns the specified instrument for every input. This verifies (S1). The initial bit $X$ is fair, giving QMa. Across device versus remainder the squared Schmidt coefficients are precisely those on the preceding page.

Sample $(X,G)$ first, with rows indexed by $G$ and columns by $X$,
\[
 \begin{pmatrix}3/8&0\\1/8&1/2\end{pmatrix}.
\]
At the designated device setting $A'=\bar a$, put $X'=X$ and sample $Y$ from its conditional row in the table of Theorem~1. At other settings draw $(X',Y)$ from the table given $G$, independently of $X$ given $G$. Thus all unconditioned follow-up tables are Born tables, and QMb holds.

Use independent full-support settings on arbitrary finite or countable menus and let $C$ read $Z=G$. With simultaneous unit-duration intervals ten light-time units apart, FR requires $A'\perp(B,C,Y,Z)$, $B\perp(A',C,X',Z)$ and $C\perp(A',B,X',Y)$. These follow from the branch marginals and independent query. Yet $X$ and $Z$ are dependent given $A,C$.

Part III of the 2011 supplement chooses an isometry after refining the outcomes. The single allowed realization need not be that one. Uniform probabilities for the two pointer values here coexist with a nonuniform spectrum.

\sect{Predicting a product}
Fankhauser \cite[p.~148]{CE02-fank}, Eq.~(8.6.6), fixes each local law. The joint independence inferred there needs more. For singlet spin tests with signs $U,V$ and correlation $c$, use one setting-independent fair sign $H$ and conditional probabilities
$(1+uv(c+Hd))/4$, with $d=1-|c|$. These average to the Born table and both margins stay fair. Use unchanged laws for other POVM pairs. At $c=0$, $H=UV$ surely. This is optimal since $|c\pm d|\le1$ is necessary for any two conditional means, and $E[HUV]=d$.
\newpage
\sect{How much auxiliary entanglement suffices?}
Take two Schmidt weights $p>q>0$, $p+q=1$, and append a pure auxiliary pair in tensor product, with weights $w_j$ and Schmidt rank at most $n\ge1$. Allow all collective local measurements. The target $X$ still reads just the first pair. The flag may depend on the preparation. Measure prediction by the mean absolute change
$A=E|\Prob(X=0\mid G)-p|$.

\begin{theorem}
Put $c=q/p$. For each increasing list of counts $0=i_{-1}<i_0<\dots<i_m\le n$, form
\[
 W=\sum_{k=0}^m c^k(i_k-i_{k-1}),\qquad
 D=(1-c)\sum_{k=0}^m c^k(c i_k-i_{k-1})_+ .
\]
Then $\min_w\max_G A=2p^2\lambda$, where $\lambda=\min D/W$. A minimizing list gives optimal weights $c^k/W$ repeated $i_k-i_{k-1}$ times. For $1/c=s$ an integer and $h=\lceil\log_s n\rceil$,
\[
 \lambda=\frac{c(1-c)}{h(1-c)+c^h n}.
\]
\end{theorem}

\textbf{Fix the spectrum.} Group the flag values with posterior at least $p$. This preserves $A$ since the deviations sum to zero. By Theorem~1 the largest $A$ is the maximum of
$2[q\sum B(pw_j)-p\sum B(qw_j)]$.
The slope bound lets us write $B(px)/p=\int_0^x f(t)\,dt$ with $0\le f\le1$. For $t>0$ put $N(t)=\#\{j:w_j\ge t\}$. Taking $f$ to indicate positive coefficient gives
\[
 \max_G A=2p^2\int_0^\infty[cN(t)-N(t/c)]_+\,dt .
\]
For the proposed weights the integral is $D/W$ by summing the intervals $(c^{k+1}/W,c^k/W]$. Below the last interval both counts agree.

\textbf{All other spectra.} Starting at count $i$ let $V_i$ be the minimum remaining $D-\lambda W$, restarting the powers at one and allowing an empty continuation. Thus $V_i\le0$ and $V_0=0$. Taking $j$ next gives
\[
 (1-c)(cj-i)_+\ge\lambda(j-i)+V_i-cV_j\qquad(0\le i\le j\le n).
\]
This holds also for $i=j$ since $V_i\le0$. Insert $i=N(t/c)$, $j=N(t)$ and integrate. The $V$ terms cancel by substitution and $\int(j-i)=1-c$. This proves the minimum.

\textbf{Integer ratio.} Continue the last count forever. Then $W=(1-c)\sum_{k\ge0}c^k i_k$. Telescoping gives $1\le i_0\le D/[c(1-c)]$ and $c^k i_k\le D/[c(1-c)]$ for every $k$. Use this bound for the first $h$ terms and $i_k\le n$ thereafter. Thus $W\le [h(1-c)+c^h n]D/[c(1-c)]$. The counts $\min(s^k,n)$ attain equality.

\textbf{The fair pointer.} For the five labels above the hit rate becomes
$1/2+\sum_j [B(w_j/2)-4B(w_j/8)]$.
With $c=1/4$ the same argument gives minimum optimal accuracy $1/2+2\lambda$. Rank $191$ gives $1151/1918>3/5$ and rank $192$ gives $3/5$. Thus $192$ is the first sufficient rank for this accuracy. Colbeck and Renner \cite{CE02-later} use van Dam and Hayden’s auxiliary states \cite{CE02-vdh}. Zanoni et al.\ \cite[Theorem~4]{CE02-zan} measure conversion by a maximal prefix deficit. Our objective is prediction.

\newpage
\small
\sect{Scope and boundary cases}
Landsman's conditional agreement theorem uses CQ, UI, CP, PI, PE and SE together \cite[Thm.~4.1]{CE02-lands}. The fixed experiment here imposes fewer identifications.
Hermens \cite{CE02-p1} questions the identification of conditional probabilities across descriptions. Theorem~3 of \cite{CE02-later} uses auxiliary entanglement with a sequence qualification in footnote~15. Our finite optimum allows a separate model for each preparation.

\begin{tabular}{@{}p{.24\linewidth}p{.73\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
One apparatus & One Schmidt label of weight $1/2$ per outcome makes every forecast independent of the bit.\\[3pt]
FR as listed & Add $X$ as a prior record. For Bob reading the matching group, $\Prob(X\ne Y)$ changes from zero at the pointer to $2(1/8)(1/2)/(5/8)=1/5$ away from it. This breaks the enlarged FR.\\[3pt]
All finite menus & With the matching basis alone one can reveal the label even for equal weights. Ignoring the auxiliary pair also leaves the original $7/8$ forecast available.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
A violation of (1) by two effects or a valid flag outside the ordered mass bounds would refute Theorem~1. A failed FR independence would defeat Theorem~2. A rank-$191$ spectrum capping accuracy at $3/5$ would refute the cutoff.

\sect{Verification}
Run \texttt{python3 verify.py} for the flow, instrument, parity and rank tests. Lean uses no external axioms. In \texttt{CE02}, see \texttt{twoWingWalk}, \texttt{spectralOrder}, \texttt{measurementForecast}, \texttt{forecastUpper} and \texttt{forecastAttain} for Theorem~1. Theorem~2 uses \texttt{fiveBest}, \texttt{fiveReach}, \texttt{pointerInstrument}, \texttt{readFlagLaw} and \texttt{joinFlagLaw}. For Theorem~3 see \texttt{rankValue}, \texttt{minimumChange}, \texttt{optimalPowers} and \texttt{pointerCutoff}.

\newpage\begingroup\small\setlength{\parskip}{0pt}
\let\oldrefs\thebibliography
\renewcommand{\thebibliography}[1]{\oldrefs{#1}\setlength{\itemsep}{2pt}}
\raggedright

\endgroup
\clearpage\endgroup

%% file: sections/CE03.tex
% Adapted from papers/counterexamples/ce03_hofer_szabo_qft_screening/main.tex
\newgeometry{margin=.84in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE03}
\fancyhead[R]{\small\sffamily Local operations}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.04}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE03  Local heralding and early-announcement bounds}{qfCE03}
{\LARGE\bfseries Local heralding and early-announcement bounds\par}
\medskip
{\color{ink}\large Two instruments can have the same effects even when only one records success before the choice of a setting. For two binary tests at Alice and any finite menu at Bob, the observed table gives the exact minimum change in hidden success probability. A separate example shows why preparing a pure local state need not amount to selecting a minimal projection.\par}

\sect{A coin before the setting}
Share $\ket\Phi=(\ket{00}+\ket{11})/\sqrt2$. Alice measures $Z$ or $X$. Bob tosses a coin with success probability $p$, records the result, receives an independent bit $y$, then on success reads $D_y=(Z+(-1)^y X)/\sqrt2$. A measurement made entirely after receiving $y$ can use the same effects
\[
 F_{\pm|y}=p(I\pm D_y)/2,\qquad F_{\bot|y}=(1-p)I.
\]
The two procedures agree on every input state. At $p=1/2$ an ordinary local model fits every cell, failures included. Yet any such model must change its hidden success probability by at least $\sqrt2-1$ on average between settings. Thus no local model respects the earlier coin record.

Time-ordered locality and its behavior under postselection are established in \cite{CE03-seq}, Definition 2 and Propositions 1 and 3. Pironio \cite{CE03-chsh}, Theorem 1 and Lemma 5, characterizes ordinary locality for the entire menu considered here. Our question is quantitative. Among all local models of the \emph{raw} data, how far must the success decision depend on the setting?

\sect{The cost}
Write a local model as $P(a,b|x,y)=\int A_x(a|\lambda)B_y(b|\lambda)\,d\mu$. Set $h_y=1-B_y(\bot|\lambda)$. We minimize
\[
 \Delta=\max_{y,z}\int |h_y-h_z|\,d\mu.
\]
Zero cost means Bob can draw the flag first and the conditional result later. The choice of $y$ remains free on failures.
\newpage
\sect{A test on raw frequencies}
Let $x=0,1$ and $a=\pm1$. Bob has any nonempty finite set of settings. Allow any finite number of successful outputs $b$ and one failure $\bot$. Assume no-signaling and that $f_{ax}=P(a,\bot|x,y)$ is independent of $y$. Put $f_*=\min_{a,x} f_{ax}$ and $p=1-\sum_a f_{ax}$. Keep all probabilities unnormalized on success.

For an output at setting $y$ let $(w,r,s)$ be its probability and its two joint probabilities with $a=+1$ at settings $0,1$ respectively. Set
\[
 \ell=\max(0,r+s-w),\quad u=\min(r,s),\qquad
 L_y=\sum_{b\ne\bot}\ell_{by},\quad U_y=\sum_{b\ne\bot}u_{by}.
\]
Define $g=(\max_y L_y-\min_y U_y)_+$.

\begin{theorem}
The full table is local exactly when $g\le f_*$. In that case $\min\Delta=4g$. In particular a local realization with an earlier flag exists exactly when $g=0$.
\end{theorem}

\sect{Four instructions suffice}
Draw both Alice answers independently conditional on $\lambda$. Group by the resulting pair of signs. This leaves four instructions with fixed weights. Replacing Bob's responses by conditional averages in each group preserves the data and cannot increase any of the costs, by the triangle inequality. Conversely a list of such weights and responses is itself a local model.

The four masses for a particular output, in order $++,+-,-+,--$, must be
\[
 (t,r-t,s-t,w-r-s+t).
\]
They are nonnegative exactly for $\ell\le t\le u$. Thus the total $++$ mass $t_y$ on success ranges over $[L_y,U_y]$. Interpolating all endpoints with one coefficient gives every intermediate value. The failure interval $[l,h]$ is fixed and has width
\[
 h-l=\min(r,s,w-r,w-s)=f_*
\]
using the failure triple. The only remaining constraint is that $t_y$ plus the failure $++$ mass be constant. Indeed the total one-site marginals already agree.
\newpage
\sect{Necessity and attainment}
The range of the $t_y$ must have length at least $g$ and at most $h-l$. The four successful masses change between $y$ and $z$ by
\[
 (t_y-t_z)(1,-1,-1,1).
\]
The sum of their absolute changes equals the cost for this pair on the four instructions. It is $4|t_y-t_z|$.

Conversely put $u_0=\min_y U_y$. Take $t_y=\max(u_0,L_y)$, and on failure use $u_0+g+l-t_y$. These values fit all intervals if $g\le h-l$. The four total weights are now independent of $y$. Divide the mass of each output by the corresponding instruction weight, omitting zero weights. This constructs Bob's responses and attains $4g$. The proof includes $p=0$ and $p=1$. \hfill$\square$

\sect{Equivalent score}
Set $m_0=2r-w$, $m_1=2s-w$ in each successful cell. Then
\[
 4g=\left(\max_y\sum_b|m_0+m_1|+
            \max_z\sum_b|m_0-m_1|-2p\right)_+ ,
\]
with sums over successes at the indicated setting. Expand the absolute values and use the common successful Alice marginals. Each sum chooses the best binning of Bob's outputs into signs. In the two-setting binary case a constant binning or using the same measurement twice gives at most $2p$ in total, since the two binned answers then have a joint law with either Alice choice. Thus $4g$ is the excess of the largest raw CHSH score over $2p$, scoring failures as zero. The opening example gives $2\sqrt2\,p$ and $f_*=(1-p)/2$. Ordinary locality ends at $p=1/\sqrt2$.

\sect{Why a failure rate is insufficient}
In units of $1/20$ take three successful triples per row,
\[
 \begin{array}{ccc}
 (3,3,3)&(3,0,0)&(2,2,2)\\
 (3,3,0)&(3,0,3)&(2,2,2)\\
 (3,1.5,1.5)&(3,1.5,1.5)&(2,2,2).
 \end{array}
\]
Here $g=3/20$. Failure $(12,3,7)/20$ permits locality at cost $3/5$. Changing it to $(12,2.8,7)/20$ excludes locality at the same failure rate.
\newpage
\sect{Fixed commuting laboratories}
Let $\mathcal A,\mathcal B$ be commuting von Neumann algebras. Assume $\mathcal A$ contains a unital qubit and the unit vector $\Omega$ is cyclic for $\mathcal B$. Choose Alice Pauli signs $Z,X$ perpendicular to the reduced Bloch vector. Both are fair. This application uses the cyclicity argument of Verch and Werner \cite{CE03-distill}, Lemma 6.1 and Theorem 6.2.

Write the space as $\mathbb C^2\otimes K$. Fix a unit vector $\xi\in K$. Pick $R_j\in\mathcal B$ with $R_j\Omega$ as close as desired to $\ket j\otimes\xi/\sqrt2$, $j=0,1$. Bob appends a local qubit and applies the success operator
\[
 V\psi=c\sum_j R_j\psi\otimes\ket j .
\]
Scale $c>0$ so $H=V^\dagger V\le I$ and $0<p=\langle H\rangle\le1/4$. Use $\sqrt{I-H}$ on failure. On success the normalized vector approaches a Bell pair tensored with $\xi$. Reading $D_y$ on Bob's qubit gives a raw CHSH score whose ratio to $p$ approaches $2\sqrt2$. All induced effects lie in $\mathcal B$. Since $f_*\ge 1/2-p$ and $4g\le2p$, the raw table is local, while $g>0$ for sufficiently good approximations.

\sect{The limiting rate}
Suppose also that $\Omega$ separates $\mathcal M=\mathcal A\vee\mathcal B$. Write $S=\sum_y\langle C_y B_y\rangle$, with $C_y=Z+(-1)^yX$ and $B_y$ the signed difference of Bob's two success effects. Since $-H\le B_y\le H$, commutation and $C_y^2=2I$ give
\[
 0\le W=H/2-\sum_y C_y B_y/(4\sqrt2)\le H .
\]
For the third Alice Pauli $U$, $UWU=H-W$. Put $r=\langle W\rangle$. Given $\eta>0$, take $T\in\mathcal M'$ with $\|U\Omega-T\Omega\|<\eta$. Such vectors are dense since the projection onto $\overline{\mathcal M'\Omega}$ lies in $\mathcal M$ and fixes $\Omega$. Applying $\sqrt W$ gives
\[
 \sqrt{p-r}\le\eta+\|T\|\sqrt r.
\]
The same $T$ works for all Bob tests. As $S/p\to2\sqrt2$, $r\to0$, so $p\to0$. This algebraic limit provides no lower bound on an experimental rate.
\newpage
\sect{A pure branch need not be a projection}
There is a second ambiguity in inferring procedures from records. Hofer-Szab\'o and Vecserny\'es \cite{CE03-screen}, pp.~13--14, describe a change of state by a completely positive map $T$ of positive success probability,
\[
 \omega(C)=\varphi(T(C))/\varphi(T(I)).
\]
P1 requires a pure restriction to the local algebra $M$. P2 requires $T(B)=BT(I)=T(I)B$ on the remote algebra $N$. The passage before Definition 2 prescribes selection by a minimal projection for atomic algebras. This necessity fails already for two qubits.

\begin{theorem}
On $M=M_2\otimes I$, $N=I\otimes M_2$, let the input be
$\rho=v\ket\Phi\langle\Phi|+(1-v)I/4$, $0<v<1$. A unital reset satisfies P1 and P2. No selective minimal projection in $M$ reproduces even its remote output.
\end{theorem}
Take $T(A\otimes B)=\langle0|A|0\rangle I\otimes B$. The state-picture Kraus operators $\ket0\langle i|\otimes I$ give the output $\ket0\langle0|\otimes I/2$. Selecting any rank-one qubit projector $P$ has probability $1/2$ and yields the remote state
\[
 \sigma_P=vP^T+(1-v)I/2,\qquad
 \tr[(\sigma_P-I/2)^2]=v^2/2 .
\]
Indeed $\tr_A[(P\otimes I)\ket\Phi\langle\Phi|]=P^T/2$ by expansion. \hfill$\square$

\sect{Screening survives}
If $M,N$ commute and $\omega|_M$ is pure, then for $0\le B\le I$ in $N$ the functional $A\mapsto\omega(AB)$ lies between zero and $\omega|_M$. Normalize it and its complement. Extremality forces both to equal $\omega|_M$ after normalization. A positive functional of zero mass vanishes. Thus $\omega(AB)=\omega(A)\omega(B)$, first for effects and then by linearity. This proves the screening step in Eq.~(22) when the shielding algebra contains Alice's observable. Proposition 1 is unaffected.

The argument assumes an output state exists. It does not supply a pure normal state on a type III factor. Separation alone cannot exclude pure normal states either. The vector $\Phi$ separates $M_2\otimes I$ since $(A\otimes I)\Phi=0$ forces both columns of $A$ to vanish.
For spacetime measurements one must additionally specify a coupling. Fewster and Verch \cite{CE03-local}, Theorem 3.4, relate postselection spacelike to the coupling region to the correlation with the induced effect. The finite reset tests the algebraic claim only.
\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.62\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Two Alice choices & With a third fair answer, the common pair marginals allow both uniform even and uniform odd parity. One coupling parameter no longer specifies a common instruction law.\\[4pt]
Fixed joint failures & Let Alice always report a shared fair sign. Bob fails when the sign matches his setting. Failure rates agree, but failure identifies a different sign in each column.\\[4pt]
Separating vector & A pure Bell pair on the full matrix algebra attains $2\sqrt2$ with $p=1$.\\[4pt]
Nonzero visibility & At $v=0$ even a rank-one selection leaves the remote state unchanged.\\[4pt]
Pure restriction & The Bell vector has mixed marginals and correlated signs.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
An ordinary local realization with $\Delta<4g$ would contradict Theorem 1. For an earlier herald, any positive raw CHSH excess rules out time-ordered locality. Theorem 2 fails if any selected pure projector leaves all three remote Pauli means zero at positive visibility.

\sect{Verification}
Run \texttt{python3 verify.py}. In Lean, \texttt{Herald.compressModel}, \texttt{timing}, \texttt{response} and \texttt{excess} prove the cost formula. \texttt{CE03.output}, \texttt{selection} and \texttt{distance} check the reset. No external axioms enter. The script compares the exact construction to linear programs and checks the qubit identities symbolically. The commuting-algebra application is analytic. \texttt{Herald.rate} and \texttt{vanishing} prove its norm and limit estimates.
\begingroup\footnotesize\setlength{\parskip}{1pt}

\endgroup
\clearpage\endgroup

%% file: sections/CE03S.tex
% Adapted from papers/counterexamples/ce03_hofer_szabo_qft_screening/vacuum.tex
\newgeometry{margin=.76in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE03 SUPPLEMENT}
\fancyhead[R]{\small\sffamily Vacuum correlations}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.01}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE03S  A fixed radius-to-gap ratio for vacuum Bell tests}{qfCE03S}
{\LARGE\bfseries A fixed radius-to-gap ratio for vacuum Bell tests\par}
\medskip
{\color{ink}\large With a common origin for three wave packets, a shift in imaginary rapidity matches two pairs exactly before truncation. A transverse derivative makes the estimates uniform down to zero mass.\par}

\sect{The bound}
Consider the vacuum of one real free scalar field in $3+1$ Minkowski dimensions. Use $\hbar=c_{\rm light}=1$. For every mass $m\ge0$ and gap $d>0$, put
\[
 R=4\,500\,000\,d,\qquad \ell=\max(1,md),\qquad
 \lambda=\exp(-1812\pi^2\ell).
\]
Take two double cones of radius $R$ with simultaneous centers $2R+d$ apart. Each lab chooses one of two binary measurements. All trials count. Write $p$ for the probability of Bob's minus sign at setting zero and
$S=\langle A_0(B_0+B_1)+A_1(B_0-B_1)\rangle$.
The construction below gives
\[
 \boxed{\quad |S-2-4p|\le 10^{-20}\lambda,\qquad
 10^{-6}\lambda<S-2<5\cdot10^6\lambda.\quad}
\]
In particular $e^{-18000\ell}<S-2<e^{-17800\ell}$. These estimates concern the specified measurements. Even at zero mass the upper bound here is below $10^{-7700}$. We grant arbitrary precision and local control. Page 6 gives finite registers with independent preparations.

\sect{Why count the minus signs?}
Alice's oscillator has an excitation probability much larger than $p$. This lowers the correlation with Bob's first setting. His second setting detects the corresponding phase coherence. The leading terms cancel, leaving a gain that can be calibrated by one marginal. The estimate concerns probabilities, with no finite sample guarantee.

\sect{What changes with the geometry}
\href{https://github.com/Kuprel/oqm-n16/blob/208c1b9/N16.tex}{B.~Kuprel, Theorem 1 and Corollary 2} (2026), gives existence for positive mass and sufficiently large cones at each gap. We use his three modes, angular charges, contour shift and rare outcome. The archived \emph{Rare-Vacuum}, pp.~1--7, adds the two-level readout and finite meters used here, with radius $10^{14}(1+md)/m$ for $m>0$. Its translated packet needs a compensating phase. Placing the wedge edge halfway across the gap lets us omit the translation and bound the loss in both projections by the cutoff error alone.

\href{https://github.com/physical-superintelligence/oqp-batch-2026/blob/7049357c42a8fe85262da08fdc10d57b4d9e67a0/oqp12-vacuum-bell-correlations/paper/oqp12-vacuum-bell-correlations.pdf}{D.~Turturean, Theorem 1} (2026), concerns sufficiently large center separation divided by radius at positive mass. Our ratio is $2+1/(4\,500\,000)$. A universal cutoff for that theorem must exceed this ratio. Both are research manuscripts and use $\beta=\sup |S|/2$. CE03 instead conditions on a recorded success in fixed laboratories.
\newpage

\sect{Three packets around one origin}
Multiply all coordinates by $\ell/d$, so the dimensionless mass is $m_0=md/\ell\le1$, the gap is $\ell$ and the radius is $r=4\,500\,000\ell$. Write
\[
 T=-\sigma y\sinh u,\quad X=\sigma y\cosh u,\quad y>0,\quad z\in\mathbb R^2,
 \qquad L=300\ell,\quad P=\pi L .
\]
Use smooth test functions extended by zero outside their wedge,
\[
 F=y^{-1}\eta(y/P)\chi(u)g(u)e^{i\nu u}\zeta_F(z),
 \qquad g(u)=e^{-Lu^2/2}.
\]
Take $\chi$ between zero and one, equal to one through $|u|=7.74$ and zero from $7.75$. Convolve $1_{[1.38,3.72]}$ with six uniform probabilities of radius $1/80$ and a smooth probability density of radius $1/200$. The result $\eta$ is supported on $[1.30,3.80]$ and equals one on $[1.46,3.64]$.
\[
\begin{array}{c|rrc}
 F&\sigma&\nu/P&\zeta_F\\\hline
 A&-1&2.52&\zeta\\
 B&1&-3.52&\bar\zeta\\
 C&1&-1.52&\bar\zeta
\end{array}
\]

\sect{A transverse window uniform in mass}
Smooth $(1-|z|^2/315^2)_+$ by convolution with a smooth radial probability density of radius one. Normalize the result $w$ in $L^2$. Its gradient norm is below $.008$. Indeed polar integration gives the original ratio $q=\sqrt6/315$, and translations of length at most one cost at most the original gradient norm. Smoothing gives a ratio at most $q/(1-q)$.
Set $\kappa=\max(.15,\sqrt{1-m_0^2})$ and
\[
 \zeta=(\partial_1+i\partial_2)\left(w(z)
 \sum_{e\in\{\pm e_1,\pm e_2\}}e^{i\kappa e\cdot z}\right).
\]
The two transverse profiles acquire opposite factors $\pm i$ under a quarter turn.

\sect{Containment}
The centers are at $X=\sigma(r+\ell/2)$. The cone inequality follows if
\[
 (ye^{-|u|}-\ell/2)(2r-ye^{|u|}+\ell/2)>316^2
\]
with both factors positive. Using $e^{7.75}<2322$, the factors divided by $\ell$ exceed $.027$ and $4\,620\,000$ for $y\le2P$, and $.31$ and $680\,000$ otherwise. The transverse support has radius at most $316$. Thus all opposite-lab pairs remain spacelike under time shifts smaller than the gap.
\newpage

\sect{The one-particle estimates}
Use the unitary transverse Fourier transform with negative sign. For $\mu=(m_0^2+|k|^2)^{1/2}$,
\[
 \|\widehat\zeta_F/\mu\|_2\le4,\qquad
 \|\widehat\zeta_F/\mu\|_{L^2(E)}>.09,\quad E=\{|k-\kappa e_1|<.025\}.
\]
The derivative gives $|k|/\mu\le1$ almost everywhere. On $E$, $.975\le\mu\le1.037$ and $|k|\ge.125$. By Plancherel the central translate of $\widehat w$ has norm at least $\sqrt{1-(.008/.025)^2}>.94$ there. Each other translate costs at most $.008/.18$ by the distance to its center. The reverse triangle inequality gives the claim for either charge.

At longitudinal momentum $-\mu\sinh\theta$ the positive-energy restriction is, up to a common factor,
\[
 f_F=\widehat\zeta_F(k)\int \chi(u)g(u)e^{i\nu u}
 P H\big(P\sigma\mu\sinh(\theta-u)\big)\,du,\qquad
 H(q)=\int\eta(t)e^{iqt}dt .
\]
The phase is $i\sigma y\mu\sinh(\theta-u)-ik\cdot z$. The $y$ Jacobian cancels $1/y$, and $|dp_X|/p^0=d\theta$ on each longitudinal slice. At zero mass the exceptional slice $k=0$ has zero shell measure. Write $h_F=f_{\bar F}$. Use $L^2(d^2k\,d\theta)$ norms divided by $\|g\|_2$ for these estimates. With $I_j=\int |q|^j|H(q)|dq$, the box transforms give
\[
 |H|\le\min(3,2/|q|)\min(1,(80/|q|)^6),\quad
 I_0<25,\ I_2\le19200,\ I_3<1365334 .
\]
Split at $2/3$ and $80$. Setting $q=P\mu\sinh(\theta-u)$ gives a Jacobian at most $1/\mu$ after multiplying by $P$. The triangle inequality in $L^2$ bounds any carrier by $4I_0<100$, with or without cutoff.

\sect{A lower bound by a single projection}
For uncut $h_F$ project at each $k$ onto $g(\theta)e^{i\nu'\theta}$, $\nu'=-\nu$. After removing $\widehat{\overline{\zeta_F}}/\mu$, the coefficient, with $x=q/(P\mu)$ and $v=\operatorname{arsinh}x$, is
\[
 \int H(\sigma q)e^{-i\nu'v}e^{-Lv^2/4}(1+x^2)^{-1/2}\,dq .
\]
The Gaussian factor is its normalized autocorrelation. Replacing $v$ in the phase by $x$ and both real factors by one gives $2\pi\eta(\sigma\nu'/(P\mu))=2\pi$ on $E$. Since $|v-x|\le|x|^3/6$, the error is at most
\[
 \frac{(1/2+L/4) I_2}{(P\mu)^2}+
 \frac{4P I_3}{6(P\mu)^3}<3 .
\]
Indeed $|v|\le|x|$, $1-e^{-Lv^2/4}\le Lx^2/4$ and $1-(1+x^2)^{-1/2}\le x^2/2$. The right side is largest at $L=300$ and $\mu=.975$.
The uncut norm therefore exceeds $.09(2\pi-3)>.29$.
\newpage

\sect{Two near equalities from one shift}
Put $s=e^{-\pi^2 L/50}<2\cdot10^{-26}$, so $\lambda=s^{302}$. Cutting off costs at most $100e^{-7.74^2 L/2}<10^{-17}s^{151}$ by the same norm estimate with the Gaussian tail. For the uncut integral shift $u$ to $u-i\sigma\pi$. The argument of $H$ stays in the closed upper half-plane where $|H|\le3$, so Gaussian decay removes the vertical sides. The shift reverses $\sigma$, adds $\sigma P$ to the carrier, and gives a factor $e^{\sigma\pi\nu+\pi^2L/2}$. The new carriers divided by $P$ are $1.52,-2.52,-.52$. Thus
\[
 \|f_A-s^{101}h_C\|,\ \|f_B-s^{151}h_A\|\le10^{-16}\sqrt\lambda,
 \qquad \|f_C\|\le101s^{51}.
\]
Indeed the first two shifted integrals coincide with the uncut conjugate packets. We have $.25\le\|h_F\|\le100$ and $1/20\le C_F=\|h_F\|^2-\|f_F\|^2\le10^4$.

\sect{From packets to oscillators}
Use $a_F=\phi(F)/\sqrt{C_F}$ with the field extended complex linearly and $C_F$ restored to physical normalization. In the Fock representation the one-particle vectors $a_F\Omega$ and $a_F^\dagger\Omega$ are $f_F/\sqrt{C_F}$ and $h_F/\sqrt{C_F}$ respectively. The field commutator is scalar. Its vacuum expectation gives $[a_F,a_F^\dagger]=1$ and occupation $n_F=\|f_F\|^2/C_F$. Opposite laboratories commute. The quadrature Weyl groups give the regular one-mode representation with multiplicity. Bounded oscillator tests therefore lie in the local von Neumann algebra. Quarter turns kill $\langle a_F^2\rangle$ and $\langle a_A^\dagger a_j\rangle$ for $j=B,C$. Write $a,b,c$ for the three occupations. For $j=B,C$ locality gives
\[
 M_j=\langle a_A a_j\rangle
 =\frac{\langle h_A,f_j\rangle}{\sqrt{C_A C_j}}
 =\frac{\langle h_j,f_A\rangle}{\sqrt{C_A C_j}} .
\]
Since $.2s^{151}\le\|f_B\|\le101s^{151}$, the bounds above imply
\[
 a\le10^6s^{202},\quad 10^{-6}\lambda\le b\le10^6\lambda,\quad
 c\le10^6s^{102}.
\]
Set $u=b(1+a)-|M_B|^2$, $v=a(1+c)-|M_C|^2$. Then
\[
 0\le u,v\le10^{-25}\lambda,\qquad a(a+b+c+v)\le10^{-25}\lambda .
\]
For $u$, project $f_B$ on $h_A$. Its squared residual times $(1+a)/C_B$ is exactly $u$. For $v$ project $f_A$ on $h_C$ and multiply by $(1+c)/C_A$. Each multiplier is at most $40$. The last product follows by substitution, since even $ac/\lambda\le10^{12}s^2$.
\newpage

\sect{Readout and calibration}
Use $Z=2|0\rangle\langle0|-I$ and $X=|0\rangle\langle1|+|1\rangle\langle0|$ in each local oscillator. Alice reads $Z_A\cos\gamma\pm X_A\sin\gamma$, Bob $Z_B$ or $X_C$. These are contractions by anticommutation. Use effects $(I\pm H)/2$ for a self-adjoint contraction $H$. Above level one, $X$ assigns a fair sign. Bob uses only one of his two modes per trial. Rotate the phase of $C$ to make $M_C$ nonnegative. With $z=\langle Z_AZ_B\rangle$, $x=\langle X_AX_C\rangle$,
\[
 z=1-\frac2{1+a}-\frac2{1+b}+\frac4{1+a+u},
 \qquad x^2=\frac{4(a(1+c)-v)}{(1+c+v)^4}.
\]
Indeed put $D=(1+a)(1+n_j)-|M_j|^2$. Gaussian integration of the two-mode Weyl characteristic function (Kuprel, Eq.~(3) and Section 3) gives the coherent diagonal
\[
 D^{-1}\exp\!\left(\frac{-(1+n_j)|\alpha|^2-(1+a)|\beta|^2+
 2\Re(\bar M_j\alpha\beta)}D\right).
\]
In detail, the coherent projector contributes the Weyl weight $e^{-|\xi|^2/2+\alpha\bar\xi-\bar\alpha\xi}$ against $d^2\xi/\pi$. For each of the two integrations use
\[
 \int_{\mathbb C} e^{-q|\xi|^2+r\xi+t\bar\xi}\,d^2\xi/\pi=e^{rt/q}/q,\qquad q>0 .
\]
The successive quadratic coefficients are $1+a$ and $D/(1+a)$, both positive.
At zero this gives the joint vacuum weight. The singles are $1/(1+n_F)$. Multiply by $e^{|\alpha|^2+|\beta|^2}$ and sum the coefficients of $\alpha\beta$ and its conjugate to get $x$. The exchange coefficients vanish.

Choose $(\cos\gamma,\sin\gamma)$ parallel to $(z,x)$ with positive dot product. Then $S_0=2\sqrt{z^2+x^2}$ and $p_0=b/(1+b)$. For $t=a/(1+a)$, $w=1-2t+2p_0$,
\[
 0\le w-z=\frac{4u}{(1+a)(1+a+u)}\le4u,\qquad
 w^2-(1+2p_0)^2=-4t(1-t)-8tp_0 .
\]
Also $0\le4a-x^2\le16a(c+v)+4v$ by $1-D^{-4}\le4(D-1)$ at $D=1+c+v$. Since $|w+z|\le4$ and $0\le a-t(1-t)\le2a^2$, factoring the difference of squares gives
\[
 |S_0-2-4p_0|\le2\big(16u+8ab+8a^2+16a(c+v)+4v\big).
\]
Here the divisor $\sqrt{z^2+x^2}+1+2p_0$ is at least one.
This proves the stated interval even allowing errors $10^{-22}\lambda$ each in $S_0,p_0$, since $b/2\le p_0\le b$.
\newpage

\sect{Finite independent registers}
Here is the meter argument of \emph{Rare-Vacuum}, p.~7, at the precision needed here. Write $Q,P$ for the chosen local quadratures, $[Q,P]=i$. Use two local meters with positions $U,V$ and momenta $p_U,p_V$. Prepare independent centered pure Gaussians with momentum variance $\delta=10^{-25}\lambda$ and position variance $1/(4\delta)$. Couple by $W=\exp i(UQ+VP)$. The output pair $p_U+V/2,p_V-U/2$ has commutator $i$, with
\[
 W^\dagger(p_U+V/2)W=Q+p_U,\qquad
 W^\dagger(p_V-U/2)W=P+p_V .
\]
The second commutators cancel the meter positions. Thus each occupation increases by $\delta$, with $M_j$ unchanged. The noise is circular Gaussian. Each determinant $D$ increases by at most $3\delta$ and remains at least one. The single vacuum weights change by at most $\delta$. Hence $z,x$ change by at most $16\delta,12\delta$ respectively, using $|M_C|<1$. Keep the original angle. This costs at most $56\delta$ in score.

Prepare the meter wavefunction restricted to $[-B,B]^2$ and normalized, with $B=\delta^{-3/2}$. The omitted probability is at most $\delta^2/2$ by the second moment, so the vector error is at most $\delta$. Partition into squares of side at most $\delta/(10B)$ and use the displacement at each center $w_0$ throughout its cell. At position $w$ the Weyl phase and the root mean square of the difference generator on the vacuum bound the vector error by
\[
 \big(|w_0|/2+\sqrt{n_F+1/2}\big)|w-w_0|<\delta .
\]
Use the normalized wavefunction pieces as an orthonormal basis of the finite register. Its amplitudes are the square roots of the cell probabilities. Compress the binary effects to this space. The state after the controlled displacements lies in it, and compression preserves positivity and normalization. Opposite-lab displacements commute, so the two vector errors add to at most $4\delta$. Four correlations cost at most $32\delta$ more. For Bob alone the total probability error is at most $5\delta$.

\sect{Scope and tests}
Each register label controls one local Weyl displacement. Averaging the induced readout over the initial register gives a local field contraction. We assume access to these controls with no energy or speed bound. A score or minus probability outside page 1's joint bounds for this protocol would contradict the calculation. Run \texttt{python3 vacuum.py} for the interval and symbolic checks. Lean verifies the projection loss and the passage from moments to score in \texttt{VacuumScore.loss} and \texttt{VacuumScore.readout}. The field, Fourier and meter arguments are analytic.
\clearpage\endgroup

%% file: sections/CE04.tex
% Adapted from papers/counterexamples/ce04_darwinism_flat_plateau/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE04}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.04}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE04  A sharp limit on negative history weights}{qfCE04}
{\LARGE\bfseries A sharp limit on negative history weights\par}
\medskip
{\color{ink}\large How much negative weight can one detector reveal in a binary pointer's history? If an untouched archive predicts the pointer with error $e\le1/4$, the answer is $(\sqrt e-e)/2$. For larger errors it stays at $1/8$. A stationary two-qubit pulse attains this limit even with many copies of the same record.\par}
\medskip
\sect{Which variable was copied?}
Distinguishability of branch components depends on the accessible measurements \cite{CE04-p0}. Take a pointer $S$, a neighbor $T$ and an archive of $m$ bits. Choose $0<e<1/2$, $s=\sqrt e$, $c=\sqrt{1-e}$. Prepare
\[
 \ket\Psi=2^{-1/2}\sum_{f=0}^1
 (c\ket{f,0}+s\ket{1-f,1})_{ST}\ket f^{\otimes m}.
\]
Copy a fair coherent bit into the archive, prepare $T$ in $(c,s)$ and flip $S$ controlled by $T$. Every archive bit now records the parity $F=S\oplus T$.

\begin{theorem}
Every nonempty proper archive fragment has mutual information $1-h_2(e)$ bits with $S$, where $h_2$ is binary entropy. With the archive untouched, a stationary evolution gives history overlap $(e-\sqrt e)/2<0$.
\end{theorem}
Tracing out one copy removes coherence between the two $f$ values. Tracing out $T$ then leaves a binary symmetric channel from the fair bit $f$ to $S$. All remaining copies carry just $f$, proving the plateau claim. Its height approaches one as $e$ decreases. This limit also reduces the witness.
\sect{A pulse and a detector}
In coordinates $(F,T)$ the logical state on $T$ is $\phi=(c,s)^T$. The reflection about $\phi$ acts on the original wires as
\[
 U=(1-2e)Z_T+2sc X_S X_T,\qquad H=\pi(I-U)/(2\tau).
\]
Indeed $U^2=I$, $H\ket\Psi=0$ and evolution for time $\tau$ gives $U$. The event $P$ that $S$ disagrees with the archive is $T=1$. Put $w=(\phi-\ket1)/\sqrt{2(1-s)}$ and choose the final effect $G=U(I_F\otimes ww^\dagger)U^\dagger$ in logical coordinates.

The real overlap $q=\Re\langle\Psi|U^\dagger GU P|\Psi\rangle$ reduces to $s\langle\phi|w\rangle\langle w|1\rangle=(s^2-s)/2$. A common orthogonal refinement of both events would give a sum of squared norms over shared descendants. Thus that refinement is impossible.

The parity record remains exact. Even at very small $e$, redundant information alone cannot justify this refinement for $S$. We next test $S$ itself and optimize the whole table using a single measurement.
\newpage
\sect{One detector for both rows}
Let $P_0,P_1$ be the two projectors of a binary pointer on an accessible system. Take any state and include a purification in its complement. A measurement on an untouched archive in that complement guesses the pointer with error $0\le e\le1/2$. Take any finite POVM $(M_j)$ on the accessible system, absorbing all subsequent local dynamics into the effects. Define the real two-time table and its negative mass by
\[
 q_{ij}=\Re\langle\Psi|M_jP_i|\Psi\rangle,\qquad N=\sum_{ij}(-q_{ij})_+ .
\]
These are Margenau--Hill weights. They specify no intervention at the earlier time. Sequentially measuring the pointer would change the table.

\begin{theorem}
The sharp bound for this class is
\[
 N\le\begin{cases}(\sqrt e-e)/2,&0\le e\le1/4,\\
                 1/8,&1/4\le e\le1/2 .
     \end{cases}
\]
Equality is possible with $e$ the minimum error from the whole archive.
\end{theorem}

\textbf{Proof.} Refine each column by the archive guess $g$. Merging cells cannot increase negative mass. In a refined column write $B=M_j\otimes Q_g$, using the two guess effects $Q_g$, and let $Z=(-1)^g(P_0-P_1)$. Set
\[
 p=\langle B\rangle,\quad d=\langle ZBZ\rangle,\quad c=\Re\langle BZ\rangle .
\]
In order of agreement and disagreement the two entries are $(p\pm c)/2$. Cauchy--Schwarz gives $c^2\le pd$. Summing over $j,g$ yields
\[
 \sum p=\sum d=1,\qquad \sum c=1-2e,\qquad N\le\tfrac12\sum(|c|-p)_+ .
\]

For $0<t\le1/2$ put $a=1-2t$. In each column
\[
 8t(|c|-p)_+\le d-2ac+a^2p .
\]
The right side is nonnegative. Replacing $c$ there by $|c|$ can only decrease it. Subtracting $8t(|c|-p)$ then gives the same nonnegative quadratic with coefficient $1+2t$ in place of $a$. No division by a column mass is needed.
\newpage
\sect{Sharpness with the same archive}
Summing gives $16tN\le4t^2+4e(1-2t)$. Choose $t=\min(\sqrt e,1/2)$ and take $t\downarrow0$ when $e=0$.

On page 1, conditional on either pointer value the whole archive is diagonal in its two word states, with weights $1-e,e$ in the appropriate order. Thus the best error is exactly $e$. Record the accessible parity $f$ along with the output of a logical measurement. This distinguishes the two archive sectors without any access to the archive.

In either sector, $\phi=(\sqrt{1-e},\sqrt e)^T$ and $\phi'=(\sqrt{1-e},-\sqrt e)^T$ have inner product $1-2e$. We prescribe the following output weights $p_j$ and ratios $r_j$.
\[
\begin{array}{c|c|c}
 & (p_j)_j & (r_j)_j\\ \hline
 e\le1/4,\ s=\sqrt e
  & ((1-s)/2,(1+s)/2)& (1+2s,1-2s)\\[3pt]
 e\ge1/4,\ b=(1-2e)/4
  & (1/8+b,1/8-b,3/4)& (2,-2,0)
\end{array}
\]
In each row $\sum p_j=\sum p_jr_j^2=1$ and $\sum p_jr_j=1-2e$. Consequently the vectors $u_j=\sqrt{p_j}$ and $v_j=r_j\sqrt{p_j}$ have the same Gram matrix as $\phi,\phi'$. For $e>0$ the columns
\[
 (u+v)/(2\sqrt{1-e}),\qquad (u-v)/(2\sqrt e)
\]
are orthonormal. The resulting isometry sends $\phi,\phi'$ to $u,v$. Compose it with the inverse pulse and measure the output coordinate. For $e=0$ both inputs coincide and any detector suffices.

The two conditional weights are $p_j(1\pm r_j)/2$ for $S=f,1-f$. The detector reports $f$, so no cancellation occurs between sectors. Substitution gives exactly the claimed mass. For $e\le1/4$ the two outputs already suffice within each sector. The page 1 detector with the parity readout realizes these same weights.

At $e=1/2$ each of the two rare outputs carries a different negative row. Optimizing a separate test for each row would instead give a sum $(\sqrt{1/2}+\sqrt{1/2}-1)/2$ by the two eigenvalue calculations below.
\newpage
\sect{What the bound adds}
Chakrabarty \cite[Prop.\ 3]{CE04-sc} gives $\log(5/4)$ as the largest logarithm of the absolute sum for two dichotomic projective qubit measurements. This is $N=1/8$. Hance \cite[Eq.\ (30)]{CE04-jh} bounds the negative part of one rank-one path by $(\sqrt p-p)/2$ at path probability $p$. Both constants therefore have precedents. Here the first projector can have arbitrary rank, the final detector arbitrarily many outputs, and $e$ measures information in another system.

For comparison a path projector $P$ of weight $p$ gives the Hermitian part of $P|\Psi\rangle\langle\Psi|$ with possible nonzero eigenvalues $(p\pm\sqrt p)/2$. This follows by using the normalized $P$ and $I-P$ components as basis. Taking just the negative eigenspace optimizes a single row. In the logical example these choices can be made separately in each parity sector. A single common detector imposes the stronger constraint on page 2.

\sect{Three positive probabilities}
Let $p_c,p_0,p_1$ be the yes probabilities on the coherent state and on its normalized $T=0,1$ components. Expanding the cross term gives
\[
 2q=p_c-(1-e)p_0+e p_1.
\]
At $e=.01$ these are $.45,.55,.45$. For the table of $S$ itself, use the normalized $S=i$ components in separate trials, with actual prior weights $\pi_i$. For each final output $j$ the same expansion gives
\[
 2q_{ij}=p_c(j)+\pi_i p_i(j)-\pi_{1-i}p_{1-i}(j).
\]
It holds for any common linear channel. The archive can be ignored in all three ensembles. Simply dephasing the parity sector also gives the same accessible data. This protocol alone cannot verify coherence across the two sectors.

\sect{Test conditions}
Measure the three yes rates on independently randomized preparations with the same subsequent dynamics. At $10^4$ shots per preparation and $e=.01$ a one-sided Hoeffding radius at tail probability $.001$ is
\[
 \|(1,-.99,.01)/2\|_2\sqrt{\log(1000)/20000}<.0131 .
\]
A negative upper endpoint after accounting for calibration bias rejects additive descendants under the stated hypotheses. The test concerns one prespecified overlap. Choosing negative cells after looking at many estimates requires a simultaneous error bound.
\newpage
\sect{A simulated pulse lasting 0.10 microseconds}
Use microseconds as time units and $\hbar=1$. For comparison with the archived \emph{Local-Branching} model let $\alpha=2\arcsin\sqrt e+.003$ and take
\[
 H'=\frac{1.005\pi}{2\tau}(I-\cos\alpha\,Z_T-\sin\alpha\,X_S X_T)
       +.02\pi(Z_T-Z_S).
\]
On each qubit the Lindblad jumps are $|0\rangle\langle1|/\sqrt{50}$ and $Z/\sqrt{80}$. Add $.003$ uniform depolarization before detection and flip each readout bit independently with probability $.01$.

At $e=.01$ the three yes rates for the mismatch test are approximately $.454851$, $.551879$ and $.447936$, giving $q=-.043515$ to six places. For the original pointer with joint parity and yes readout the two negative entries are $-.018245$ and $-.018687$. The two-qubit trace distance from the initial state peaks near $.003952$ on the 40-step grid. This is a simulated local drift. Exact global stationarity follows only for the ideal generator. An endpoint implementation by separate gates can move the state between gates.
\sect{Independent records and residual phase}
For a fair pointer with accessible off-diagonal block $B$, the contrast of opposite phases is $D_1=2\|B\|_1$. Purification and the trace norm variational formula identify this with the root fidelity of the full complementary conditional states. Discarding part of the complement can only increase fidelity. For conditionally independent fragments the fidelities multiply. A readout with mean error $e_j$ bounds each by $2\sqrt{e_j(1-e_j)}$ by Cauchy--Schwarz on the two classical outcomes. Thus ten independent 99\% records give $D_1\lesssim9.74\times10^{-8}$. With pure conditional fragment states of product overlap $v=(.0396)^5$, 95\% discrimination requires $n\ge\log(.19)/\log(1-v^2)\simeq1.75\times10^{14}$ preparations for equal priors. Indeed, the environmental Helstrom sign applied to the phase-flipped purification restores overlap $\sqrt{1-v^2}$ without affecting the accessible state. On $n$ copies the accessible trace distance is thus at most $\sqrt{1-(1-v^2)^n}$ and must reach $.9$. For general product repeats only $D_n\le nD_1$ is used.

The Quantum Darwinism plateau here comes from copies of a single noisy bit. The errors are correlated even at fixed pointer value. The product bound above applies to conditionally independent fragments, including the i.i.d. case. Under unrestricted coherent control the three-copy test in the companion decoherence manuscript (04) excludes exact two-time autonomy for any $B\ne0$. Repeating a distinguishing experiment amplifies any nonzero bias, so a fixed local tolerance need not hold on all powers. These statements leave practical decoherence intact and imply neither a single world nor deterministic outcome selection.

\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Common error & Independent conditionally noisy fragments can improve by majority vote.\tabularnewline[5pt]
Positive error & At zero error the information is exactly one bit and this overlap vanishes.\tabularnewline[5pt]
Same channel & \raggedright Different pulses in the three ensembles invalidate subtraction.\tabularnewline[5pt]
Objective collapse & The microscopic two-qubit CNOT in the preparation does not establish reversal of a macroscopic pointer or observer. Assuming that reversal would prejudge a test of GRW or CSL. In the Lindblad pulse model above, complete initial dephasing ($\eta=0$) shifts the rotated $q$ from $-.043515$ to $+.004479$.\\
\bottomrule
\end{tabular}
\sect{Verification}
Run \texttt{python3 verify.py}. It compares the matrix exponential, fourth-order propagation and a 48-digit generator series, and tests 102 exact readouts. Lean checks the fragment trace and pulse in \texttt{CE04.traceCondition}, \texttt{plateau}, \texttt{stationary} and \texttt{history}. The scalar column proof and isometry use \texttt{HistoryMass.bound}, \texttt{optimum}, \texttt{rising}, \texttt{plateau} and \texttt{liftGram}. No external axioms enter. \texttt{ShotCost.confidence} and \texttt{ShotNumbers.overlap} check the ideal sampling bound. Noise is simulated.
\clearpage\endgroup

%% file: sections/CE05.tex
% Adapted from papers/counterexamples/ce05_superselection_noncomposability/main.tex
\newgeometry{margin=.88in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\VolumeTwelve
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE05}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.12}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE05  Two maximal planar tests leave a parity record}{qfCE05}
{\LARGE\bfseries Two maximal planar tests\\leave a parity record\par}
\medskip
{\color{ink}\large Two overlapping great circles reproduce the correlations of a maximally entangled qubit pair. The records of a crossed pair of axes nevertheless multiply to a permanent sign written before the settings.\par}
\medskip
\sect{A physical register}
Jones et al.\ \cite[Eqs.~(6.3)--(6.4)]{CE05-p0} obtain two parity sectors with one accessible ebit after exchanging Bob's two sign labels. Here a parity symmetry permits a shared classical record even when two planar tests reach their quantum maxima. Share two independent pairs $(\ket{00}+\ket{11})/\sqrt2$. In each laboratory use the coordinates $i,p=i\oplus j$. Alice writes $p$ into a neutral blank memory by flipping it on the odd sector. This commutes with parity. The change of coordinates is passive. In these coordinates the state factors into a Bell pair on the first labels and
\[
 (\ket{000}+\ket{111})/\sqrt2
\]
on the two parity labels and memory. Call the memory sign $R=(-1)^p$.

In the original labels set $P=Z_1 Z_2$, $L_z=Z_1$, $L_x=Z_2$, $L_y=X_1 X_2$. Alice uses $A(u)=\sum_j u_j L_j$ and Bob uses $A(v)^T$.
\begin{theorem}
For unit directions with $u_xu_z=v_xv_z=0$, the outcomes are fair with correlation $u\cdot v$. Both coordinate planes admit CHSH score $2\sqrt2$. Measuring $z$ at Alice and $x$ at Bob gives product $R$ with certainty.
\end{theorem}
All three operators preserve $P$. The memory may be copied further without disturbing the logical pair.
\newpage
\sect{The sector calculation}
The two diagonal signs commute and multiply to $P$. Each anticommutes with $L_y$. Hence
\[
 A(u)^2=I+2u_xu_z P .
\]
In parity sector $r$ the observable is $(u_z+ru_x)Z+u_y X$. It has zero trace and is a binary sign on the declared menu. The two laboratories have the same parity. The Bell identity for their logical pair gives conditional mean product
\[
 (u_z+ru_x)(v_z+rv_x)+u_yv_y .
\]
For signs $s,t$, take the trace of the product of the two sign projectors and divide by two. This gives $(1+st C_r)/4$ with $C_r$ the expression above. Averaging the two equally weighted sectors gives $(1+st\,u\cdot v)/4$. In either plane choose orthogonal axes $a,b$ at Alice and $(a\pm b)/\sqrt2$ at Bob. The signed sum is $2\sqrt2$. At $u=z,v=x$ the conditional correlation is $r$. Since the product is a sign, the conditional equality is deterministic. A common three-axis Pauli representation would require anticommutation of $L_x,L_z$ on the supported space.

\sect{What happens on two copies}
A separate composition test illustrates the distinction between conserving each charge and conserving the total. Suppose each party's single-qubit effects commute with $Z$. One Bell pair then has the observed statistics of a shared classical bit. On two copies allow effects commuting with $Z_1Z_2$. Both $Z_1$ and $X_1X_2$ commute with this product and anticommute with each other. Their normalized sum and difference are valid signs. On the two Bell pairs the same trace identity gives $2\sqrt2$. A rule requiring commutation with each $Z_i$ separately would exclude the second sign. No violation of a fixed measurement restriction is involved.
\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Two circles & A direction with both $x$ and $z$ components gives a nonscalar square.\tabularnewline[5pt]
Unconditioned data & \raggedright Reading parity separates sectors with opposite crossed correlations.\tabularnewline[5pt]
Single-copy rule & Preserving total parity allows coherent rotations inside a two-copy sector.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
Compare the two orders of the local $x$ and $z$ gates in an interferometer. Their commutator product is $+I$ here and $-I$ for Pauli axes. Alternatively condition the crossed-axis product on the stored parity. A mismatch is forbidden in the ideal circuit.
\sect{Verification}
Run \texttt{python3 verify.py} in this directory. Lean works in the two real logical blocks. The sign projectors are checked by \texttt{CE05.projector}, their Bell probabilities by \texttt{CE05.distribution} and \texttt{CE05.fair}. The two tests and the zero probability of a wrong record are \texttt{CE05.chsh} and \texttt{CE05.record}. Python constructs the five-qubit circuit and checks the block probabilities symbolically. No external axioms are used.
\clearpage\endgroup

%% file: sections/CE06.tex
% Adapted from papers/counterexamples/ce06_stabilizer_pure_extensions_gap/main.tex
\newgeometry{margin=.74in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE06}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE06  Exact distances to stabilizer circuits for selective resets}{qfCE06}
{\LARGE\bfseries Exact distances to stabilizer circuits\\for selective resets\par}
\medskip
{\color{ink}\large Heimendahl, Heinrich and Gross exhibited a two-qubit channel that no stabilizer circuit can implement. We find the nearest circuits in two metrics. Requiring exact outputs on the computational basis increases both minima. Under this requirement we find the distances for a family of channels on two or more qudits of prime dimension.\par}

\sect{Two qubits, unrestricted approximation}
Let $P_i=\ket i\langle i|$ for the labels $0,1,2,3$ in binary order, $P_+=\ket{++}\langle{++}|$ and $Q_k=I-P_0-P_k$. Heimendahl, Heinrich and Gross \cite{CE06-p0}, Eq.~(13) and Theorem~1, showed that
\[
 \Lambda(\rho)=\rho_{00}P_++\tfrac12\sum_{k=1}^3 Q_k\rho Q_k
\]
preserves stabilizer mixtures with arbitrary spectators (CSP), yet cannot be realized by a stabilizer circuit. It halves the coherences between nonzero labels.

Our class $\mathcal S$ allows finite circuits of Clifford gates, pure stabilizer ancillas, Pauli measurements, classical randomness, feedforward and discards, without postselection. Write $D_J$ for the trace distance of normalized Choi states $J(T)=(I\otimes T)(\ket\Phi\langle\Phi|)$, with $\Phi=\tfrac12\sum_i\ket{ii}$, and $D_\diamond$ for half the diamond norm of the difference.
\begin{theorem}
The attained minima over $T\in\mathcal S$ are
\[
 \min_T D_J(\Lambda,T)=\frac{\sqrt3}{32},\qquad
 \min_T D_\diamond(\Lambda,T)=\frac{\sqrt3}{8+9\sqrt3}.
\]
\end{theorem}
The latter distance optimizes the difference in acceptance probability over inputs with a reference and binary output tests. Indeed, for any trace-norm-one input operator $X$ use the Hermitian block matrix with off-diagonals $X/2,X^\dagger/2$ and zero diagonal. This preserves both trace norms. Spectral decomposition reduces the optimization to pure states. Projecting onto the positive part of a traceless Hermitian output gives half its trace norm.

The two constructions below use different mixing probabilities. The Choi test samples the reset input with weight $1/4$. An unrestricted experimenter can choose that weight, forcing the approximating circuit to balance the error at zero against the loss of coherence elsewhere.

\newpage
\sect{Two circuits and a separating inequality}
Use the first of the following two circuits with probability $t$.
\begin{enumerate}
\item Toss a fair coin and apply $I$ or $I-2P_0$, a controlled-$Z$ conjugated by $X\otimes X$. This erases the coherences joining zero to a nonzero label.
\item Choose $k=1,2,3$ uniformly. Measure the diagonal Pauli distinguishing $\{0,k\}$ from its complement. Keep the complement untouched. On the other branch measure in the computational basis, reset $0$ to $++$ and retain $k$.
\end{enumerate}
For $0\le t\le1/4$, subtracting this mixture from $\Lambda$ sends $P_0$ to $t(P_+-P_0)$ and multiplies nonzero-label off-diagonals by $r=(1-4t)/6$. The difference vanishes on all other matrix units.

Take an input with weight $w$ on zero, possibly entangled with a reference. The zero block contributes $wt\sqrt3/2$ to trace distance since $|\langle 00|++\rangle|=1/2$. On the remaining block the difference is $r(\mathrm{id}-\mathcal D)$, where dephasing $\mathcal D$ averages the three powers of $\operatorname{diag}(1,\omega,\omega^2)$ for a primitive cube root $\omega$. Canceling the identity term and using the triangle inequality gives
\[
 D_{\rm out}\le wt\sqrt3/2+(1-w)(1-4t)/9 .
\]
Choose $w=t=1/4$ for the Choi bound. Choose $t=2/(8+9\sqrt3)$ to equalize the two coefficients for arbitrary inputs.

\sect{Lower certificate}
For any channel $T$ set
\[
 \begin{aligned}
 q&=\tr[(P_+-P_0)T(P_0)],\quad a_i=\tr[P_iT(P_i)],\\
 B&=\sum_{i,j=1}^3\langle i|T(\ket i\langle j|)|j\rangle,\qquad
 L=\tfrac23 q+\tfrac14 B .
 \end{aligned}
\]
For Kraus matrices $K_\ell$ set $v_i=(\langle i|K_\ell|i\rangle)_\ell$. Then $a_i=\|v_i\|^2$ and $B=\|\sum_{i=1}^3v_i\|^2\le3\sum_{i=1}^3a_i$. We prove $L\le7/4$ on $\mathcal S$. For the two circuits and the target one gets
\[
\begin{array}{lrrr}
\toprule
 &q&B&L\\ \midrule
\text{random phase at zero}&-3/4&9&7/4\\
\text{random parity test}&3/4&5&7/4\\
\Lambda&3/4&6&2\\\bottomrule
\end{array}
\]
Thus both circuits saturate the inequality. The two terms in $L$ measure the reset and the retained coherence on separate inputs.
\newpage
\sect{Why the inequality holds for adaptive circuits}
On input zero let $p_i=\tr[P_iT(P_0)]$. Stabilizer outputs satisfy
\[
 q\le3/4,\qquad \tfrac23 q+\tfrac34 p_i\le1 .
\]
It suffices to check pure stabilizer branches before discard. A Pauli is fixed or fair, according as it commutes with all stabilizers or anticommutes with one. A random measurement replaces an anticommuting generator by the signed measured Pauli after making the others commute. If an output $X$ bit is fair, the probability of $++$ is at most $1/2$. If both are fixed this probability is zero or the output is $++$, with $p_0=1/4$. This proves the first inequality. If a $Z$ bit is fair, $p_i\le1/2$. Otherwise the output is a basis state and $q\le1/4$. Both cases give the second inequality.

Resolve randomness by convexity, allocate ancillas at the start and postpone discards. Pull the first measured Pauli $M$ through the preceding Clifford, as in Lemma~5 and the proof of Theorem~2 of \cite{CE06-p0}. If $M$ anticommutes with an ancilla stabilizer $S$, then on the prepared subspace
\[
 (I\pm M)/2=2^{-1/2}U_\pm,\qquad U_\pm=(I\pm MS)/\sqrt2 .
\]
Since $(MS)^2=-I$, conjugation fixes Paulis commuting with $MS$ and multiplies the others by $MS$ up to sign. Each branch therefore starts with a Clifford and has one fewer measurement.

Otherwise the ancilla factor acts by a sign on its one-dimensional stabilizer space. Delete deterministic measurements. A nontrivial input Pauli $P$ leaves the channel invariant under input conjugation since both branch projectors absorb $P$ up to sign. A diagonal $P$ splits the three nonzero labels two against one, killing coherences between the parts. Hence $B\le2^2+1=5$ and $L\le7/4$.

A flipping $P$ exchanges $0,k$ and the two remaining labels $i,j$ up to phases. Paired labels produce identical outputs, so $a_k=p_k$ and $a_i+a_j\le1$. Thus $L\le\tfrac23 q+\tfrac34(1+p_k)\le7/4$.
\sect{The Clifford case}
For a Clifford followed by discard, either computational output bit, pulled back, is fair on all four inputs or fixed on all four. In the fixed case its sign is a constant times a binary character of the label, by commuting through the input bit flips. One fair bit gives $a_i\le1/2$ and $B\le9/2$.

Otherwise the computational output is deterministic. If zero gives zero, $q=-3/4$ and $B\le9$. If zero gives another label, one bit disagrees at zero. Its sign relative to the correct output has product $+1$ on the four inputs, so it disagrees at another label too. Then $B\le6$ and $q=1/4$. This proves $L\le7/4$ in the base case and finishes the induction.

\newpage
\sect{Two probes suffice}
On input zero test $E_0=I/2+(P_+-P_0)/\sqrt3$, with spectrum $\{0,1/2,1\}$. For the other probe prepare $\phi=\sum_{i=1}^3\ket{ii}/\sqrt3$ and project the reference and output back onto $\phi$. The two acceptance probabilities are $1/2+q/\sqrt3$ and $B/9$. Their signed gaps $d_0,d_3$ from the target satisfy
\[
 (2\sqrt3/3)d_0+(9/4)d_3=2-L\ge1/4 .
\]
Choosing the zero probe with probability $\alpha=8\sqrt3/(27+8\sqrt3)$ gives gap at least $g=\sqrt3/(8+9\sqrt3)$ against every circuit. On the Choi state read whether the reference is zero. If so use $E_0$. Otherwise use the second projection and accept a success with probability $3\sqrt3/8$. The gap is
\[
 d_0/4+(3/4)(3\sqrt3/8)d_3=\sqrt3(2-L)/8\ge\sqrt3/32 .
\]
This proves both lower bounds in Theorem~1.

\sect{Exact basis outputs in higher dimensions}
Take $n\ge2$ qudits of prime dimension $p$ and $m=p^n$. Label the basis by $V=\mathbb F_p^n$. Call a channel almost diagonal (AD) if it resets $0$ to the uniform superposition and fixes every other basis state, as in \cite{CE06-p0}, Eq.~(33). Define $T_v$ by these rules and
\[
 T_v(\ket x\langle y|)=
 \begin{cases}
 v\ket x\langle y|&x,y\text{ linearly independent},\\
 0&\text{otherwise}
 \end{cases}\qquad (x\ne y).
\]
Here $v$ is real. In \cite{CE06-p0}, Lemma~12, $T_{1/p}$ uses the independent-pair convention of the proof. Distinct multiples have zero coherence.

\sect{Two approximation problems under the AD constraint}
\begin{theorem}
With $\mathcal S$ now acting on $n$ qudits, the admissible values of $v$ are
\[
\begin{array}{rl}
\text{quantum channels} &[-1/(m-p),\,1/(p-1)],\\
\text{CSP} &[-1/(m-p),\,1/p],\\
\mathcal S &[-1/(m-1),\,1/(p+1)] .
\end{array}
\]
For any physical $v$, let $r$ be its nearest point in the CSP or circuit interval. Among \emph{all} AD channels in that class, $T_r$ attains both minima
\[
 D_J=|v-r|\frac{m-p}{m},\qquad D_\diamond=|v-r|\frac{m-p}{m-1}.
\]
\end{theorem}
Use $\Phi=m^{-1/2}\sum_x\ket{xx}$ for the Choi normalization. On nonzero labels $T_v$ multiplies matrix entries individually. Group the $m-1$ labels into $R=(m-1)/(p-1)$ lines through zero. The multiplier matrix has eigenvalues $1+(m-p)v$ on constants, $1-(p-1)v$ on line constants of total sum zero and $1$ on vectors summing to zero within each line. It is the corresponding block of $mJ(T_v)$ in paired coordinates $\ket{xx}$, proving the physical interval.

Extend $B$ to all nonzero labels. Then $B(T_v)=(m-1)(1+(m-p)v)$. Both classes are convex and allow conjugation by invertible linear relabelings, which are Clifford. As proved on the next page, an AD channel in either class has the form of \cite{CE06-p0}, Eq.~(35). Coherences involving zero vanish. Its remaining Choi vectors are supported on paired labels $\ket{xx}$ for $x$ in an affine cell missing zero. Such a cell cannot contain distinct multiples, whose affine span contains zero. Averaging over relabelings therefore gives a $T_r$ with the same $B$. Indeed independent pairs form one orbit, closed under reversal, so the common multiplier is real.

\sect{Why an interval suffices}
Thus the score range alone determines the multiplier interval. The uniform entangled probe on nonzero labels accepts with probability $B/(m-1)^2$ on projection back. The nearest possible probability thus differs from the target by at least $|v-r|(m-p)/(m-1)$. For the Choi state first select this block with probability $(m-1)/m$.

On this block $T_v-T_r=(v-r)(\mathrm{id}-\mathcal D)$ where $\mathcal D$ dephases between lines. Average the $R$ powers of a diagonal unitary assigning distinct $R$th roots of unity to the lines. The identity term cancels a fraction $1/R$ as on page two. For input weight $w$ on the block the output trace distance is bounded by
\[
 w|v-r|(1-1/R)= w|v-r|(m-p)/(m-1).
\]
Use $w=(m-1)/m$ on the Choi input and $w\le1$ in general.

For comparison, the overlap in \cite{CE06-p0}, Eq.~(55), is $B/[m(m-1)]$. At the circuit endpoint it equals $(m+1)/[m(p+1)]$. As noted in the \href{https://www.trureturing.org/research/heimendahl-heinrich-gross-2022-affine-partition-flag/}{dossier} for \cite{CE06-flag}, the sum in Eq.~(57) of \cite{CE06-p0} requires the numerator $p^{2n}-1$ in place of $p^{2n-2}$. The limit in Eq.~(58) becomes $1/(p+1)$.
\sect{Which scores can the two classes attain?}
A channel is CSP if and only if its normalized Choi state is a stabilizer mixture. Necessity uses a maximally entangled input. Conversely a Bell projection implements the channel on success with probability $m^{-2}$ even with spectators. A Bell projection is a joint Pauli outcome and preserves stabilizer mixtures upon conditioning. A pure stabilizer has constant modulus on an affine support. Its diagonal Pauli constraints define the support, and translations in its stabilizer act transitively there, since $k$ independent diagonal constraints leave $n-k$ independent translations on $n$ qudits.

In an AD Choi mixture, a term meeting reference label zero must fill that fiber by purity of the reset. Its affine support cannot then touch another fiber, where only $\ket{xx}$ is allowed. Translating the entire zero fiber there would contradict this restriction. Every remaining term occupies at most $m/p$ paired labels. Cauchy--Schwarz and total mass $m-1$ in $mJ$ give $0\le B\le(m-1)m/p$. Both endpoints occur. Average a normalized vector on $\ket{xx}$ for $x$ in one affine hyperplane missing zero over all linear relabelings. Give it weight $(m-1)/m$ in $J$ and add the reset with weight $1/m$. The resulting reference marginal is uniform. Constant phases give the upper endpoint and a nontrivial character on the hyperplane gives zero. Both vectors are stabilizers, obtained by Fourier preparation, linear gates and Pauli shifts.

\sect{Why circuits give partitions}
Here is a direct proof of the reduction in \cite{CE06-p0}, Lemma~10, for the AD constraint. Resolve classical randomness. Refine discards by measuring the discarded qudits in the computational basis. Each possible input label must still produce its prescribed pure output on every branch of positive probability.

On each branch keep an affine set $A$ of surviving labels with a common Clifford encoding. Initially $A=V$. Their span with the fixed ancillas is a stabilizer code, cut out by the ancilla checks and the diagonal equations for $A$. Pull a Pauli measurement $M$ back through that encoding. If it fails to commute with a Pauli fixing the code, choose a power $S$ of the latter so $SM=\omega MS$ for $\omega=e^{2\pi i/p}$. Rephase $M$ to have order $p$. In coordinates $\ket j\otimes v\mapsto M^jv$ with $Sv=v$, $S$ and $M$ act as $Z$ and $X$. Measuring $M$ on the prepared subspace thus gives a uniform random outcome and a new Clifford encoding. Indeed the normalized projection maps $\ket0$ to a Fourier vector. A Fourier gate with a phase shift is Clifford here since every Pauli factors into powers of $S,M$ times an operator commuting with both.

Otherwise $M$ preserves the code. A nonzero shift would identify two inputs after projection, since each outcome projector absorbs $M$ up to phase. This contradicts their distinct outputs. A diagonal Pauli cuts $A$ into affine level sets of a linear functional. Iterate, sampling the uniform choices in advance. Different cells decohere. On a terminal cell a Clifford takes basis inputs to Pauli translates of one another. Hence zero is isolated, since a Pauli cannot take the reset to a basis state. On each remaining cell the fixed discarded labels leave phases $f$ on the correct outputs. Conjugating translations by the encoder shows that $f(x+w)/f(x)$ is a constant times a character.
\sect{Optimal partitions and the cost of a defect}
In a partition term, $B=\sum_K|\sum_{x\in K} f_K(x)|^2$. Cell sizes are powers of $p$ totaling $m-1$, so at least $p-1$ cells are singletons. Thus $B\ge p-1$. A complete flag successively removes the $p-1$ nonzero cosets of a linear hyperplane and recurses on it. Measure successive linear coordinates until the first nonzero value, resetting the all-zero branch. Conditional Pauli phases giving a nontrivial character on each nonsingleton cell attain the minimum. Constant phases give $S=(p-1)\sum_{j=0}^{n-1}p^{2j}=(m^2-1)/(p+1)$.

\begin{theorem}
Among AD channels in $\mathcal S$, equality $B=S$ holds exactly for mixtures of flag channels with constant phases on each cell. For any AD circuit, in every decomposition above, the weight of all other terms is at most $(S-B)/[p(p-1)]$. The coefficient is sharp.
\end{theorem}
The flag conjecture in \cite{CE06-p0}, Remark~4, has a squared-size proof in \cite{CE06-flag}. Replacing $p$ equal sizes $a$ by one $pa$ increases the square sum by $p(p-1)a^2$. This arithmetic step need not preserve geometry. Base-$p$ digits force $p-1$ of each size $p^j$, $0\le j<n$, at termination. Thus $B\le S$.

The $p-1$ largest optimal cells are disjoint hyperplanes, hence parallel. Their complement is the linear hyperplane through zero. Induction forces a flag. This also follows by adjoining $\{0\}$ in the minimum-cell classification \cite{CE06-tar}, Theorems~1--2. A singleton in Eq.~(10) requires all substitutions along its path and excludes the binary line partition.

Write $f$ in translation coordinates on an $a$-point cell. If each quotient $f(x+w)/f(x)$ is independent of $x$, a nonconstant $f$ sums to zero by translation. Otherwise choose $w$ with nontrivial character $\chi$. Shifting $x$ by $w$ multiplies $\sum_x f(x+t)\overline{f(x)}$ by $\chi(t)$, so only $a/p$ shifts $t$ can contribute. Summing over $t$ gives $|\sum f|^2\le a^2/p$. A varying phase requires $a\ge p$ and costs at least $p(p-1)$, as does one size replacement. Average over terms. Splitting one size-$p$ cell into singletons attains equality.

This proves both score ranges and completes Theorem~2.
\begingroup\footnotesize\setlength{\parskip}{0pt}
\sect{Test conditions}
In prime dimension verify all AD basis outputs before testing $v$ or $B$. A certified AD circuit with $B>S$ or $v>1/(p+1)$ would contradict the partition argument. A stabilizer circuit with $L>7/4$ refutes the inequality. For independent calibrated calls compare the frequency to $p_*-g/2$, where $p_*=\alpha(1/2+\sqrt3/4)+(1-\alpha)2/3$. Under either promise, target or stabilizer circuit, the one-sided Hoeffding bound $\exp(-Ng^2/2)$ first falls below $10^{-3}$ at $N=2563$, since $2562g^2/2<\log(1000)<2563g^2/2$. Systematic probability error $\epsilon<g/2$ reduces the margin to $g/2-\epsilon$.

\sect{Scope and boundary cases}
\renewcommand{\arraystretch}{1.11}\begin{tabular}{@{}p{.26\linewidth}p{.70\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Exact basis outputs & Imposing this extra constraint raises the two minima to $1/12$ and $1/9$ by Theorem~2.\\
Pauli tests & Test zero versus its complement. Reset on zero and halve coherences otherwise. This realizes $\Lambda$ outside $\mathcal S$.\\
No postselection & Bell projection on $J(\Lambda)$ succeeds with probability $1/16$.\\
Prime dimension & The flag count uses affine cells over a field. Composite local dimensions require a new classification.\\
\bottomrule
\end{tabular}
\endgroup\small\sect{Verification}

Run \texttt{python3 verify.py} for the Kraus tests, partition counts and phase checks. Lean checks Theorem~1 in \texttt{CE06.sharpCircuit}, \texttt{choiLower}, \texttt{optimalTest}, \texttt{choiUpper} and \texttt{channelUpper}. \texttt{ShotNumbers.cutoff} checks the sample size. In \texttt{FlagBound}, \texttt{physical}, \texttt{circuitLower}, \texttt{choiLower}, \texttt{upper}, \texttt{rigidity} and \texttt{lossMass} use the stated matrix and cell coordinates. The reduction to these coordinates is proved above. No custom axioms are used.
\begingroup\footnotesize\setlength{\parskip}{0pt}

\endgroup
\clearpage\endgroup

%% file: sections/CE07.tex
% Adapted from papers/counterexamples/ce07_five_ball_interacting_gpt/main.tex
\newgeometry{margin=.84in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE07}
\fancyhead[R]{\small\sffamily Process tomography}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.06}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE07  What a pole measurement retains on two five-balls}{qfCE07}
{\LARGE\bfseries What a pole measurement retains on two five-balls\par}
\medskip
{\color{ink}\large Two channels agree on every isolated state of a quaternionic bit. With one spectator their outputs differ by $1/2$ in a single event probability. A reversible encoder followed by a pole measurement retains twelve of twenty selected product coordinates. Three rotations give a least singular value of $1/\sqrt5$.\par}

\sect{The state space}
On $\mathbb C^4$ set $j=I_2\otimes iY$, using the Pauli matrices. On $n$ wires take positive trace-one matrices fixed by
\[
 T_n(A)=j^{\otimes n}\overline A(j^T)^{\otimes n}.
\]
Use invariant effects and covariant quantum channels. Tensor products and partial traces respect this rule. For Hermitian matrices conjugation of the entries equals transposition. Up to the order of the basis this is the quaternionic pair of Barnum, Graydon and Wilce \cite{CE07-pair}, Corollaries B.4--B.5. Their pair has the state space of a real system of dimension sixteen. Product measurements do not determine all its states. The local tomography hypothesis of Krumm and M\"uller \cite{CE07-ball} is absent.

Expanding in Pauli products, the invariant Hermitian basis on one wire is
\[
 I,\quad F=ZI,\quad G_1=XI,\quad G_2=YX,\quad G_3=YY,\quad G_4=YZ .
\]
Adjacent letters denote tensor products within a wire. The five traceless signs anticommute pairwise. Their linear combination with coefficient vector $r$ squares to $\|r\|^2 I$. Adding $I$ and dividing by four gives a state exactly when $\|r\|\le1$.

\begin{theorem}
The pure poles $\omega_\pm=(I\pm F)/4$ have a reversible copier. Reading and repreparing the poles agrees on the isolated wire with random conjugation by $I,F$. One spectator distinguishes the channels.
\end{theorem}
\newpage
\sect{An experiment with one spectator}
Set $P_\pm=(I\pm F)/2$. The unitary
\[
 V=P_+\otimes I+P_-\otimes XI
\]
is a real involution commuting with $j\otimes j$. It flips the target pole for a negative control. In particular $V$ maps $\omega_\pm\otimes\omega_+$ to $\omega_\pm\otimes\omega_\pm$ by conjugation. Both channels
\[
 D(A)=\sum_\pm\tr(P_\pm A)\omega_\pm,\qquad E(A)=(A+FAF)/2
\]
fix $I,F$ and kill all four $G_i$.

Now $O=IZ$ has $T_1(O)=-O$, $E(O)=O$ and $D(O)=0$. Hence $O\otimes O$ is invariant. Prepare
\[
 \rho=(I+O\otimes O)/16
\]
and measure the effect $(I+O\otimes O)/2$ after the unknown channel acts on the first wire. Both operators are positive since $O$ is a sign. Channel $E$ keeps $\rho$ and gives probability one. Channel $D$ gives the maximally mixed state and probability $1/2$. \hfill$\square$

\sect{What the extra coordinates do}
The product of two positive poles mixes the four internal labels $00,01,10,11$ uniformly. The antiunitary pairs $00$ with $11$ and $01$ with $10$, up to phases. The two uniform mixtures on these pairs are distinct invariant states. Thus even these pure poles have a mixed product.

There are also faithful probes. The vector $\Phi_4=\sum_{i=0}^3\ket{ii}/2$ is invariant since $j$ is real orthogonal. Contracting an input with the first leg of this pair using the corresponding Bell bra gives one quarter of the input vector, even with spectators. The branch probability is $1/16$. As in the process tomography question of \cite{CE07-proc}, access to an extension can distinguish processes invisible in a single-wire description.
\newpage
\sect{A readout with a finite noise margin}
Use the metric $\tr(AB)/16$ on the joint Hermitian space. Products of the local basis are orthonormal. Let $\mathcal X$ be their span fixed under conjugation by $F\otimes F$. Its basis consists of four products from $\{I,F\}$ and sixteen $G_i\otimes G_j$. A full first wire and a second pole record test the space $\mathcal Y$ of products with second factor $I$ or $F$.

\begin{theorem}
For a covariant unitary $U$ the map $M\colon X\mapsto\Pi_{\mathcal Y}(UXU^\dagger)$ on $\mathcal X$ can have rank twelve and least row singular value $1/\sqrt5$. All perturbations of this map of operator norm below $1/\sqrt5$ retain rank twelve.
\end{theorem}

Take $\cos\theta=2/\sqrt5$, $\sin\theta=1/\sqrt5$, and put
\[
 K=G_1G_2\otimes G_1,\quad L=G_3G_4\otimes G_1,\quad J=I\otimes FG_2,\qquad
 U=e^{\pi J/12}e^{\theta K/2}e^{\theta L/2}.
\]
Each generator is invariant, skew-adjoint and squares to $-I$. To compute $M^*$, conjugate a test by these rotations in the order $J,K,L$ and project onto $\mathcal X$. For a generator $H$ the rule for $e^{-\alpha H/2} A e^{\alpha H/2}$ is to keep $A$ if it commutes and to take $A\cos\alpha+AH\sin\alpha$ if it anticommutes.

Write $Q=I,F$, with $Q'=QF$, and let $(G'_1,G'_2,G'_3,G'_4)=(G_2,-G_1,G_4,-G_3)$. The projected rows are
\[
\begin{array}{rcl}
 Q\otimes I &\mapsto& Q\otimes I,\\
 Q\otimes F &\mapsto& \frac{\sqrt3}{10}(4Q-Q')\otimes F,\\
 G_i\otimes I &\mapsto& G'_i\otimes G_1/\sqrt5,\\
 G_i\otimes F &\mapsto& G_i\otimes G_2/\sqrt5 .
\end{array}
\]
Indeed the tilt takes $F$ to $(\sqrt3 F+G_2)/2$. In the second row the two sine factors give the minus sign by $G_1G_2G_3G_4=-F$. In each of the last two rows exactly one of $K,L$ anticommutes with each term after the tilt. The other component falls outside $\mathcal X$.
\newpage
The four groups have orthogonal images. The second block has eigenvalues $\sqrt3/2$ and $3\sqrt3/10$, both larger than $1/\sqrt5$. Hence $\|M^*y\|\ge\|y\|/\sqrt5$, with equality for every vector in the last two groups. The triangle inequality gives injectivity of the perturbed adjoint throughout the stated open ball. Subtracting one least singular component shows that the radius is exact. \hfill$\square$

The kernel has dimension eight. Removing the trace gives eleven independent output coordinates on normalized inputs. All are accessible near $I/16$ by sufficiently small traceless perturbations. The stability estimate controls the readout matrix in the stated metric. Isolated channel equality still requires an exact calibration.

\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.62\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Joint invariance & Restriction to the span of locally invariant products would remove $O\otimes O$.\\[4pt]
Reversible encoding & With $U=I$ only the four products from $\{I,F\}$ survive the projection.\\[4pt]
Specified input span & The full pair has 136 real Hermitian coordinates before normalization. Twelve outputs cannot distinguish them all.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
A mismatch on any of the six local basis elements refutes the isolated identity. A vector $y$ with $\|M^*y\|^2<\|y\|^2/5$ refutes the gain estimate.

\sect{Verification}
Run \texttt{python3 verify.py}. The script expands the controlled gate and all 240 readout entries. In Lean, namespace \texttt{CE07}, \texttt{symmetry}, \texttt{dephase}, \texttt{copy} and \texttt{separation} check the first construction. \texttt{rotorConjugation}, \texttt{rotorProjection}, \texttt{prescribedSpread} and \texttt{readoutTolerance} check the rotation rules and rank estimate. A separate rational encoder has a leading minor of $20$ modulo $101$ (\texttt{encoderDet}, \texttt{certificate}). No external axioms are used.
\begingroup\footnotesize\setlength{\parskip}{1pt}

\endgroup
\clearpage\endgroup

%% file: sections/CE08.tex
% Adapted from papers/counterexamples/ce08_auxiliary_plane_tomography/main.tex
\newgeometry{margin=.88in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\VolumeTwelve
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE08}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.12}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE08  A hidden plane behind complete erasure}{qfCE08}
{\LARGE\bfseries A hidden plane behind complete erasure\par}
\medskip
{\color{ink}\large A carrier can have the isolated state space of a qubit and exact read-and-prepare identities with arbitrary spectators. Local product effects can still miss four dimensions on a pair.\par}
\medskip
\sect{Ambient and operational states}
A test of transformations on extended systems requires specifying their action there \cite{CE08-p0}. Write an ambient normalized vector as $(1,r,u)$ with $r\in\mathbb R^3$, $u\in\mathbb R^2$ and
\[
 \|r\|_2+\|u\|_2\le1.
\]
This is the convex hull of a ball and a disk. On registers take convex hulls of products. Keep states invariant under simultaneous application of $g(1,r,u)=(1,r,-u)$ to all wires. Allow invariant affine effects valued in $[0,1]$ on the ambient body and covariant operations preserving the ambient composites. Conditioning with such effects preserves positivity and the symmetry on remaining wires by linearity.

\begin{theorem}
The isolated system is a three-ball with all spatial rotations. For each axis there is a reversible involution whose equal mixture with identity implements measurement and repreparation of the poles on every register. Product effects fail to determine joint states.
\end{theorem}
An invariant isolated vector has $u=0$. All rotations on $r$ with $u$ unchanged preserve the convex body and commute with $g$. The ordinary ball effects extend by ignoring $u$.
\newpage
\sect{Two lifts of an isolated rotation}
For unit $n$ define
\[
 F_n(1,r,u)=(1,2n(n\cdot r)-r,-u).
\]
This reversible map commutes with the symmetry. Averaging it with identity gives $(1,n(n\cdot r),0)$. The same output is obtained by preparing $(1,\pm n,0)$ with probabilities $(1\pm n\cdot r)/2$. The equality holds on the entire ambient span. Tensoring with identity on any number of wires preserves it.

For orthogonal coordinate axes the three spatial half-turns multiply to identity. Their auxiliary actions multiply to $-I_2$. Hence $F_xF_yF_z=g$. An isolated rotation also has a lift leaving the auxiliary plane unchanged. Confusing these two implementations would erase the distinction in the proof.

\sect{An invariant comparison}
Choose a unit auxiliary vector $a$. For $\sigma=\pm1$ take
\[
 W_\sigma=\tfrac12\sum_{t=\pm1}(1,0,ta)\otimes(1,0,\sigma ta).
\]
Each mixture is invariant. All isolated effects annihilate the auxiliary plane, so their products evaluate as on two centers. The joint effect with product values
\[
 \tfrac12(1+(a\cdot u_1)(a\cdot u_2))
\]
is affine on the tensor span, lies in the unit interval on every generating product and is invariant. Its values are one and zero. The even span has dimension $4^2+2^2=20$ because averaging products projects their span onto its even part. The visible product span has dimension $16$. This construction assumes no reversible recorder.
\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Common reversal & Independent reversals remove every paired auxiliary coordinate.\\[5pt]Restricted local effects & An ambient auxiliary test could detect an individual hidden component.\\[5pt]Lifted identity & The triple product is identity only after restriction to isolated states.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
An allowed product effect distinguishing the two sign-averaged preparations would refute local indistinguishability. Failure of erasure on a spectator would require a nonzero difference between the two ambient linear maps.
\sect{Verification}
Run \texttt{python3 verify.py} in this directory. The isolated space and rotations are checked by \texttt{CE08.isolated} and \texttt{CE08.rotations}. Lean proves the involution and weights for every axis in \texttt{CE08.physical} and \texttt{CE08.weights}. In \texttt{CE08.register} the linear map may tensor its argument with any fixed spectator. \texttt{CE08.bounded} and \texttt{CE08.witness} give the separation. Python checks the six-dimensional formulas symbolically. No external axioms are used.
\begingroup\small
\raggedright

\endgroup
\clearpage\endgroup

%% file: sections/CE09.tex
% Adapted from papers/counterexamples/ce09_classical_sector_real_qm/main.tex
\newgeometry{margin=.88in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\VolumeTwelve
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE09}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.12}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE09  Pure extensions without purification in a real sector theory}{qfCE09}
{\LARGE\bfseries Pure extensions without purification in a real sector theory\par}
\medskip
{\color{ink}\large A classical label attached to real quantum systems separates two extension principles. Every available pure extension can generate its competitors, yet a distribution over sectors cannot be purified.\par}
\medskip
\sect{A direct sum with an ordinary product of labels}
On one register take a tuple of real positive semidefinite $d$ by $d$ matrices, with total trace one. Equivalently the normalized state space is the convex hull of unit vector states supported in single sectors. A composite carries a pair of labels and a real matrix on the tensor product in each block. Use real completely positive instruments with classical routing of the labels. This setting separates process questions \cite{CE09-p0} from the geometry of homogeneous cones \cite{CE09-p1}.

\begin{theorem}
For any pure extension on $AB$ and any state on $AR$ with the same $A$ marginal, a deterministic channel on $B$ produces the latter. For $k\ge2$ classical labels some states have no purification. For $d\ge2$ the theory fails local tomography.
\end{theorem}
A pure state occupies a single block, since otherwise the block weights give a nontrivial decomposition. Within its block it has rank one by spectral decomposition. Products of pure states remain pure. Every pure composite therefore has a single label on $A$. A half mixture on two different labels cannot be its marginal.

Blockwise congruences carry any strictly positive tuple to any other, and the trace pairing makes this cone self-dual. These cone properties do not alter the label obstruction.
\newpage
\sect{Constructing the channel}
The pure source has fixed labels $a,b$. Every other first label has zero weight in the target. Its diagonal is a sum of squares equal to zero, so every amplitude there vanishes.

In the occupied source sector write the vector as $\sum_i e_i\otimes X e_i$ in a real orthonormal basis on $A$. Factor each target block $l$ as a sum of outer products of vectors $\sum_i e_i\otimes Y_{lj}e_i$. Stack the $Y_{lj}$ into one column of maps $Y$. Zero padding embeds the domain of the output slices and the input space of $B$ in a common real space $V$ of dimension a multiple of the target dimension. The marginal identity is
\[
 X^T X=Y^T Y .
\]
Consequently $Xv\mapsto Yv$ preserves lengths and is well defined, even on a singular support. Extend it to an orthogonal $U$ on $V$ by completing orthonormal bases. Restrict $U$ to the embedded $B$ and take its output slices $K_{lj}$, assigning any extra zero slices on the source to one target label. Then
\[
 \sum_{lj}K_{lj}^T K_{lj}=I_B,\qquad K_{lj}X=Y_{lj}.
\]
These are exactly the required channel and output identities. Route all unoccupied input labels through replacement channels. The proof needs no inverse of a marginal.

\sect{An invisible direction inside a sector}
For two real bits put $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$. The matrix $M=J\otimes J$ is a symmetric traceless involution. Both $(I\pm M)/4$ are states. For symmetric $A$, $\tr(AJ)=0$ by transposition. All product effects thus agree on these states, while the global expectation of $M$ is $\pm1$. The construction embeds into larger real blocks by restricting to two-dimensional subspaces.
\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
At least two sectors & \raggedright A single real matrix sector admits Schmidt purification.\tabularnewline[5pt]
Real matrices & Complex local tests can access the missing antisymmetric direction via $iJ$.\tabularnewline[5pt]
Given pure extension & A mixed sector label has no such input to the conversion principle.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
A pure joint state with positive marginal weights in two sectors would disprove the purification obstruction. A real symmetric product observable distinguishing the displayed states would disprove the tomography obstruction.
\sect{Verification}
Run \texttt{python3 verify.py} in this directory. Lean proves the sector restriction in \texttt{CE09.pureBlock} and \texttt{CE09.label}. \texttt{CE09.extension} extends the Gram isometry and \texttt{CE09.completeness} checks its output slices. \texttt{CE09.rebit} and \texttt{CE09.invisible} certify the tomography example. Python verifies singular and repeated weights, sector routing and the two density matrices. No external axioms are used.
\begingroup\small
\raggedright

\endgroup
\clearpage\endgroup

%% file: sections/CE10.tex
% Adapted from papers/counterexamples/ce10_two_source_screening_and_flags/main.tex
\newgeometry{margin=.80in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE10}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.02}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE10  Separate records and the quantum CHSH limit}{qfCE10}
{\LARGE\bfseries Separate records and the quantum CHSH limit\par}
\medskip
{\color{ink}\large In an independent-source network each record can screen its own detector while the data still violate bilocality. With a single source and one record per setting pair, the sharp quantum CHSH limit is $12/(4+\sqrt2)$.\par}
\medskip
\sect{A pair of identical sources}
Let $x,z$ be binary outer settings. Each source independently draws a fair mask $U$ or $V$. With probability $d=8/11$ it sends both endpoints a classical pair $(r,h)$ with independent signs, $E r=3/4$, $E h=0$. Otherwise it sends a Bell pair $\Phi^+$. A classical leaf reports $r,h$ at settings $0,1$. A quantum leaf measures $Z,X$ respectively.

The hub uses the product of the two $h$ signs on classical inputs and measures $X\otimes X$ on two quantum inputs. With one classical input it measures the binary contraction $\delta_r Z+h w_r X$ on the quantum input, where
\[
 (\delta_+,w_+)=(1/8,63/64),\quad
 (\delta_-,w_-)=(1/2,55/64).
\]
Both squared lengths are at most one. Multiply the three raw outputs by $U,UV,V$ respectively to obtain $A,B,C$.

\begin{theorem}
At $x=0$, $A$ is independent of $(B,C)$ given $U$, for both $z$. The reflected statement holds at $z=0$. The first independence fails given $(U,V)$. The unflagged table has no bilocal model.
\end{theorem}

\sect{Averaging over a mask}
Write $q=1-d$, $\alpha=3d/4$, $m=dq E\delta_r=3/88$. The unmasked triple moments are diagonal. The cross terms vanish by fairness of $h$ and the orthogonal Pauli axes. The diagonal is
\[
 t=2dq E[r\delta_r]=9/484=\alpha m,\qquad
 s=d^2+q^2+2dq E w_r=239/242 .
\]
The masks leave these moments intact. Each classical $(r,h)$ has mass $(8+6r)/44$ before masking, against $12/44$ for a quantum input. For example, at settings $00$ a classical left and quantum right give a conditional mean product $r\delta_r$. At $11$ the same branch gives $h^2w_r$. At $x=0$ and $U=u$, averaging over $V$ leaves only the moments $\alpha u$, $um\,1_{z=0}$ and $t\,1_{z=0}$ for $A,BC,ABC$. Thus the law of signs $i,j,k$ factors as
\[
 (1+i\alpha u)(1+jku m\,1_{z=0})/8.
\]
With both masks fixed, $E[B]=0$ but $E[AB]=Vm$. Symmetry proves the other screen.

\newpage\sect{Testing the sources}
After both masks are averaged the law is $(1+ijkT_{xz})/8$ with $T=\operatorname{diag}(t,s)$. Let $I,J$ be the averages of $T_{xz}$ with weights $1,(-1)^{x+z}$ respectively. For independent classical sources define $p_\pm=E|a_0\pm a_1|/2$ using the left conditional means and similarly $q_\pm$ on the right. Bounding the hub response by one gives $|I|\le p_+q_+$ and $|J|\le p_-q_-$. Each pair sums to at most one. Cauchy--Schwarz gives the familiar bound \cite{CE10-p0}. Here
\[
 \sqrt{|I|}+\sqrt{|J|}=\sqrt{t+s}=\sqrt{487/484}>1 .
\]
A shared source can instead draw independent fair $a_0,a_1,b$ and independent signs $e_0,e_1$ of means $t,s$. Reporting $a_x,b,ba_z e_z$ reproduces every cell.

\sect{Keeping the flags changes the test}
Here is a different member of the same family of probability tables. First condition on independent fair masks, undo their signs and put $s=999/1000$ with $\alpha,m,t$ unchanged. For raw signs $i,j,k$ define the conditional probability by
\[
 8P=(1+\alpha i(1-x))(1+\alpha k(1-z))
 +mj(i(1-x)+k(1-z))+ijkT_{xz}.
\]
Reapply the masks to report the outputs. Positivity follows at $11$ from $s\le1$, elsewhere from $(1-\alpha)^2>2m+t$. Summing out either mask gives the same separate screens as before.

Suppose each mask is generated at its own independent quantum source. Conditional on them, the outer state before the hub measurement is $\omega=\rho\otimes\sigma$. The difference between the two subnormalized states for hub outcomes is $\sqrt\omega K\sqrt\omega$ with $-I\le K\le I$ on the support, since the states sum to $\omega$. The product inner product $(F,H)_\rho=\tr(\sqrt\rho F\sqrt\rho H)$ assigns squared norm at most $\tr(\rho F^2)$ by arithmetic-geometric mean in an eigenbasis. Thus $K$ has norm at most one.

Use the identity and the two vectors $(A_0-\alpha I)/\sqrt\gamma,A_1$, with $\gamma=1-\alpha^2$, and similarly at the other leaf. The centered vectors are orthogonal to identity. Pad them to unit norm with private orthogonal directions. Remove the projections of $K$ on the two single-party directions for setting zero. Each costs $m^2/\gamma$ in squared norm. For the remainder $H$, the inner products with the centered products $X,Y,Z$ at $00,11,10$ are $a=-t/\gamma,s,0$. With local overlaps $u,v$ the mutual products are $X\cdot Y=uv$, $X\cdot Z=u$, $Y\cdot Z=v$. Expanding $\|H-aX-sY+(au+sv)Z\|^2\ge0$ gives
\[
 1\ge 2m^2/\gamma+a^2+s^2+(au)^2+(sv)^2
 \ge 927/231200+s^2>1.
\]
This also covers dependent directions.

\newpage
\sect{How much can separate records hide?}
Consider two detectors and one source. Four finite classical flags are written together independently of the settings. Put $e=xy$, $x,y\in\{0,1\}$, $H_{xy}=(-1)^{xy}$ and $S=\sum H_{xy}E[A_xB_y]$ for binary signs. Given the tuple, the four laws must have a common finite-dimensional quantum realization with local binary measurements. Dimensions and measurements may depend on the tuple.

For pair $e$ read just its flag $Z_e$. Take the total variation distance between the joint law given $Z_e$ and the product of its two marginals. Average first over that flag and then uniformly over pairs.

\begin{theorem}
At average distance at most $\epsilon$, the largest possible score is
\[
 \min\left\{2\sqrt2,\ \frac{2\sqrt2+16h\epsilon}{1+2h}\right\},
 \qquad h=(\sqrt2-1)/3 .
\]
In particular, exact screening at the four designated flags permits $S=12/(4+\sqrt2)$ and no more.
\end{theorem}

In the argument for Theorems 9--10 of \cite{CE10-pw}, Eq.~(8) draws a pair of results for each context. At fixed labels, Alice's entries for contexts 13 and 14 can have opposite signs. The step on p.~19 asserting that they agree fails. Wro\'nski already recorded this problem with parameter independence and credited Portmann and W\"uthrich \cite[p.~59, n.~12]{CE10-w}. If one record screens all pairs and preserves local marginals across remote settings, its conditional means give $S\le2$ by the ordinary CHSH argument.

\sect{A quadratic bound on each quantum table}
For marginal means $a_x,b_y$ put
\[
 Q=\sum_{xy}\left(\frac{a_x+H_{xy}b_y}{2}\right)^2 .
 \qquad\text{We claim}\qquad S+2hQ\le 2\sqrt2 .
\]
\newpage
The left side is convex. It suffices to check pure qubit pairs and projective observables, as in \cite[Thm.~4]{CE10-ma}. Indeed each binary effect is an average of spectral projections. Draw thresholds for both choices in advance at each wing. For two reflections their product is unitary and the first reflection interchanges the conjugate eigenspaces. Pairing eigenvectors gives invariant blocks of dimension at most two, with simultaneous diagonalization on the real eigenspaces. Block weights and pure-state mixtures are independent of settings. On a one-dimensional wing the table is local, hence a mixture of deterministic tables. There $S=\pm2$ and $Q=2+S/2$.

In Schmidt coordinates the pure state is $\cos\theta\ket{00}+\sin\theta\ket{11}$, $0\le\theta\le\pi/4$. Put $c=\sin 2\theta$, $d=1-c^2$. Reflect Bob's Pauli $Y$ coordinate. The correlation tensor becomes $\operatorname{diag}(c,c,1)$ and the local Bloch vectors are $\sqrt d\,z$ for the third axis $z$. Write $U,V$ for the $3\times2$ matrices of the two unit directions on each side and put
\[
 M=UHV^\top,\quad r=z^\top Mz,\quad
 W=\|U^\top z\|^2+\|V^\top z\|^2 .
\]
Then $S=c\tr M+(1-c)r$ and $2Q=d(W+r)$.

Write $2x\ge2y\ge0$ for the first two singular values of $M$. Let $a,b$ be the absolute overlaps within $U,V$ and $u=\sqrt{1-a^2},v=\sqrt{1-b^2}$. The sum and difference of Bob's directions are orthogonal with squared lengths summing to four. Hence $\|M\|_F^2=4$. In orthonormal bases of the two column planes the absolute determinant is $2uv$, including zero when a plane collapses. Thus
\[
 x^2+y^2=1,\quad 2xy=uv,\quad
 W\le 2+a+b\le 2+2(x-y).
\]
The first bound uses the largest eigenvalues of the two Gram matrices. For the second, $4(x-y)^2-(a+b)^2=(a-b)^2+2(u-v)^2$.
\newpage
Since $r\le2x$ and $\tr M\le 2(x+y)$ by singular value decomposition,
\[
 (S+2hQ)/2\le (1+2hd)x+(c-hd)y+hd .
\]
If $c\le hd$, this is at most $1+3hd\le\sqrt2$. Otherwise use Cauchy--Schwarz and
\[
 (\sqrt2-hd)^2-(1+2hd)^2-(c-hd)^2
 = d(1-6h-6h^2+2hc-4h^2d)\ge0
\]
since $6h+8h^2<1$. Equality holds on deterministic tables scoring two and on unbiased maximal quantum tables.

\sect{Averaging and equality}
For binary signs the distance to the product equals half the absolute covariance, by expanding the four cells. At each value of $Z_e$ the signed product of the conditional means is at most the square of their signed half-sum. By Jensen this square is at most the conditional average of the corresponding summand of $Q$ computed at the full tuple. Summing gives $S\le E Q+8\epsilon$. Combine this with $S+2hE Q\le 2\sqrt2$ and $Q\ge0$.

To attain the line, use a Bell pair $\Phi^+$ with probability $p$, measuring $Z,X$ against $(Z\pm X)/\sqrt2$ in that order. Each signed correlation is $1/\sqrt2$. Otherwise choose uniformly among the eight deterministic tables losing exactly once. For each losing pair the remaining three winning equations determine the table up to simultaneous sign reversal. Set $Z_e$ blank on the Bell sector and the two tables losing at $e$. Reveal the table elsewhere. All four flags are fixed functions of the source label. At a blank the marginals are fair and the signed moment, weighted by the blank probability, is
\[
 p/\sqrt2-(1-p)/4=2\epsilon,\qquad
 p=\frac{1+8\epsilon}{1+2\sqrt2}.
\]
Every revealed table factors. The score $2\sqrt2 p+2(1-p)$ attains the bound up to $\epsilon=\sqrt2/4$, after which $p=1$ suffices. \hfill$\square$

\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Separate screens & \raggedright Fixing both flags reveals a nonzero conditional covariance.\tabularnewline[5pt]
Independent sources & A common source can distribute a whole pair of response tables.\tabularnewline[5pt]
Setting zero & No screen at setting one is assumed.\\
Quantum law at the full tuple & Replace the Bell branch by fair signs of perfect signed correlation and take $p=1/5$. All screens are exact and $S=12/5$. The unflagged law alone is quantum by mixing a Bell pair with white noise.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
Test $E[ABV]$ at setting zero against zero. Write $r=\sqrt{487/484}$. With each triple moment in error by at most $\eta<r-1$, the bilocal score still exceeds one. Indeed $4I,4J$ are the perturbed diagonal sum plus or minus the off-diagonal sum. The first sum is at least $r^2-2\eta$, the second at most $2\eta$ in modulus. The sum of the square roots decreases with the absolute split by concavity. Thus the score is at least $(r+\sqrt{r^2-4\eta})/2>1$. Subtracting $r-1$ on both diagonals and adding it elsewhere gives equality at the cutoff.

For Theorem 2, estimate the four conditional distances with their actual flag weights. Any quantum ensemble with $(1+2h)S>2\sqrt2+16h\epsilon$ would contradict the bound.
\sect{Verification}
Run \texttt{python3 verify.py} for both tables, the boundary law and quantum tests. Lean checks the cells, screens and contradiction in \texttt{CE10}, the cutoff in \texttt{MomentMargin} and the vector bound in \texttt{FlagCost.flagged}. In \texttt{QuantumScreen}, \texttt{support} uses singular values, while \texttt{pool}, \texttt{ceiling} and \texttt{tight} verify averaging and equality. The operator reductions are on paper. No external axioms are used.
\clearpage\endgroup

%% file: sections/CE11.tex
% Adapted from papers/counterexamples/ce11_all_bob_povm_chsh_ceiling/main.tex
\newgeometry{margin=.85in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE11}
\fancyhead[R]{\small\sffamily Bell tests}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\emergencystretch}{2em}
\linespread{1.04}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE11  A Bell test on eight noisy singlets}{qfCE11}
{\LARGE\bfseries A Bell test on eight noisy singlets\par}
\medskip
{\color{ink}\large Eight pairs suffice at visibility $0.687$. Nine suffice at $2/3$. Each laboratory measures its halves together in a basis chosen by the referee and reports one column index. Every trial counts.\par}

\sect{The score}
Use the locally equivalent state $\rho_v=v\Phi_2+(1-v)I/4$, $0\le v\le1$, where $\Phi_d$ projects onto $d^{-1/2}\sum_i\ket{ii}$. Put $d=2^k$ for $k$ pairs. For reported unit columns $u,w$ of the two bases, award
\[
 B(u,w)=d^2|u^{\mathsf T}w|^2-d
       =\tr(D_uD_w^{\mathsf T}),\qquad D_u=dP_u-I,\quad P_u=uu^\dagger .
\]
The transpose has no complex conjugation. A local player sees only its own question. The players may share randomness independent of both questions.

\begin{theorem}
Draw two lists of $N=100d^2$ independent Haar bases of $\mathbb C^d$, independently across laboratories. Fix the lists and ask for independent uniform indices. For each row, with probability greater than $99.9\%$ over the lists, every local strategy scores below $L$ in expectation and the prescribed basis measurements on $\rho_v^{\otimes k}$ score above $L+0.02$ in expectation. For fresh independent Haar questions this expected score first beats the local maximum at the indicated copy count.
\end{theorem}
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Pairs $k$ & $v$ & Bases per side & $L$ & Haar mean $Q_k(v)$\\
\midrule
8 & $0.687$ & $6\,553\,600$ & $29.7025$ & $29.8692\ldots$\\
9 & $2/3$ & $26\,214\,400$ & $38.0689$ & $38.2916\ldots$\\
\bottomrule
\end{tabular}
\end{center}
We make no minimality claim over other tests. The probability concerns list generation. A trial samples one entry from each list.

Palazuelos \cite{CE11-pal} established superactivation. Cavalcanti et al.\ \cite{CE11-cav}, Result~1, cover entangled isotropic states. See also \cite{CE11-dist} for distillability. Regev's independent bases game \cite{CE11-reg} rewards a signed inner product. Our squared overlap allows direct measurement in the given complex bases.

One pair is local for arbitrary projective measurements by \cite{CE11-des}, Eq.~(4). The supplemental expression gives $0.6874583\ldots$. Extending this comparison to all POVMs would also use the computer-assisted result of \cite{CE11-lift}. The proof below uses neither input.

\sect{The quantum average}
Write $E$ for expectation. By unitary invariance a Haar column is a standard complex Gaussian vector divided by its length. Before division the phases are independent uniform angles and the squared moduli $E_i$ are independent exponentials of mean one. With $R_0=\sum E_i$ and $p_i=E_i/R_0$ the density becomes proportional to $e^{-R_0}R_0^{d-1}$ times uniform measure on the simplex. Thus $R_0$ and $p$ are independent and $E R_0^2=d(d+1)$.

Averaging phases pairs each unbarred index with a barred one. At four equal indices the two pairings give the factor $E E_i^2=2$. Hence
\[
 E[u_i\bar u_j u_r\bar u_s]=
 \frac{\delta_{ij}\delta_{rs}+\delta_{is}\delta_{jr}}{d(d+1)},\qquad
 E[P_u]=I/d .
\]
Sum over the $d$ possible outcomes of one basis. Exchangeability gives
\[
 E\sum_u (D_u)_{ij}P_u=
 \frac d{d+1}\left(\ket j\!\langle i\rvert-\delta_{ij}I/d\right).
\]
Summing the tensor squares of these operators over $i,j$ gives
$(d/(d+1))^2(d\Phi_d-I/d)$. Since $\Phi_d=\Phi_2^{\otimes k}$ after regrouping, the score averaged over both Haar bases is
\[
 Q_k(v)=\left(\frac d{d+1}\right)^2
 \left[\left(\frac{1+3v}{2}\right)^k-\frac1d\right].
\]

\textbf{Fix one basis.} Let $Z(U,W)$ denote the score averaged over Born outcomes given the bases. Each Alice outcome $u$ has probability $1/d$ and leaves Bob with $\mathcal D(\bar P_u)$, where $\mathcal D$ applies $A\mapsto vA+(1-v)I\tr(A)/2$ to each qubit. This follows by contracting $\Phi_d$ on Alice's side. Applying the one-basis identity to Bob gives
\[
 E_W Z(U,W)=\frac d{d+1}\left(\sum_{u\in U}\tr[P_u\mathcal D(P_u)]-1\right).
\]
Expanding the channel by the set $S$ of retained qubits, each summand equals
$\sum_S v^{|S|}((1-v)/2)^{k-|S|}\tr[(\tr_{S^c}P_u)^2]$.
Every marginal has purity at most one, so this is at most $((1+v)/2)^k$. Both conditional means lie in $[-1,m-1]$, with $m=66,100$ respectively, since $(1+v)^k<m$.

\sect{The local score}
Fix all random seeds. For one list let $\widehat C$ be the average of the $D_u$ selected by the player. Independence bounds the absolute expected score by the product of the two Hilbert--Schmidt norms $\|\widehat C\|$, where $\|C\|^2=\tr(C^2)$. We must control every selection, including ones chosen after seeing the lists.

For Hermitian $H$ write $X_H=\max_{u\in U}\tr(H D_u)$. We may subtract $I\tr(H)/d$ without changing $X_H$. Bars over $X$ denote sample means. We use two tests.

\textbf{One row.} For a unit vector $z$, $X_{P_z}+1$ is the largest squared overlap in a whole row times $d$. It has the law of $E[\max_i E_i\mid p]$. The density $d\,e^{-x}(1-e^{-x})^{d-1}$ gives $E e^{t\max_i E_i}=\prod_{j=1}^d(1-t/j)^{-1}$ by integration by parts. Thus $E X_{P_z}=h=\sum_{j=1}^d1/j-1$. For $0<t<1$, Jensen's inequality gives
\[
 \log E e^{t(X_{P_z}-h)}
 \le\sum_{j=1}^d\frac{t^2}{2j^2(1-t)}\le\frac{t^2}{1-t}.
\]
Here $-x-\log(1-x)\le x^2/(2(1-x))$ for $0\le x<1$. At $t=0.02$, independence and Markov's inequality give
$\Pr(\overline X_{P_z}\ge h+0.04)\le e^{-0.00039N}$.

\textbf{A spectral test.} Give $H$ eigenvalues $1,r_i$ with $r_i<1$. Put
\[
 V=\sum_{i>1} r_i(E_i-1),\quad M=\log E e^V=\sum_{i>1}(-r_i-\log(1-r_i)),
 \quad b=\log d+M-1 .
\]
For one column $\tr(H D_u)$ has the law of $E[E_1-1+V\mid p]$. At $s=0.2$, bound the maximum of the exponentials by one plus the sum of their positive excesses above one. By convexity,
\[
 E e^{s(X_H-b)}\le1+d\,E[(e^{s(E_1-1+V-b)}-1)_+]\le\frac1{1-s}.
\]
Indeed, conditional on $V$, extend the integral against $e^{-x}dx$ from $\max(0,z)$ down to $z=1+b-V$. The integral of $(e^{s(x-z)}-1)e^{-x}$ from $z$ to infinity is $e^{-z}s/(1-s)$. Now $d\,E e^{-z}=1$. No independence of columns was used.

\sect{Conditioning on a bad direction}
A unit sphere in real dimension $m$ has a $\delta$-net of size at most $(1+2/\delta)^m$. Pack disjoint balls of radius $\delta/2$ around a maximal separated set. First require $\overline X_{P_z}<h+0.04$ on a $0.02$-net in real dimension $2d$. Call this event $G_0$.

For any fixed unit traceless Hermitian $T$ consider
$A=G_0\cap\{\overline X_T\ge \tau\}$ with $\tau=5.43,6.15$ respectively. Suppose $\Pr(A)>e^{-0.034N}$. Select the first maximizing column for $T$ in each basis. This is measurable by finite comparison. The conditional mean $C=E[\widehat C\mid A]$ has $\tr(TC)\ge \tau$, hence $\|C\|\ge \tau$.

Write $a>0$ for its top eigenvalue and $c_i$ for the rest. Since $C+I\ge0$, a net vector within $0.02$ of a top eigenvector gives
\[
 0.9996(1+a)\le 1+\tr(P_z C)\le 1+h+0.04.
\]
Thus $a\le a_* =5.18,5.88$, using $h<5.131,5.824$.

Choose the spectral test in the eigenbasis of $C$, with $r_i=c_i/(1+c_i)$ for $c_i\ge0$ and $r_i=c_i$ otherwise. It depends only on the conditional mean. Since $\tr(H\widehat C)\le\overline X_H$, Jensen on $A$ and the unconditional product moment give
\[
 \Pr(A)e^{sN(\tr(HC)-b)}\le E e^{sN(\overline X_H-b)}\le(1-s)^{-N}.
\]
As $\log(1.25)<0.224$, this implies
\[
 a+\sum_{i>1} g(c_i)<\log d+0.29<K,\qquad
 g(c_i)=c_i r_i+r_i+\log(1-r_i),\qquad K=5.836,6.529 .
\]
Only one $H$ was needed for this event. Define $\phi(x)=x-\log(1+x)$ for $x\ge0$. Then $g(c)=\phi(c)$ for $c\ge0$ and $g(c)=c^2-\phi(-c)$ otherwise. The identity
\[
 \frac{\phi(x)}{x^2}=\int_0^1\frac{t}{1+tx}\,dt
\]
shows the ratio for $x>0$ decreases from $1/2$ and is at least $1/(2+4x/3)$ by Jensen with density $2t$. In particular $g(c)\ge c^2/2$ for $c<0$.

\sect{Bounding all selections}
Put $\beta^2=\sum c_i^2$ with $\beta\ge0$. For $a\le3.5$ the ratio bounds give
\[
 \|C\|^2\le a^2+(2+4a/3)(K-a)<\tau^2 .
\]
The middle expression increases up to $3.5$, where the last comparison holds. For $3.5\le a\le a_*$ we have $\sum g(c_i)\ge\phi(\beta)$ by the same ratio bound. Since $\|C\|\ge \tau$, we would need $a+\phi(\sqrt{\tau^2-a^2})<K$. Its derivative $1-a/(1+\sqrt{\tau^2-a^2})$ decreases, so check just the two endpoints. At each use $x^2\le \tau^2-a^2$, $1+x<e^y$ and $a+x-y>K$.
\[
\begin{array}{c|cc}
 & (x,y)\text{ at }3.5 &(x,y)\text{ at }a_*\\\hline
256 &(4.15,1.64)&(1.628,0.97)\\
512 &(5.05,1.81)&(1.8,1.03)
\end{array}
\]
Both cases contradict the assumed probability. Apply this result on a $0.08$-net in the space of traceless Hermitian matrices. The probability of missing either net bound on a list is at most
\[
 101^{2d}e^{-0.00039N}+26^{d^2}e^{-0.034N}<0.00002 .
\]
Indeed $\log101<4.7$, $\log26<3.3$, and both terms are below $e^{-12}$. A net point within $0.08$ of $\widehat C/\|\widehat C\|$ has inner product at least $0.9968$ with it. Thus every selection satisfies $\|\widehat C\|<\tau/0.9968<\sqrt L$. Mixing preserves the bound.

\textbf{Why eight and nine?} With fresh Haar questions use the whole space as the conditioning event, $N=1$, and any measurable selector. Test its mean on the top eigenvector directly and apply the same spectral bound. Its norm is below $\tau$. Conversely, both parties can pick the largest overlap with a fixed real unit vector $z$, using the rule of Almeida et al.\ \cite{CE11-alm}, Eq.~(7), on both sides. The mean $C$ then has $\tr[(P_z-I/d)C]=h$ and is real by conjugation symmetry. This gives a local score $\|C\|^2\ge d h^2/(d-1)$. Direct substitution gives
\[
 Q_j(v)<2^j(H_{2^j}-1)^2/(2^j-1),\qquad 1\le j<k,
\]
for each row, with $H_n=\sum_{i=1}^n1/i$. This comparison concerns the Haar experiment.

\sect{Reusing the same bases}
The $N^2$ entries of the quantum score table share rows and columns. Put $q=Q_k(v)$, $F(U)=E_W Z-q$, $G(W)=E_U Z-q$ and write
\[
 Z(U,W)=q+F(U)+G(W)+R(U,W).
\]
The remainder has mean zero in each variable. Its entries at distinct index pairs have zero covariance, even in a shared row or column, by conditioning on the common basis. Orthogonality and $-d\le Z\le d^2-d$ give
\[
 E R^2\le E Z^2\le E(Z+d)^2\le d^2(q+d).
\]
The second inequality uses $q>0$. For the table average $\overline R$,
$\Pr(\overline R\le-0.04)\le d^2(d+40)/(N^2\,0.04^2)<0.0003$.

Both $F,G$ are centered and bounded in absolute value by $B_0=\max(q+1,m-1-q)$, which is at most $36,61$ respectively. Use $(t,\epsilon)=(0.00004,0.10)$ and $(0.00002,0.15)$. For $|x|\le0.01$ we have $e^x\le1+x+0.51x^2$ by Taylor's formula. Multiply the $2N$ independent exponential moments to get
\[
 \Pr(\overline F+\overline G\le-\epsilon)
 \le\exp\{N[1.02(tB_0)^2-t\epsilon]\}< e^{-12}.
\]
Thus outside a set of probability below $0.00035$ both local bounds hold and the quantum table mean exceeds $q-\epsilon-0.04>L+0.02$. This proves Theorem~1. There also exist lists reaching $q$ with the same local bounds. Rotate each good list by an independent Haar unitary. The bounds are rotation invariant and each entry averages to $q$, so some fixed orientations suffice.

\sect{A direct one-pair comparison}
For three fixed axes the one-pair response can be written explicitly. Return to the singlet convention. Alice chooses a Pauli axis $j$. Bob chooses a finite POVM $p_b(I+n_b\cdot\sigma)$, so $\|n_b\|\le1$, $\sum_b p_b=1$ and $\sum_b p_b n_b=0$. Put $m_b=-vn_b$. The following formula computes the response for each whole menu. Steffinlongo and Renner \cite{CE11-ste}, Result~1, give the threshold for any shared state with noisy Pauli tests.

\begin{theorem}
At $v\le1/\sqrt2$ a shared uniform sign triple $s$, with Alice reporting $s_j$, realizes the law $p_b(1+a m_{bj})/2$ for $a=\pm1$. Above it two settings on each side violate CHSH.
\end{theorem}

Let $t_i$ be the four sign triples of product $+1$ and let $E$ average over $b$ with weights $p_b$. Suppress $b$. For $y_i=t_i\cdot m$,
\[
 \sum_i y_i=0,\quad \sum_i t_i y_i=4m,\quad
 \sum_i y_i^2\le2,\quad Ey_i=0 .
\]
Thus $D_i=E|y_i|$ satisfy $D_i+D_k\le2$ for $i\ne k$. If one $D_k>1$, set $c=1-1/D_k$. Otherwise set $c=0$ and take any $k$. Put $z_i=y_i-cy_k$. Then $E|z_i|\le1$, since the exceptional mean falls to one and every other increases by at most $D_k-1$ when corrected. As $c\le1/2$, $\sum z_i^2=\sum y_i^2+4c^2 y_k^2\le4$.

Define $L=4-\sum|z_i|\ge0$, $w_i=(1-E|z_i|)/EL$, using $1/4$ at zero denominator. If $EL=0$, all four numerators vanish since they sum to $EL$. In either case the weights sum to one. Bob draws from
\[
 P(b\mid s=\pm t_i)=p_b\bigl(|z_{bi}|+w_iL_b\pm z_{bi}\bigr).
\]
These probabilities sum to one at each vertex since $Ez_i=0$ and $E|z_i|+w_i EL=1$. Averaging gives marginal $p_b$ and signed moment $p_b\sum_i t_{ij}z_{bi}/4=p_b m_{bj}$. For sharpness Bob uses $(e_1\pm e_2)/\sqrt2$. CHSH has magnitude $2\sqrt2v$, whereas deterministic signs give magnitude two.
\setlength{\parskip}{4pt}\small
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.27\linewidth}p{.68\linewidth}@{}}
\toprule
Premise & What changes if it is dropped\\\midrule
Independent indices & Use equal indices on conjugate lists and let both choose the first column. The score is $d^2-d$ with no entanglement.\\[4pt]
Free settings & A seed containing both indices can encode a pair of outputs drawn from any conditional law.\\[4pt]
Collective tests & Separate projective tests with classical processing compose the local one-pair models.\\[4pt]
Three Alice axes & With Bob's three means frozen at $-v s_j$ for $v>0$, adding Alice's diagonal axis requires $E[A(s)(s_1+s_2)]=\sqrt2$. But $E|s_1+s_2|=1$.\\
\bottomrule
\end{tabular}

\sect{Test conditions}
For fresh questions, a measurable selector with mean norm at least $5.43$ or $6.15$ would contradict the bound in its dimension. For sampled lists, a bad set of measure $0.001$ would refute the guarantee. A single bad list would not. Check the one-pair formula on any centered menu by normalization and signed marginals.

\sect{Verification}
Run \texttt{python3 verify.py} for the moments, score gaps, probability bounds and sampler. In Lean, \texttt{Bases.bellOperator}, \texttt{score} and \texttt{conditionalRange} handle contractions and marginal bounds. \texttt{sampledEight} and \texttt{sampledNine} prove the list guarantee from \texttt{FrameLaw} and \texttt{PairLaw}. The text supplies the Haar, spectral and quantum inputs and the rotation argument. \texttt{populationBound}, \texttt{selectedOverlap}, \texttt{smallerHaar} and \texttt{eightHaar} give the continuous comparison. \texttt{CE11.pauliModel} verifies the sampler. No external axioms enter.

\begingroup\linespread{1.02}\small\setlength{\parskip}{0pt}

\endgroup
\clearpage\endgroup

%% file: sections/CE12.tex
% Adapted from papers/counterexamples/ce12_bell_local_entanglement_worldlines/main.tex
\newgeometry{margin=.88in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\VolumeTwelve
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE12}
\fancyhead[R]{\small\sffamily Working paper}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
\setlength{\emergencystretch}{2em}
\linespread{1.12}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE12  Local spin statistics and causal moment representations}{qfCE12}
{\LARGE\bfseries Local spin statistics\\and causal moment representations\par}
\medskip
{\color{ink}\large A shared-variable model for spin measurements need not provide a common distribution of causal crossing velocities. For a noisy three-spin state, eight choices of slope determine the best uniform approximation by causal velocities.\par}
\medskip
\sect{The local question}
Normalize the time component to one and set $\sigma_0=I$. At a fixed tuple of crossings suppose a single distribution of vectors $v_i$ yields every component
\[
 \tr(\rho\,\sigma_{\mu_1}\otimes\cdots\otimes\sigma_{\mu_n})
 =E\prod_i(1,v_i)_{\mu_i}.
\]
This is a condition on first moments in each slot. It is stronger than matching settings with arbitrary response functions.
\begin{theorem}
A representation with $\|v_i\|\le1$ exists exactly for fully separable spin states. The noisy singlet of visibility $2/5$ has a local model for all projective spin directions yet lacks such a representation.
\end{theorem}
For a real vector $v$ let $D(v)=(I+v\cdot\sigma)/2$. Its eigenvalues are $(1\pm\|v\|)/2$. Thus the ball parametrizes precisely the single-spin density matrices. The trace pairing of two Pauli words is $2^n$ for equal words and zero otherwise. Since the $4^n$ words span the Hermitian matrices, the stated moments determine $\rho$ uniquely as the average of $\bigotimes_i D(v_i)$.

Products of density operators form a compact set. Its convex hull is compact too. By Carath\'eodory's theorem at most $4^n$ terms suffice in the trace-one hyperplane, so the hull is the continuous image of a compact simplex times finitely many copies of the product set. An average lies in this closed hull. Conversely a separable ensemble supplies the vectors. Compare \cite{CE12-p0}.
\newpage
\sect{Eight shared values suffice}
Write the noisy singlet as $(1-V)I/4+V\ket{\psi^-}\!\langle\psi^-|$, with $\ket{\psi^-}=(\ket{01}-\ket{10})/\sqrt2$. At $V=2/5$ it has zero single-spin means and correlation $-2a\cdot b/5$ for unit axes $a,b$.

Share a fair sign $\eta$ and an independent uniform vector $t$ from
\[
 (1,1,1),\quad (1,-1,-1),\quad (-1,1,-1),\quad (-1,-1,1).
\]
Set $m(a)=\max_t a\cdot t-10/7$. With independent local random numbers produce signs of conditional means
\[
 A=\tfrac7{10}\eta(a\cdot t-m(a)),\qquad
 B=-\tfrac47\eta\, b\cdot t .
\]
The maximum difference between two projections $a\cdot t$ is at most $2\sqrt2<20/7$. Hence $|A|\le1$. The bound $4\sqrt3/7<1$ gives $|B|\le1$. Both signs are fair after averaging over $\eta$. Since $Et=0$ and $Ett^T=I$, the correlation is exact. For example, the probability of a pair $i,j$ is $(1-2ij\,a\cdot b/5)/4$.

A common velocity representation would require
\[
 E[v_1\cdot v_2]=-3V=-6/5
\]
by summing the three equal-axis entries. Each sample with causal velocities has dot product at least $-1$. The response on Alice's side uses the measurement-dependent offset $m(a)$, so the local construction supplies no such velocity.
\newpage
\sect{A quantitative test for three slots}
For the pure singlet the same dot product requires radius at least $\sqrt3$. Uniformly sampling a signed coordinate axis and using opposite vectors of length $\sqrt3$ attains the tensor. These are formal radii in units of light speed.

For the two-qubit state $(2\ket{00}+\ket{11})/\sqrt5$, the diagonal spin correlations are $4/5,-4/5,1$. Reflect the second coordinate of one velocity. The required mean dot product is now $13/5$. Thus $R\ge\sqrt{13/5}>1.612$. This bound concerns a different state from the singlet.

Now set $\rho=V\ket G\langle G|+(1-V)I/8$ with $\ket G=(\ket{000}+\ket{111})/\sqrt2$. Write $v_i=(x_i,y_i,z_i)$ and
\[
 S=\sum_i z_i^2,\quad P=\sum_{i<j}z_i z_j,\quad M=\Re\prod_i(x_i+iy_i).
\]
The three $ZZ$ terms give $EP=3V$, while the signed $XXX,XYY,YXY,YYX$ terms give $EM=4V$. Squared differences give $P\le S$. Put $r_i^2=x_i^2+y_i^2$. For each pair $i,j$,
\[
 2M\le 2r_1r_2r_3\le R(r_i^2+r_j^2).
\]
Summing gives $M\le R^3-RS/3$. Thus $4V+RV\le R^3$. At unit radius $V\le1/5$, the known separability boundary of Schack and Caves \cite[Sec.~4.2, Eqs.~(77), (83)]{CE12-p0}. At unit visibility the positive root lies between $1.796321903$ and $1.796321904$ by substitution.

\sect{Saturation}
For $V>0$ choose the positive root of equality. With probability $V/R^2=R/(4+R)$ use three equal polar vectors of length $R$ and fair sign. Otherwise take equatorial angles $\alpha,\beta,-\alpha-\beta$ of the same radius with the first two independent uniform cube-root phases. Only terms with all three exponential signs equal survive the transverse average. This gives $XXX=V$, the three two-$Y$ terms $-V$ and vanishing partial transverse products. The polar part supplies the three $ZZ$ entries. At $V=0$ use zero vectors.
\newpage
\sect{Eight tilts determine the uniform error}
Fix $0<t<1$. At a fixed tuple of crossings contract each slot against a conormal $(1,t n_i)$, $\|n_i\|\le1$. Use the parametrized surface element without rescaling to unit normal. A common velocity law predicts
\[
 L(n)=E\prod_{i=1}^3(1+t n_i\cdot v_i),\qquad \|v_i\|\le1.
\]
Define $P(n),M(n)$ by substituting the three directions for the three velocities above. The target for $\rho_V$ is
\[
 G(n)=1+Vt^2P(n)+Vt^3M(n).
\]
\begin{theorem}
For $0\le V\le1$ the least possible uniform error is
\[
 \min_L\ \sup_n|G(n)-L(n)|=\frac{3t^3(5V-1)_+}{12+t}.
\]
The minimum is unchanged if the supremum uses only eight triples, each with all three directions identical.
\end{theorem}
\textit{Lower bound.} Take the two poles and the six vertices of a regular equatorial hexagon, one along $+x$. Averaging the two polar readings removes odd terms, leaving $1+t^2 EP$. For each of the three equatorial directions with angles $0,2\pi/3,4\pi/3$ subtract the opposite reading and divide by two. Average the three differences. The linear terms cancel. The cubic average is $t^3 EM/4$, since the mean of $\cos^3$ is $1/4$, the mean of $\cos\sin^2$ is $-1/4$ and the odd sine moments vanish.

An error at most $e$ on each reading thus gives
\[
 3V-EP\le e/t^2,\qquad 4V-EM\le 4e/t^3.
\]
Adding one third of the first inequality to the second and using $E(M+P/3)\le1$ proves the lower bound. Both averages cost at most $e$ because their coefficients have absolute sum one.
\newpage
\sect{An optimal law for all directions}
Put
\[
 a=\frac{3(5V-1)_+}{12+t},\qquad p=V-ta/3,\quad q=4(V-a).
\]
Since $0\le a\le V$, both weights are nonnegative. Their sum is $\min(5V,1)$. With probability $p$ take the three equal fair polar vectors, with probability $q$ the nine equatorial triples used above, now all of radius one. Use zero velocities with the remaining probability.

The polar average gives $1+t^2P(n)$. In the equatorial average, the phase at the third site is minus the sum of the other two. Each term in the exponential expansion carries phase indices $k_i\in\{-1,0,1\}$. Averaging requires $k_1=k_3$ and $k_2=k_3$ modulo three, hence equality as integers. Only the constant and two conjugate terms remain, giving $1+t^3M(n)/4$. Thus
\[
 G(n)-L(n)=t^3 a\big(M(n)+P(n)/3\big).
\]
For unit-ball directions the earlier pair estimates give
$|M(n)|\le 1-\sum_i n_{iz}^2/3$. Also $|P(n)|\le\sum_i n_{iz}^2$ by twice-product bounds. This proves the matching upper bound simultaneously for independently chosen tilts. \hfill$\square$

\sect{Half tilt at unit visibility}
At $t=1/2$, $V=1$, the optimal weights are $21/25$ polar and $4/25$ equatorial. All eight readings miss by $3/25$ in absolute value. Recovering the three longitudinal pairs separately would give only $1/9$ from the bound $5V-1\le e(4/t^3+1/t^2)$. The simultaneous polar average measures the sum at one error cost.

These are normalized flux densities. The calculation presupposes a single law across changes of the mathematical cut. Inserting a detector could change that law. The attaining distribution need only be defined at one tuple of crossings.
\newpage
\sect{Scope and boundary cases}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\toprule
Premise & Boundary case\\\midrule
Common velocities & A measurement-dependent response need not be a linear velocity component.\\[5pt]Full tensor & Restricting to one commuting spin axis leaves a classical sign distribution.\\[5pt]Pointwise condition & A separate decomposition at each point gives no global paths.\\
\bottomrule
\end{tabular}
\sect{Test conditions}
A distribution on three unit balls with the specified GHZ moments at visibility greater than $1/5$ would refute the bound. Contracting each selected index with $(1,\pm t e_j)$ for $0<t<1$ and taking alternating differences divided by $2t$ recovers the corresponding spatial component.
\sect{Verification}
Run \texttt{python3 verify.py} in this directory. Lean computes the inverse on any finite tensor in \texttt{CE12.inversion} and product moments in \texttt{CE12.products}. The closed hull and the two directions use \texttt{CE12.closed}, \texttt{CE12.separable} and \texttt{CE12.finiteLaw}. The response bounds and correlator use \texttt{CE12.center}, \texttt{CE12.response} and \texttt{CE12.correlation}. For Theorem 2 the same namespace contains \texttt{poleMean}, \texttt{trine}, \texttt{tiltLower}, \texttt{equatorMean}, \texttt{tiltRange}, \texttt{tiltWeights} and \texttt{tiltMatch}. The averaging of pointwise bounds is on paper. Python checks 625 axis pairs, all 64 three-spin coefficients and the eight tilts. No external axioms are used.
\clearpage\endgroup

%% file: sections/CE13.tex
% Adapted from papers/counterexamples/ce13_csl_atom_interferometry_loophole/main.tex
\newgeometry{margin=.79in,headheight=16pt}
\begingroup
\setlength{\headwidth}{\textwidth}
\setcounter{page}{1}\setcounter{equation}{0}\setcounter{theorem}{0}\setcounter{footnote}{0}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ink} \hyperlink{contents.0}{QUANTUM FOUNDATIONS}\quad / \quad CE13}
\fancyhead[R]{\small\sffamily Comment draft}
\fancyfoot[C]{\small\sffamily\thepage}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par\nobreak}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\tr}{\operatorname{tr}}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\emergencystretch}{2em}
\linespread{1.00}\raggedbottom
\normalfont\normalsize
\pdfbookmark[0]{CE13  Trace distance and momentum selection in atom interferometry}{qfCE13}
{\Large\bfseries\raggedright Trace-distance obstruction to variance-based small-$r_C$ CSL bounds and the momentum-selection loophole in light-pulse atom interferometry\par}
\medskip
{\color{ink}\large A few atoms in the tails can dominate a position variance while barely changing a port probability. A momentum filter can then remove those same atoms from the reported fringe.\par}

\sect{Scope of the Comment}
Vowe et al.\ \cite[App.~B.2, Eqs.~(B20)--(B23), Fig.~5]{CE13-vowe} distinguish ensemble diffusion from wave-packet width, then require the rms diffusion to stay below a tenth of that width for interference. Their diagonal limit is $\lambda/r_C^2\lesssim3.9\,10^6$ in m$^{-2}$s$^{-1}$. Zhu et al.\ \cite[Eq.~(6), Sec.~IV, Fig.~4]{CE13-zhu} give $1.6\,10^7$ and subsequently $4.4\,10^6$ in the same units. Here $\lambda$ denotes the mass-proportional continuous spontaneous localization (CSL) rate. Equation numbers refer to the cited preprints. We challenge the necessity of the width test. This objection leaves the heating law, limits from bulk heating experiments and the large-separation dephasing calculation unchanged.

\sect{Scope and boundary cases}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}\toprule
Input & Boundary case\\\midrule
Compact mass & Resolving the nucleus changes the kick measure and its total rate.\\[4pt]
Single atom, white noise & Collective amplification and temporally correlated generators need their own evolution laws.\\[4pt]
Bounded outcome & A second moment is unbounded. A ratio conditioned on rare detections can amplify a small change.\\[4pt]
Closed paths & Extra diffraction orders or velocity-dependent pulses can change both phase and acceptance.\\
\bottomrule
\end{tabular}
\normalsize
\sect{Test conditions}
For calibrated stochastic kicks and fixed controls, compare unconditional frequencies of one port with and without kicks. A change above $1-e^{-\mu}$ beyond joint sampling and calibration errors falsifies the assumed generator or response. Independently scan a known velocity window and record all losses to test the conditional prediction.
\newpage
\sect{An obstruction independent of the pulse sequence}
For a compact atom approximate the mass by $Nm_0$ at one point, with nuclear radius of order 5 fm much smaller than $r_C$. Fourier transformation of the Gaussian kernel in \cite[Eq.~(7)]{CE13-csl} gives a CPTP channel $\mathcal K$ averaging $e^{ik\cdot Q}$ conjugations over centered Gaussian wave numbers of variance $1/(2r_C^2)$ per axis. Thus, for an arbitrary Hamiltonian admitting a unitary propagator,
\[
 \dot\rho=-i[H(t),\rho]/\hbar+\Gamma(\mathcal K-I)\rho,\qquad
 \Gamma=N^2\lambda,\quad\mu=2T\Gamma .
\]
\begin{theorem}[Unconditional distance]
For every $r_C>0$ in this point model and every initial wave packet,
\[
 \rho_{\rm CSL}(2T)=e^{-\mu}\rho_{\rm QM}(2T)+(1-e^{-\mu})\rho_{\rm kicked},
 \quad
 \tfrac12\|\rho_{\rm CSL}-\rho_{\rm QM}\|_1\le1-e^{-\mu}.
\]
\end{theorem}
\textbf{Proof.} Write $\mathcal K_t$ for the kick channel conjugated into the interaction picture. Extracting the scalar attenuation gives the Dyson expansion
\[
 \tilde\rho(2T)=e^{-\mu}\sum_{n\ge0}\Gamma^n
 \int_{0<t_1<\cdots<t_n<2T}\mathcal K_{t_n}\cdots\mathcal K_{t_1}\rho(0)\,d^nt .
\]
Each integrand is a state. The term weights $e^{-\mu}\mu^n/n!$ sum to one, giving trace-norm convergence. Restore the final unitary. The empty term gives ordinary evolution, and the normalized sum of the remaining terms gives a state for $\mu>0$. At zero choose any state. The trace-norm diameter is two. \hfill$\square$

This identity of ensemble dynamics is independent of unraveling. Each event probability changes by at most this distance. A sign mean can change by twice as much. A normalized fitted visibility has no such universal relative guarantee.

\textbf{A counterexample to necessity.} Choose $\lambda=A r_C^2$ with $A$ above either proposed threshold and use an ordinary high-contrast sequence. At fixed $A$ every unconditional port probability approaches its undisturbed value as $r_C$ decreases in the point model. The added variance stays constant. Even choosing $A$ to grow inversely with $r_C$ drives the variance to infinity while the distance goes to zero. The finite radii below avoid extrapolation to nuclear scales.
\newpage
\sect{The rare tail and the contrast plateau}
For a free flight of duration $t=2T$ a single kick gives $\sigma_v=\hbar/(\sqrt2\,m_{\rm Rb}r_C)$ in one dimension. Its time is uniform. Independent centered increments therefore add
\[
 \langle\Delta x^2\rangle_{\rm CSL}
 =\mu\,\sigma_v^2 t^2/3=\lambda\hbar^2 t^3/(6m_0^2r_C^2)
\]
for $m_{\rm Rb}=Nm_0$. This recovers (B22). The large variance comes from a low-probability broad component. Mechanical heating and measurements resolving that tail can remain sensitive to $\lambda/r_C^2$.

For a closed two-path interferometer with common quadratic motion and ideal displacements, a kick at time $t_j$ contributes phase $k_j d_j$ with $d_j=v\min(t_j,2T-t_j)$. The ordered motional product on both arms cancels in the final trace. The single-kick phase average is $e^{-d_j^2/(4r_C^2)}$. Poisson averaging gives
\[
 \frac{C_{\rm CSL}}{C_{\rm QM}}=e^{-N^2\lambda H}\ge e^{-\mu},\quad
 H=2T\left(1-\frac{\sqrt\pi}{2a}\operatorname{erf}a\right),\qquad a=\frac{vT}{2r_C}.
\]
This ratio assumes nonzero baseline contrast and unchanged independent losses. At large separation the contrast-only ceiling tends to $-\log C/(2TN^2)$ for unit ideal contrast. There is no diagonal improvement from an overlap requirement.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r_C$ (nm)&$\lambda$ (s$^{-1}$)&$\mu$&Distance at most&Ratio at least\\\midrule
10&$4.40\,10^{-10}$&$7.99\,10^{-7}$&$8.0\,10^{-7}$&99.9999\%\\
100&$4.40\,10^{-8}$&$7.99\,10^{-5}$&$8.0\,10^{-5}$&99.9920\%\\
\bottomrule
\end{tabular}
\end{center}
Here $T=.120$ s, $N=87$ and $\lambda=4.4\,10^6 r_C^2$ in SI units. Zhu's contrast uncertainty $.009$ is about 11,260 and 113 times the respective single-event ceilings. This comparison gives scale only. The last column uses the closed-path model. A statistical test requires a model of counts and detector response. For a caesium example see Schrinski, Nimmrichter and Hornberger \cite[Eqs.~(23)--(24)]{CE13-snh}. The same argument applies to Vowe's $2T=.520$ s. Even ten times their diagonal value at 10 nm gives $\mu<1.54\,10^{-5}$.
\newpage
\sect{Momentum selection changes the ensemble}
Zhu et al.\ \cite[Sec.~III and App.~A]{CE13-zhu} describe a longitudinal spread $0.08v_r$, Raman spectroscopy of distinct momenta and a Bragg $\pi$ pulse of about $62\,\mu$s ($62.3\,\mu$s in the simulation). Equation (A4) describes the Bragg beam with transverse waist $w_0=10$ mm. The detection light has a separate window (A8), followed by fringe normalization. The input spread does not measure detector acceptance. Loss from detected modes also arises in condensate interferometry \cite{CE13-bec}.

To isolate one effect, model the entire selection by a final Gaussian weight $w(K_z)=e^{-K_z^2/(2k_{\rm acc}^2)}$ on total kick wave number $K_z=\sum_j k_j$. Kicks $+k$ before and $-k$ after the mirror give $K_z=0$ and $w(0)=1$, yet the first can Doppler-detune the Bragg $\pi$ pulse, an effect this weight misses. Put $v_{\rm acc}=\hbar k_{\rm acc}/m_{\rm Rb}$, $r_*=\hbar/(\sqrt2 m_{\rm Rb}v_{\rm acc})$, $\alpha=r_*/r_C$ and $\Phi=\sum_j k_j d_j$. Ignore initial velocity spread or absorb independent Gaussian spread into the effective width with a separate baseline normalization.

\begin{theorem}[Gaussian selection]
Given $n$ kicks and their times, the survival weight is $P_n=(1+n\alpha^2)^{-1/2}$ and the unnormalized coherence is
\[
 \mathbb E[w(K_z)e^{i\Phi}\mid n,\mathbf t]=P_n
 \exp\!\left\{-\frac{1}{4r_C^2}\left[
 \sum_j d_j^2-\frac{\alpha^2}{1+n\alpha^2}\left(\sum_j d_j\right)^2\right]\right\}.
\]
\end{theorem}
\textbf{Proof.} Scale the kicks to unit normal variables. Multiplication by $w$ changes their precision matrix to $I+\alpha^2\mathbf1\mathbf1^t$. The eigenvalue in the common direction becomes $1+n\alpha^2$, all others stay one. The inverse by Sherman--Morrison is $I-\alpha^2\mathbf1\mathbf1^t/(1+n\alpha^2)$. Gaussian integration gives the inverse square root of the determinant times the characteristic function at $\mathbf d/(\sqrt2 r_C)$. Empty products give unity. \hfill$\square$

For $v_r=5.8845$ mm/s the table uses $.08v_r$, $.25v_r$ and $3.00$ mm/s. These widths ($.471$, $1.47$ and $3.00$ mm/s) give crossovers $r_*$ of $1.10\,\mu$m, 351 nm and 172 nm, respectively. Half a recoil gives $2.94$ mm/s and 176 nm. The single-kick spread falls from 51.7 mm/s at 10 nm to 5.17 at 100 nm and .052 at $10\,\mu$m.
\newpage
\sect{How far can a conditional fringe move the limit?}
Let $P=\mathbb E P_n$ for Poisson counts. Divide the averaged weighted coherence by $P$ to obtain $C_{\rm post}$ relative to unit baseline. To evaluate the numerator use $w(K_z)=\mathbb E_Z e^{i ZK_z/k_{\rm acc}}$ with $Z$ standard normal. The scaled triangular separation is uniform on $[0,a]$. Summing the Poisson series gives
\[
 PC_{\rm post}=\mathbb E_Z\exp\left\{\mu\left[
 a^{-1}\int_0^a e^{-(u+\alpha Z/\sqrt2)^2}du-1\right]\right\}.
\]
The conditional coherence decreases with count. In scaled coordinates $x_j=d_j/(2r_C)$ its negative log at fixed times is $\min_y[y^2+\sum_j(x_j-\alpha y)^2]$. Appending a kick increases this minimum almost surely. The retained count law is proportional to $P_n\mu^n/n!$ and shifts toward higher counts as $\mu$ increases by the monotone likelihood ratio. Thus the tabulated crossings are unique.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & Full &\multicolumn{3}{c}{Window width (mm/s)}& Narrow & Narrow\\
$r_C$&trace& .471&1.47&3.00&factor&$P$\\\midrule
10 $\mu$m&4.07&4.10&4.08&4.08&1.0&1.00\\
1 $\mu$m&4.03&5.94&4.27&4.09&1.5&.97\\
300 nm&4.02&14.4&6.15&4.64&3.6&.83\\
100 nm&4.02&36.0&13.9&7.87&8.9&.56\\
30 nm&4.02&82.8&37.8&21.1&20.6&.24\\
10 nm&4.02&143&80.8&50.5&35.6&.08\\\bottomrule
\end{tabular}
\end{center}
The first four numerical columns give rates in $10^{-5}$ s$^{-1}$ at $C=.929521$, $T=120$ ms, $v=2v_r$. This illustrative lower contrast is $.952-.009\,\Phi_{\rm normal}^{-1}(1-.05/8)$ rounded as in the companion collapse manuscript (06). At 100, 30 and 10 nm even the widest window ($3.00$ mm/s) changes the crossing by factors 2.0, 5.2 and 12.6. White-CSL momentum ejection is negligible at $10\,\mu$m in these windows.

For one isotropic kick during free flight the transverse rms radius at recombination is $\sqrt{2/3}\,(2T)\sigma_v=10.13$ mm at 10 nm, larger than $w_0$. This scale comparison alone fixes neither a rejection fraction nor a pulse efficiency.
\newpage
\sect{How to close the loophole}
Record $P_{\rm surv}=N_{\rm det}/N_{\rm init}$ at each phase alongside populations in both output ports. Count failed shots before fitting. Scan velocity and transverse position with injected kicks to bound acceptance, including transfer between diffraction orders. A calibrated rejection test and a nonselective port measurement support different inferences.

\textbf{Rejection.} If every kicked atom is rejected, survival is at most $e^{-\mu}$. Only under this condition, or a separately established equivalent upper envelope, does a lower confidence limit $P_L$ give
\[
 \lambda\le-\log(P_L)/(2TN^2).
\]
If kicked survival is bounded above by $\eta<1$, then $P_{\rm surv}\le\eta+(1-\eta)e^{-\mu}$. Replace $P_L$ in the logarithm by $(P_L-\eta)/(1-\eta)$ when positive. The Gaussian model permits $\eta=P_1$. With perfect zero-kick detection it actually gives $P\ge e^{-\mu}$. An open window detects every kick and $P=1$ at every rate. This counterexample prevents the unqualified logarithmic inference.

\textbf{Unconditional port test.} Use a nonselective readout or validate an ideal sign completion for every missing event. If at least fraction $p$ remains at each opposite phase and the conditional contrast has lower limit $L$ with upward bias at most $b$, assign the missing signs adversarially. The unconditional lower contrast is $[p(L-b)-(1-p)]_+$. At half retention it vanishes for $L-b\le1$. For a closed two-level return test one can instead count all losses as failures as in the companion collapse manuscript (06). Jointly budget statistical and calibration errors. Without a response model a normalized fringe alone cannot supply an unconditional exclusion.

\sect{Verification}
\small Run \texttt{python3 verify.py}. The calculation uses $m_{\rm Rb}=86.909180527$ atomic mass units, Simpson quadrature on $[-10,10]$ with doubled resolution, and 200,000 independent simulated trajectories per radius at 100 and 30 nm. Both the direct kicks and the conditional formula agree with the quadrature within .005 in survival and contrast. Lean verifies the norm step after decomposition, the rank-one inverse, the survival correction and the adversarial completion inequality. The generator, Gaussian integral and experimental interpretation are derived on paper.
\begingroup\raggedright\footnotesize\setlength{\parskip}{0pt}
\let\oldbib\thebibliography\renewcommand{\thebibliography}[1]{\oldbib{#1}\setlength{\itemsep}{1pt}}

\endgroup
\clearpage\endgroup